\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amssymb,mathtools}
\usepackage[textwidth=154mm,textheight=239mm,centering,headsep=7mm]{geometry}
\usepackage[expansion=false]{microtype}
\usepackage[hidelinks,bookmarksnumbered,bookmarksdepth=2,pdftitle={Nonbirational Fourier-Mukai partners of cubic fourfolds}]{hyperref}

\ifdefined\pdfglyphtounicode
  \InputIfFileExists{glyphtounicode-cmr.tex}{}{}
\fi
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem*{conjecture*}{Conjecture}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}
\newcommand{\C}{\mathbb C}
\newcommand{\PP}{\mathbb P}
\DeclareMathOperator{\Ku}{Ku}
\DeclareMathOperator{\rk}{rk}
\DeclareMathOperator{\Hdg}{Hdg}
\DeclareMathOperator{\pr}{pr}
\allowdisplaybreaks[2]
\title[Nonbirational Fourier--Mukai partners of cubic fourfolds]%
{Nonbirational Fourier--Mukai partners\\of cubic fourfolds}
\author{Buer Baji}
\address{Qiuzheng College, Tsinhua University}
\email{buerbajimath@gmail.com}
\hypersetup{pdfauthor={Buer Baji}}
\date{}

\begin{document}
\begin{abstract}
We prove that for infinitely many discriminants $d$, the Fourier--Mukai
partners of a very general cubic fourfold in the Hassett divisor
$\mathcal C_d$ are pairwise nonbirational.
The proof uses symmetries of quantum multiplication to compare integral
Hodge lattices along Sarkisov factorizations. We thus obtain counterexamples
to Huybrechts' conjecture that smooth cubic fourfolds with equivalent
Kuznetsov components are birational.
\end{abstract}
\maketitle

\setcounter{tocdepth}{1}
\vspace{-1.5\baselineskip}
\begingroup
\small
\tableofcontents
\endgroup
\setcounter{tocdepth}{2}

\section{Introduction}

Let $X\subset\PP^5$ be a smooth complex cubic fourfold. Its Kuznetsov
component is the full triangulated subcategory \cite[(2), (3)]{Kuz}
\[
 \Ku(X)=\langle\mathcal O_X,\mathcal O_X(1),\mathcal O_X(2)\rangle^\perp
 \subset D^b(X).
\]
Two smooth cubic fourfolds $X$ and $Y$ are \emph{Fourier--Mukai partners}
if there is a $\C$-linear exact equivalence $\Ku(X)\simeq\Ku(Y)$.

\begin{conjecture*}[Huybrechts {\cite[Conjecture~2.5]{Huy}}]
If $X$ and $Y$ are Fourier--Mukai partners, then they are birational.
\end{conjecture*}

A nonspecial cubic fourfold has no nontrivial Fourier--Mukai partners
\cite[Theorem~1.5(i)]{Huy17}, \cite[Theorem~1.3]{LPZ}. Let $\mathcal C_d$
denote the Hassett divisor of discriminant $d$ \cite{Has}. If $X$ is
very general in $\mathcal C_{20}$ or $\mathcal C_{44}$, a Cremona
transformation of $\PP^5$ maps $X$ birationally to its unique
nonisomorphic partner. The transformation is defined by a Veronese
surface in the first case \cite[Theorem~1.1 and Corollary~1.2]{FLorig}
and by an Enriques surface in the second
\cite[Theorems~1.1, 1.2 and 1.5]{BM}. These constructions exhaust the
birational maps between nonisomorphic smooth cubic fourfolds admitting
a common resolution by blowing up one smooth irreducible surface on
each side \cite[Theorem~1.6]{BM}. The conjecture also holds for a
general cubic fourfold with a symplectic involution, which has $1120$
nontrivial partners \cite[Theorem~1.2]{BvBM}.

We prove that for infinitely many $d$ the conjecture fails for a very
general $X\in\mathcal C_d$. Let $T_X\subset H^4(X,\Z)$ be the
orthogonal complement of the integral Hodge classes. We count
partners up to isomorphism, including $X$ itself.

\goodbreak
\begin{samepage}
\begin{theorem}\label{thm:main}
For every even integer $k\ge2$ there are infinitely many squarefree integers
\[
  d=2p_1\cdots p_k,\qquad p_i\ \text{prime},\quad p_i\equiv-1\pmod{24},
\]
such that a very general $X\in\mathcal C_d$ has exactly $2^{k-1}$
Fourier--Mukai partners. The primes $p_i$ can all be taken arbitrarily large.
The partners of $X$ are precisely the smooth cubic fourfolds $Y$ admitting
an integral Hodge isometry $T_Y\simeq T_X$.

Let $Y$ be any partner of $X$. If a smooth cubic fourfold $Y'$ is
birational to $Y$, then $Y'\simeq Y$. In particular, the partners of $X$
are pairwise nonbirational.
\end{theorem}
\end{samepage}

For these discriminants, both the characterization of the partners by
their transcendental Hodge lattices and the formula for their number
are due to Fan and Lai \cite[\S2.3, after (2.8), and
Proposition~2.6(1)]{FLorig}, \cite[Theorem~1.1]{FLcount}.

The fourfold $X$ is already known to be irrational
\cite[Theorem~1.1]{Fay}. Indeed, the class
$(d/2,-3)\in\operatorname{Br}(\Q)[2]$ is nonzero at each $p_i$ since
$v_{p_i}(d/2)=1$ and $p_i\equiv2\pmod3$. All partners of $X$ have the
same discriminant and hence the same obstruction.

To distinguish the partners, we study how their common transcendental
lattice $T$ is glued to the lattice of integral Hodge classes in middle
cohomology. For instance, when $d=2pq$, the lattice $T$ has rank $21$
and cyclic discriminant group of order $2pq$. Taking $X$ as reference, we
obtain the gluing signs $(+1,+1)$ at $p$ and $q$ for $X$ and
$(+1,-1)$ for its nonisomorphic partner, up to simultaneous reversal.

\subsection*{Strategy of the proof}
Consider a birational map $Y\dashrightarrow Y'$ between smooth cubic
fourfolds, where $Y$ is a partner of $X$. Using the quantum multiplication
method of \cite{KKPY} and the integral blowup decomposition of
\cite[Theorem~3.3]{OAI}, \cite[Corollary~19 and Remark~20]{Gue}, we show
that the graph of the map induces an integral Hodge isometry
$T_Y\simeq T_{Y'}$ (Lemma~\ref{lem:atom}).
Thus $Y'$ is also a partner of $X$. To prove that $Y'\simeq Y$, it
suffices by Proposition~\ref{prop:partners} to show that the gluing
signs of $Y$ and $Y'$ agree in $\{\pm1\}^k/\{\pm1\}$.

Blowups can increase the rank of the algebraic part of middle cohomology
arbitrarily. In Section~\ref{sec:rotation} we use symmetries of genus-zero
Gromov--Witten invariants to single out, on each smooth projective model,
a lattice of rank at most $23$ containing $T$. On a cubic we recover the
primitive fourth cohomology.

To compare these lattices along a Sarkisov factorization of
$Y\dashrightarrow Y'$, we use the bounds on the links in
\cite[Theorem~4.9]{OAI}. Sections~\ref{sec:compare}--\ref{sec:conics}
treat birational maps over a common base, with hyperbolic reduction
in the case of conic bundles. Two successive links may induce different
pencils on the same rational surface. We study such changes of pencil in
Sections~\ref{sec:generic}--\ref{sec:junctions}. In Section~\ref{sec:path}
we join the primitive fourth cohomology lattices of $Y$ and~$Y'$ by a
chain of rational Hodge maps.

Since $T$ has corank at most two in each lattice, we reduce the comparison
of the signs to a binary norm equation (Section~\ref{sec:signs}).
Uniform bounds on the lattices and the individual maps allow us to
choose the $p_i$ so that the signs agree up to simultaneous reversal
for chains of arbitrary length. This choice is ineffective and uses
Chebotarev's theorem to impose splitting conditions in addition to
the congruences in Theorem~\ref{thm:main}.

\subsection*{Conventions}
We work over $\C$. Integral cohomology is taken
modulo torsion and Hodge classes are rational unless otherwise specified.
We normalize Tate twists so that the distinguished summand has weight four.

\section{Fourier--Mukai partners and gluing signs}\label{sec:arith}

We first describe the partners of a very general cubic of discriminant
$d=2p_1\cdots p_k$. For now we assume only that $k\ge2$ is even and that
the $p_i$ are distinct odd primes congruent to $2$ modulo $3$. Then $d>6$
and $d\equiv2\pmod6$, so $\mathcal C_d$ is nonempty and irreducible by
\cite[Theorem~1.0.1]{Has}.

\subsection{Fourier--Mukai partners}\label{sub:partners}
Fix a very general $X\in\mathcal C_d$ and denote its hyperplane class by
$h_X$. Set
\[
 H_X=h_X^2,\qquad A(X)=H^4(X,\Z)\cap H^{2,2}(X),\qquad T_X=A(X)^\perp.
\]
By \cite[Proposition~2.1.2]{Has}, $H^4(X,\Z)$ is unimodular of signature
$(21,2)$ and $H_X^\perp$ is even of determinant three. Moreover,
\[
 \rk A(X)=2,\qquad \det A(X)=d,\qquad
 \operatorname{sign}(T_X)=(19,2),\qquad
 \operatorname{End}_{\Hdg}(T_{X,\Q})=\Q .
\]

The assertions about $\rk A(X)$ and $\operatorname{End}_{\Hdg}(T_{X,\Q})$
follow from \cite[Lemma~2.4]{Fay}. The labelling of discriminant $d$ is
saturated and hence equals $A(X)$. For any smooth cubic fourfold,
$T_{X,\Q}$ is simple.
In a decomposition into simple summands, the summand containing $H^{3,1}$
accounts for all of $T_{X,\Q}$ since its complement consists of Hodge
classes.

Every $\C$-linear exact equivalence $\Ku(X)\simeq\Ku(Y)$ is of
Fourier--Mukai type and induces a Hodge isometry of Mukai lattices
\cite[Theorem~1.3]{LPZ}, \cite[Proposition~3.4]{Huy17}. Conversely, if
$X$ is very general in a Hassett divisor, the existence of a Hodge
isometry suffices for equivalence \cite[Theorem~1.5(iii)]{Huy17}. For
arbitrary smooth cubics every orientation-preserving Hodge isometry of
Mukai lattices is induced by an equivalence \cite[Theorem~1.1]{GZ}.

We use the negative Euler form on the Mukai lattice. The orthogonal
complement of the algebraic $A_2$ is the primitive fourth cohomology with
sign reversed and twist $(1)$ \cite[\S2, Proposition~2.3]{AT}. Taking the
orthogonal complement of all algebraic classes thus recovers $T_X(1)$ with
sign reversed. In particular, all partners of $X$ have isometric integral
transcendental Hodge lattices.

Suppose now that $Y$ is any smooth cubic fourfold with $T_Y\simeq T_X$ as
integral Hodge lattices. Unimodularity implies that $A(Y)$ has rank two and
determinant $d$. There is a unique basis $(H_Y,W_Y)$ of $A(Y)$ with Gram
matrix
\[
   \begin{pmatrix}3&1\\1&(d+1)/3\end{pmatrix}.
\]
In fact, $H_Y$ is primitive since $H_Y^2=3$, and in any basis starting with
$H_Y$ the off-diagonal entry is prime to three. There is a unique choice of
sign and multiple of $H_Y$ by which to change the second vector to make
this entry one. For $\ell_Y=3W_Y-H_Y$ we have
\[
 (\ell_Y,H_Y)=0,\qquad (\ell_Y,W_Y)=d,\qquad \ell_Y^2=3d.
\]
In particular, $a_Y=\ell_Y/d$ has square $3/d$, and its class
generates $A(Y)^\vee/A(Y)$.

Denote the discriminant group of a lattice $L$ by $D(L)=L^\vee/L$, with its
bilinear pairing modulo $\Z$. The gluing of $A(Y)$ and $T_Y$ in $H^4(Y,\Z)$
is described by an anti-isometry
\[
     \gamma_Y\colon D(A(Y))\longrightarrow D(T_Y).
\]
Indeed, the projections identify $H^4(Y,\Z)/(A(Y)\perp T_Y)$ with both
discriminant groups by unimodularity. Its image in their direct sum is
isotropic by integrality. In particular,
\[
 H_Y^\perp=(T_Y\perp\Z\ell_Y)+\Z(a_Y+t_Y),\qquad
 [t_Y]=\gamma_Y([a_Y]),\quad t_Y\in T_Y^\vee.
\]
The inclusion from right to left follows from $(a_Y+t_Y,H_Y)=0$ and is an
equality since the right-hand side has determinant three.

We recall the lattice criterion of \cite[\S2.3, after (2.8)]{FLorig}
and include the argument to keep track of the gluing classes $[t_Y]$.
\begin{proposition}\label{prop:partners}
A smooth cubic fourfold $Y$ is a Fourier--Mukai partner of $X$ if and only
if there is an integral Hodge isometry $\varphi\colon T_X\to T_Y$. For any
such $\varphi$, let $\bar\varphi([t_X])=u[t_Y]$. The map
\[
   [Y]\longmapsto (u\bmod p_i)_{1\le i\le k}
\]
identifies the set of isomorphism classes of partners of $X$ with
$\{\pm1\}^k/\{\pm1\}$, where the denominator acts by simultaneous reversal
of the signs.
\end{proposition}
\begin{proof}
Consider first all $Y$ admitting such a $\varphi$. Preservation of the
discriminant pairing implies $u^2\equiv1\bmod d$. The action at $2$ is
trivial. Since $\operatorname{End}_{\Hdg}(T_{X,\Q})=\Q$, changing $\varphi$
can only reverse all signs at once. An isomorphism of cubics preserves the
hyperplane class by weak Lefschetz and ampleness, so the map is well
defined.

If two cubics have the same image, we may choose the sign of the Hodge
isometry between their transcendental lattices so that it identifies the
gluing generators. It then combines with the identification of the ordered
algebraic bases to induce an integral Hodge isometry of middle
cohomology that preserves the squares of the hyperplane classes. The
two cubics are isomorphic by Voisin's Torelli theorem \cite{Voi},
\cite[Th\'eor\`eme~1]{VoiErr}.

We have seen that all partners of $X$ occur in the domain. Since
$d\equiv2\bmod6$ and $d/2$ has $k$ distinct odd prime factors and is
squarefree, there are $2^{k-1}$ such partners by
\cite[Proposition~2.6(1)]{FLorig}. This is the cardinality of the target,
so injectivity proves both assertions.
\end{proof}

We can choose the equivalence to induce the prescribed isometry $\varphi$
on $T_X$. Indeed, the Mukai isometry of any equivalence restricts to
$\pm\varphi$. After changing its sign if
necessary, we can correct the orientation by reflecting in a root of the
algebraic $A_2$ on the target. This integral reflection reverses the
positive orientation and fixes $T_Y$ pointwise. By \cite[Theorem~1.1]{GZ},
the resulting isometry is induced by an equivalence.

\subsection{The transcendental lattice under blowups}\label{sub:atom}
Blowing up a smooth projective fourfold along a smooth surface $S$ adds
a summand $T_S(-1)$ to its transcendental cohomology, with the opposite
intersection form. Here $T_S=\operatorname{NS}(S)^\perp\subset H^2(S,\Z)$.
To recognize $T_X$ after a sequence of blowups and blowdowns, we first
distinguish it from these summands.

\begin{lemma}\label{lem:wittvertical}
If $p_g(S)\le1$, then
$\operatorname{Hom}_{\Hdg}(T_{X,\Q}(1),H^2(S,\Q))=0$.
In particular, there is no smooth projective surface $S$ for which
$T_X$ is Hodge-isometric to $T_S(-1)$ with the intersection form
reversed.
\end{lemma}
\begin{proof}
A nonzero morphism would embed $T_{X,\Q}(1)$ in $T_{S,\Q}$ by simplicity.
Its image would contain $H^{2,0}(S)$ since $p_g(S)\le1$. The orthogonal
complement in $T_{S,\Q}$ would then vanish by the Lefschetz theorem on
$(1,1)$-classes. In particular $p_g(S)=1$ and $\rk T_S=21$.

By \cite[Lemma~3.9]{OAI} we may replace $S$ by a K3 surface of Picard
number one without changing $T_S$. Comparing the two pairings now defines a
nonzero Hodge endomorphism of $T_{X,\Q}$, necessarily scalar. Thus the
isomorphism is a similitude and preserves the Hasse class $w$ in rank $21$
\cite[Remark~3.1]{Fay}. However, by \cite[Lemma~3.2 and the calculation in
the proof of Proposition~3.3, (3.3)]{Fay},
\[
  w(T_X)-w(-T_S)=(d/2,-3)\quad\text{in }\operatorname{Br}(\Q)[2].
\]
The right-hand side is nonzero at $p_1$ since $v_{p_1}(d/2)=1$ and $-3$ is
a nonsquare modulo $p_1\equiv2\bmod3$. This proves the first assertion. The
second follows since a Hodge isometry with $T_S(-1)$ forces $p_g(S)=1$.
\end{proof}

\begin{lemma}\label{lem:atom}
Let $X_0$ be a smooth cubic fourfold with $T_{X_0}\simeq T_X$ as integral
Hodge lattices. On every smooth projective fourfold $M$ birational to $X_0$
there is a distinguished primitive copy $T_M$ of $T_X$ in $H^4(M,\Z)$. It
splits off orthogonally from the full transcendental lattice and equals it
if $M$ is a smooth cubic fourfold.

The graph of any birational map between two such models identifies their
distinguished lattices. Corresponding classes have the same pullback to
every smooth resolution of the graph.
\end{lemma}
\begin{proof}
Let $T^{\rm full}_M$ be the orthogonal complement of the integral Hodge
classes in $H^4(M,\Z)$. The fourfold $M$ is rationally connected by
\cite[Theorem~0.1]{KMM} and birational invariance, so $H^2(M,\Q)$ is
algebraic. We use the subalgebra $G_M$ of Hodge endomorphisms of $T^{\rm
full}_{M,\Q}$ defined by genus-zero invariants with two transcendental
insertions in \cite[Definition~3.2]{OAI}.

Let $\pi\colon\widetilde M\to M$ be the blowup of a smooth connected
surface $S$ with $T_S\ne0$. In the classical blowup coordinates,
we have
\begin{align*}
 T^{\rm full}_{\widetilde M}&=\pi^*T^{\rm full}_M\perp T_S(-1),\\
 G_{\widetilde M}&=G_M\times\Q\,\mathrm{id}_{T_{S,\Q}(-1)}
\end{align*}
by \cite[Theorem~3.3]{OAI} and \cite[Proposition~6, Lemma~9,
Corollary~19 and Remark~20]{Gue}. The first equality holds
integrally, with the negative of the intersection pairing on the
surface summand. Blowups along smaller centres or surfaces with
$T_S=0$ leave both the lattice and the algebra unchanged.

For each primitive central idempotent $e$ of $G_M$ let
$T(e)=T^{\rm full}_M\cap eT^{\rm full}_{M,\Q}$. Along a weak factorization
starting at $X_0$ these lattices decompose the full transcendental lattice
orthogonally over $\Z$. Indeed, simplicity leaves only one summand at
$X_0$. A blowup retains the old summands and adds at most one from the
centre. A blowdown removes this exceptional summand if present, leaving its
integral orthogonal complement.

All the $T(e)$ are saturated in middle cohomology. By
Lemma~\ref{lem:wittvertical} exactly one of them, the original copy of
$T_{X_0}$, does not come from a surface. This characterizes $T_M$
intrinsically. At another smooth cubic simplicity again rules out any
further summands.

To see that the identification is induced by the graph, take a
factorization as in \cite[Theorem~0.3.1(5)]{AKMW}. Some intermediate model
$W$ maps to both endpoints, say by $p$ and $q$. All steps up to $W$ are
over the first endpoint and all subsequent ones over the second. The two
marked lattices therefore pull back to the same sublattice of $H^4(W,\Z)$.
As $(p,q)_*[W]$ is the graph cycle, the identification is $q_*p^*$.
Pullback is injective, so a common refinement with $W$ proves the assertion
for any smooth resolution of the graph.
\end{proof}

In particular $X_0$ is irrational, as $H^4(\PP^4,\Q)$ has type $(2,2)$. We
denote the distinguished lattice by $T$. Its identifications under
birational maps respect composition, as one sees by resolving any finite
diagram simultaneously.

More generally, $X_0$ is not birational to $B\times\PP^1$ for any smooth
projective threefold $B$. Indeed, $B$ would be rationally connected. By the
Lefschetz $(1,1)$ theorem and hard Lefschetz, both $H^2(B,\Q)$ and
$H^4(B,\Q)$ would be algebraic. The K\"unneth formula would then contradict
Lemma~\ref{lem:atom}.

\subsection{Comparison of lattices}\label{sub:reduction}
Let $Y$ and $Y'$ be birational smooth cubic fourfolds.
If $Y$ is a partner of $X$, so is $Y'$ by Lemma~\ref{lem:atom} and
Proposition~\ref{prop:partners}. To decide whether $Y'\simeq Y$, we study
how $T$ is glued to its orthogonal complement. On a cubic this complement
has rank one in primitive cohomology. On other models we allow rank two.

A \emph{small lattice} is an integral Hodge lattice $L$ of rank at most
$23$ containing a primitive isometric copy of $T$ whose orthogonal
complement over $\Q$ is positive definite of type $(2,2)$. We require a
uniform bound on $|\det L|$. Set $W=L\otimes\Q$.

We call a Hodge map $F\colon W\to W'$ a \emph{controlled comparison} from
$L$ to $L'$ if it identifies the two copies of $T$ by an integral isometry
and satisfies two uniform bounds. We bound its denominator and its operator
norm on the real span of the rational Hodge classes.

The adjoint $F^\dagger$ induces the inverse isometry on $T$ and has the
same norm on Hodge classes. Its denominator divides $|\det L|$ times the
denominator of $F$. Thus we can reverse any controlled comparison.

The bounds are uniform in $d$ and in the birational maps. They apply
to each comparison separately. We need no bound on the composite of
the entire chain.

We prove the following geometric assertion in Section~\ref{sec:path}.

\begin{proposition}\label{prop:path}
Let $X\in\mathcal C_d$ be very general, with $d$ as at the beginning of
this section. Suppose that
$Y,Y'$ are birational smooth cubic fourfolds and that both $T_Y$ and
$T_{Y'}$ are integrally Hodge-isometric to $T_X$. A chain of
controlled comparisons of small lattices then joins
$H^4_{\mathrm{prim}}(Y,\Z)$ to $H^4_{\mathrm{prim}}(Y',\Z)$. The
bounds are independent of $d$, the birational map and the length of
the chain.
\end{proposition}

Once these bounds are fixed, we can choose the primes so that every such
chain preserves the gluing signs up to simultaneous reversal.

\begin{proposition}\label{prop:signs}
Fix bounds for small lattices and controlled comparisons. For every
even $k\ge2$, we can choose arbitrarily large primes as in
Theorem~\ref{thm:main} with the following property. Let $X\in\mathcal
C_d$ be very general. If a chain of controlled comparisons between
small lattices joins the primitive fourth cohomology lattices of two
partners of $X$, then the partners are isomorphic.
\end{proposition}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Fix an even $k\ge2$. Apply Proposition~\ref{prop:signs} with the bounds of
Proposition~\ref{prop:path} and set $d=2p_1\cdots p_k$. By
Proposition~\ref{prop:partners} a very general $X\in\mathcal C_d$ has
precisely $2^{k-1}$ partners, characterized by their integral
transcendental Hodge lattice.

Fix a partner $Y$ of $X$ and suppose that a smooth cubic fourfold $Y'$
is birational to $Y$. By Lemma~\ref{lem:atom}, there is an integral Hodge
isometry $T_{Y'}\simeq T_Y$, so $Y'$ is also a partner of $X$.
By Proposition~\ref{prop:path}, a chain of controlled comparisons joins
the primitive cohomology lattices of $Y$ and $Y'$. We conclude that
$Y'\simeq Y$ by Proposition~\ref{prop:signs}. The primes can be arbitrarily
large, so there are infinitely many such $d$.
\end{proof}

\subsection{The choice of the primes}\label{sec:signs}
Since $T$ has corank at most two in a small lattice, we can reduce
Proposition~\ref{prop:signs} to a binary norm equation. Let $\Sigma$
be a finite set of rational primes containing $2,3$ and set
$R=\Z[1/\ell:\ell\in\Sigma]$. A \emph{positive unit} is an element of
$R^\times$ that is positive in $\mathbb R$. For $p_i\notin\Sigma$,
let $\chi_i$ denote the quadratic character modulo $p_i$, which we
also evaluate on $p_i$-adic units.

\begin{lemma}\label{lem:chars}
For every such $\Sigma$ and every integer $k\ge2$, we can choose
arbitrarily large distinct primes $p_1,\dots,p_k$, all congruent to
$-1$ modulo $M=32\prod_{\ell\in\Sigma,\ \ell\ne2}\ell$, with the
following property. Set $D=\prod_i p_i$. For all positive units $r,B$
and all $a,c\in R$, we have
\[
               a^2+BDc^2=r
       \quad\Longrightarrow\quad
               \chi_1(a)=\cdots=\chi_k(a)\in\{1,-1\}.
\]
\end{lemma}

\begin{proof}[Proof of Proposition~\ref{prop:signs}]
A controlled comparison $F$ need only be isometric on $T$. We claim that
for large $d$ it is necessarily isometric on at least one further
direction. Let $B_F=F^\dagger F-1$ and $K=\ker B_F$. The operator $B_F$ is
zero on $T_\Q$ and self-adjoint on its positive definite complement, since
$F$ respects the decomposition into $T_\Q$ and the Hodge classes. It is
therefore diagonalizable. Both its denominator and its eigenvalues are
uniformly bounded, so its characteristic polynomial belongs to a finite
list. If the polynomial is $z^aP(z)$ with $P(0)\ne0$, the orthogonal
projector onto $K$ is $P(B_F)/P(0)$. In particular its denominator is
bounded.

This denominator kills $L/((K\cap L)\perp(K^\perp\cap L))$, a group with at
most $23$ generators. Hence the index of the orthogonal sum is bounded, and
so is $|\det(K\cap L)|$ since the determinant of the sum equals $\det L$
times the square of the index. Taking a bounded positive integer $n$ with
$nF$ integral, we obtain
\[
 |\det(nF(K\cap L))|=n^{2\dim K}|\det(K\cap L)|.
\]
This bounds the index of $nF(K\cap L)$ in its saturation $FK\cap L'$ as
well as the absolute determinant of the latter. If $\dim K=21$, primitivity
implies $K\cap L=T$ and $|\det T|=d$. Hence $\dim K\ge22$ for all
sufficiently large $d$.

Enlarge $\{2,3\}$ to a finite set $\Sigma$ containing every prime divisor
of the denominators, indices and determinants just bounded, including those
of the ambient lattices. Choose the $p_i$ by Lemma~\ref{lem:chars}, large
enough for the claim to apply to $d=2D$.

Over $R$ we have thus replaced each comparison by an isometry of unimodular
sublattices of rank $22$ or $23$ containing $T_R=T\otimes R$. In rank $23$
this identifies the ambient lattices. At a vertex of rank $22$, each
adjacent sublattice is the entire lattice. Since both endpoints
have rank $22$, we are left with two ways of passing between unimodular
lattices of rank $22$. Either they are identified by an isometry or both
lie in the same unimodular lattice of rank $23$.

Let $x$ generate the orthogonal complement of $T_R$ in one of the rank-$22$
lattices. Over the principal ideal domain $R$ the calculation in
Section~\ref{sub:partners} identifies the discriminant module of $Rx$ with
$D(T_R)\simeq R/dR$. Thus $x^2=md$ for a positive unit $m$. The class
corresponding to $[x/d]$ is a generator $[t]$ of $D(T_R)$ with $t\in
T_R^\vee$ and $x/d+t$ integral over $R$. At the endpoint corresponding to
$Y$ we take $x=\ell_Y$ and $t=t_Y$.

Suppose two such sublattices lie in the same unimodular lattice of rank
$23$. Let $x_j^2=m_jd$ and denote their gluing classes by $[t_j]$, $j=1,2$.
The second lattice splits off orthogonally by unimodularity. Thus in the
ambient lattice $T_R^\perp=Rx_2\perp Rz$, where $z^2=b$ is a positive unit.
As $(x_1/d+t_1,z)\in R$, the coefficient of $z$ in $x_1$ is divisible by
$d$. Taking squares we find
\[
    x_1=a x_2+d c z,\qquad a,c\in R,\qquad
    a^2+\frac{2b}{m_2}D c^2=\frac{m_1}{m_2}.
\]
The projection of $x_1/d+t_1$ to the second sublattice is $a
x_2/d+t_1$. Subtracting $a(x_2/d+t_2)$ from this projection and using
primitivity, we find $[t_1]=a[t_2]$ in $T_R^\vee/T_R$.

In the isometric case the first generator maps to $a x_2$ for some $a\in
R^\times$. After identifying the copies of $T_R$, we again have
$[t_1]=a[t_2]$, with $a^2=m_1/m_2$.

By Lemma~\ref{lem:chars} the values $\chi_i(a)$ agree for each multiplier,
hence also for their product. At the cubic endpoints the discriminant
pairing forces this product to be $\pm1$ modulo each $p_i$. Since
$p_i\equiv3\bmod4$, the characters distinguish the two signs. All signs
therefore agree, and Proposition~\ref{prop:partners} proves the assertion.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{lem:chars}]
We choose the symbols $\chi_i(p_j)$ so that Hilbert reciprocity imposes
linear conditions on the signs of the square roots of $r$ modulo the $p_i$.
Let $A$ be a matrix over
$\mathbb F_2$ with zero diagonal and $A_{ij}+A_{ji}=1$ for $i\ne j$. For
$i,j<k$ take $A_{ij}=1$ precisely when $j<i$, and choose the $A_{ik}$ so
that the first $k-1$ row sums are odd. Then
\begin{equation}\label{eq:tournament}
      \sum_{j\ne i} A_{ij}(e_i+e_j)=0\quad(1\le i\le k)
       \quad\Longrightarrow\quad e_1=\cdots=e_k .
\end{equation}
Indeed, adding $e_k$ to every entry of $e$ leaves the equations
unchanged and makes the last entry zero. The first $k-1$ equations
now form a lower triangular system with diagonal entries one. We will
arrange that $\chi_i(p_j)=(-1)^{A_{ij}}$ for $i\ne j$.

We also need compatible choices of square roots modulo the $p_i$. Let $s$
run through the positive squarefree integers supported on $\Sigma$. For
each $s>1$ consider the ray class field of $K_s=\Q(\sqrt{s})\subset\mathbb
R$, $\sqrt{s}>0$, for the modulus $M\mathcal O_{K_s}$ together with both
real places. Fix a finite Galois extension $F/\Q$ in $\C$ containing all
these fields, all positive fourth roots of the $s$ and the $M$-th roots of
unity. Denote complex conjugation by $\iota$.

Suppose that a prime $\mathfrak p_i$ of $F$ over an unramified
rational prime $p_i\nmid M$ has Frobenius $\iota|_F$. Then
$p_i\equiv-1\bmod M$ and $p_i$ splits in each $K_s$. The prime
$U_{i,s}$ of $K_s$ below $\mathfrak p_i$ has a generator
$\pi_{i,s}\equiv 1\bmod M\mathcal O_{K_s}$ that is negative at the
chosen real place and positive at the other.

Indeed, $w=1-M\sqrt{s}$ has these signs and congruence. In the reciprocity
law for the principal id\`ele $w$ the finite factors at the modulus are
trivial, and the only possibly nontrivial infinite factor has order two.
Hence the Artin symbol of $(w)$ is complex conjugation at the chosen real
place. This is also the Artin symbol of $U_{i,s}$, which has residue degree
one over $\Q$. By the ray class field theorem, $U_{i,s}/(w)$ has a totally
positive generator congruent to one at the modulus \cite[Ch.~V,
Theorems~3.5, 3.6 and~5.3, Proposition~4.6]{Mil}. Its product with $w$ is
the required integral generator, of norm $-p_i$.

We choose the primes by induction on $i$. Having chosen the first
$i-1$ primes, consider the Galois extension
\[
 E=F\big(\sqrt{p_j},\sqrt{\pi_{j,s}},\sqrt{\bar\pi_{j,s}}:
                     j<i,\ s>1\big)
\]
of $\Q$, where the bar denotes the nonidentity automorphism of $K_s$.
The valuation $v_{\mathfrak p_j}(p_j)=1$ implies that $F(\sqrt{p_j})/F$
ramifies at $\mathfrak p_j$. Since inertia surjects onto the Galois group
of this subextension, we can choose $\tau_j\in\operatorname{Gal}(E/F)$ in
the inertia group above $\mathfrak p_j$ negating $\sqrt{p_j}$. It fixes all
$\sqrt{\bar\pi_{h,s}}$ for $h<i$ and all $\sqrt{p_h}$ for $h<i$, $h\ne j$.
These radicands are units in odd residue characteristic. In particular
$\bar\pi_{j,s}$ is a unit because the two primes above $p_j$ in $K_s$ are
distinct.

By Chebotarev's theorem \cite[Ch.~V, Theorem~3.23]{Mil}, we can
choose a new arbitrarily large unramified prime $p_i$ and a prime of
$E$ above it with Frobenius
\[
                    \Big(\prod_{j<i}\tau_j^{A_{ij}}\Big)\iota|_E .
\]
Choosing the prime above $p_i$ fixes a representative of the Frobenius
conjugacy class. Let $\mathfrak p_i$ be its restriction to $F$. The action
on $\sqrt{p_j}$ prescribes $\chi_i(p_j)$ for $j<i$, hence by quadratic
reciprocity for every $j\ne i$. For $j<i$ the chosen Frobenius also fixes
the real square root of $\bar\pi_{j,s}$. Thus $\bar\pi_{j,s}$ is a square
modulo $U_{i,s}$.

To interchange $i$ and $j$, apply the product formula for Hilbert symbols
over $K_s$ to $\pi_{i,s}$ and $\bar\pi_{j,s}$ \cite[Ch.~III, Theorem~4.4
and Remarks~4.5 and~4.8, Ch.~V, Example~5.4]{Mil}. Recall that in odd
residue characteristic the symbol of a unit against an element of valuation
$n$ is the $n$-th power of its quadratic residue symbol. Indeed, a
nonsquare unit defines the unramified quadratic extension, on which the
element acts by the $n$-th power of Frobenius under local reciprocity.

At each real place at most one entry is negative. Above $\Sigma$ both
entries are local squares by Hensel's lemma, as their differences from one
have valuation greater than twice that of two. The only remaining
contributions are the residue symbol of $\bar\pi_{j,s}$ at $U_{i,s}$ and
that of $\pi_{i,s}$ at $\bar U_{j,s}$. They agree since their product is
one. Conjugation identifies the second with the symbol of $\bar\pi_{i,s}$
at $U_{j,s}$, proving the assertion also for $j>i$.

For fixed $s>1$ let $\pi_{i,s}=u_i+v_i\sqrt{s}$. The inclusion
$\pi_{i,s}-1\in M\mathcal O_{K_s}\subset (M/2)\Z[\sqrt{s}]$ implies that
$u_i,v_i$ are integers with $u_i\equiv1,\ v_i\equiv0\bmod M/2$. Neither is
divisible by $p_i$, since $u_i^2-sv_i^2=-p_i$. The image of $\sqrt{s}$ at
$U_{i,s}$ is therefore $w_i=-u_i/v_i\in\mathbb F_{p_i}$. It is a square
because $\iota$ fixes the positive fourth root of $s$.

For $s=1$, take $u_i=(1-p_i)/2$, $v_i=-(1+p_i)/2$, $w_i=1$. The same
congruences and norm equation hold. In both cases, for $i\ne j$ we
have
\begin{equation}\label{eq:roots}
  \chi_j(u_i-v_i w_j)=1,\qquad
  \chi_j(u_i+v_i w_j)=\chi_j(-p_i)=\chi_i(p_j).
\end{equation}
For $s>1$, the first identity follows from the preceding residue
calculation, and for $s=1$ from $u_i-v_i=1$. The second follows by
taking norms and applying quadratic reciprocity.

We now apply this construction to the norm equation. Each positive unit is
a square modulo every $p_i$. For $2$ this follows from $p_i\equiv-1\bmod8$,
and for odd $\ell\in\Sigma$ quadratic reciprocity and the congruence modulo
$M$ imply $\chi_i(\ell)=(-1)^{(\ell-1)/2}(\frac{-1}{\ell})=1$.

Factor $r=s t^2$ with $s$ squarefree as above and $t$ a positive unit.
Replacing $(a,c)$ by $(a/t,c/t)$ preserves the characters of $a$ and
reduces us to $r=s$. Then $a\equiv\pm w_i\bmod p_i$. Let $e_i=1$ for the
positive sign and $e_i=0$ for the negative sign. As $w_i$ is a square and
$p_i\equiv3\bmod4$, we have $\chi_i(a)=(-1)^{1+e_i}$. It suffices to check
\eqref{eq:tournament}.

Fix $i$ and set $D_i=D/p_i$ and $L_i=u_i+a v_i$. Then
\begin{equation}\label{eq:localnorm}
       L_i(u_i-a v_i)=-p_i\big(1-BD_i(c v_i)^2\big)\ne0 ,
\end{equation}
where the right-hand side is nonzero since $BD_i$ has odd valuation
at any $p_j$ with $j\ne i$. We apply Hilbert reciprocity over $\Q$ to
$(BD_i,L_i)$. The real symbol is one since $BD_i$ is positive.

Fix $\ell\in\Sigma$ and suppose that $BD_i$ is not a local square. It
has the same square class as $-BD$, since $-p_i$ is a local square.
If $v_\ell(a)<0$ for odd $\ell$, or $v_2(a)\le-2$ for $\ell=2$, then
\[
                    1-s/a^2=-BD(c/a)^2
\]
is a nonzero local square, a contradiction. Hence $L_i$ is congruent
to one modulo $\ell$ for odd $\ell$ and modulo eight for $\ell=2$. In
either case $L_i$ is a local square.

At any prime outside $\Sigma$ distinct from all the $p_j$, both
entries are units unless $L_i$ vanishes modulo that prime. In the
latter case, $BD_i$ is a local square by \eqref{eq:localnorm}.

At $p_i$, if $BD_i$ is a nonsquare unit, the factor in parentheses in
\eqref{eq:localnorm} is a unit. As $u_i+v_i w_i\equiv0\bmod p_i$ and
$u_i\not\equiv0\bmod p_i$, we obtain $v_{p_i}(L_i)=e_i$.
Whether or not $BD_i$ is a square at $p_i$, the local symbol is
$\chi_i(BD_i)^{e_i}=\prod_{j\ne i}\chi_i(p_j)^{e_i}$. At $p_j$ with
$j\ne i$, the element $L_i$ is a unit by \eqref{eq:localnorm}, and
the symbol is $\chi_j(L_i)=\chi_i(p_j)^{e_j}$ by \eqref{eq:roots}.

Multiplying the local symbols and using the prescribed values of
$\chi_i(p_j)$, we obtain the equations in \eqref{eq:tournament}. Thus
all the $e_i$ agree, as required.
\end{proof}

For comparison, take $\Sigma=\{2,3\}$, $p=863$ and $q=1823$. Both primes
satisfy the required congruence modulo $96$, but the characters need not
agree. Indeed,
\[
       3347^2+2pq=3^{15},\qquad
       3347^{431}\equiv-1\pmod p,\qquad
       3347^{911}\equiv1\pmod q .
\]

\section{Symmetries of quantum multiplication}
\label{sec:rotation}

On a smooth projective model of a cubic the rank of middle cohomology can
be arbitrarily large. To construct the lattices in
Proposition~\ref{prop:path}, we look for the largest subspace containing
$T_\Q$ whose rotations preserve the genus-zero Gromov--Witten invariants.

Fix $X_0$ as in Lemma~\ref{lem:atom}. For any smooth projective fourfold
$M$ birational to $X_0$, set
\[
 \mathcal D_M=\operatorname{im}\bigl(\operatorname{Sym}^2 H^2(M,\Q)
                  \xrightarrow{\smile} H^4(M,\Q)\bigr),
 \qquad E_M=\mathcal D_M^\perp .
\]
Since $H^2(M,\Q)$ is spanned by divisors, $E_M$ is primitive for every
ample class. It is polarized by the intersection form and contains $T_\Q$.
By a \emph{rotation} of a nondegenerate subspace of middle cohomology we
mean an element of its complex special orthogonal group acting as the
identity on its Poincar\'e orthogonal complement in total cohomology. We
consider primary genus-zero Gromov--Witten tensors with at least three
insertions.

Here and below, a collection of diagrams is \emph{bounded} if its members
belong to finitely many families of finite type. They may correspond to
arbitrary subsets of the bases. For constructions involving finitely many
schemes and morphisms of finite presentation on a geometric generic fibre,
we spread out over a dense open after a generically finite base change and
argue by Noetherian induction on the complement. This applies in particular
to resolutions, compactifications and choices of irreducible components. We
use functorial resolution as in \cite[Theorems~1.1 and~6.1]{BMT}.

\begin{proposition}\label{prop:rotation-small}
There is a largest nondegenerate rational subspace $W_M\subset E_M$
containing $T_\Q$ whose rotations preserve the genus-zero tensors. It is a
Hodge substructure of rank at most $23$, and $W_M\cap T_\Q^\perp$ consists
of Hodge classes.

In a bounded family only finitely many spaces $W_M$ occur up to
the identifications of cohomology along paths in the base.
In particular,
\[
                   L_M=W_M\cap H^4(M,\Z)_{\rm free}
\]
is a small lattice with bounds uniform in the family and independent
of $d$. On a cubic, $L_M$ is the primitive fourth cohomology.
\end{proposition}

\subsection{The blowup formula and equivariance}
We first prove that rotations of $T_\Q$ preserve the tensors. Since a weak
factorization involves both blowups and blowdowns, we need equivariance of
the blowup formula in classical cohomology coordinates in both directions.

The pushforward of the virtual class under evaluation is algebraic
\cite[Theorem~6]{BehGW}, so the tensors are rational and of Hodge type
$(0,0)$ up to Tate twist. We use the dimension, unit, divisor and splitting
axioms of \cite[Theorem~4.3]{LTGW}.

In positive curve degree, the primary divisor equation holds for
every class in $H^2$. Indeed, the virtual class pulls back under the
morphism forgetting one marking \cite[Axiom~IV]{BehGW},
\cite[Theorem~4.3(3)]{LTGW}, and the integral of the evaluation class
along the universal curve is its pairing with the curve class.

We index the Novikov variables $Q^\beta$ by curve classes in
$H_2(-,\Z)$ modulo torsion, summing over the finitely many lifts in
\cite{Iri}. This convention is compatible with pushforward and the
divisor pairing and agrees with numerical equivalence when $H^2$ is
algebraic. Only finitely many effective classes have bounded ample
degree, by boundedness of cycles.

A graded ring isometry fixing divisor classes fixes the Novikov degrees.
Indeed, in dimension $n\ge2$, hard Lefschetz identifies the Poincar\'e
dual of a curve class with $h^{n-2}\delta$, where $h$ is an ample class
and $\delta$ is a rational $(1,1)$-class, hence a rational divisor
class. In dimension one the assertion is immediate.

For a degree-preserving isometry $g$ acting trivially on curve
classes, invariance of the tensors is equivalent to
\[
        g(a\star_t b)=ga\star_{gt}gb .
\]
Here $t=\sum_a t^a\phi_a$ ranges over all cohomology, with
anticommuting coordinates for odd classes and the signs of
\cite[\S2.3]{Iri}. Pairing with a third class and comparing Taylor
coefficients, we recover all the tensors.

Let $\pi\colon\widetilde M\to M$ be the blowup of a smooth
projective variety of arbitrary dimension along a smooth connected
centre $i\colon Z\hookrightarrow M$ of codimension $r\ge2$.
Let $j\colon D\hookrightarrow\widetilde M$ and $\rho\colon D\to Z$
denote the exceptional divisor and its projection, respectively,
and set $p=c_1(\mathcal O_D(1))$. The classical splitting
\[
 H^*(\widetilde M)=\pi^*H^*(M)\oplus
             \bigoplus_{l=0}^{r-2}j_*(p^l\rho^*H^*(Z))
\]
is integral, with Tate twist $(-l-1)$ on the copy of $H^*(Z)$
indexed by $l$ \cite[(1)]{Gue}. We usually work over $\Q$.

In the decomposition of the quantum connection in
\cite[(5.38)--(5.40)]{Iri} the Novikov variables are related by
\begin{equation}\label{eq:rotation-novikov}
 \widetilde Q^{\widetilde\beta}\longmapsto
       Q^{\pi_*\widetilde\beta}q^{-[D]\cdot\widetilde\beta},
 \qquad
 Q_Z^\gamma\longmapsto
       Q^{i_*\gamma}q^{-c_1(N_{Z/M})\cdot\gamma/(r-1)}.
\end{equation}
The first substitution is injective on graded series, since the two
exponents recover $\widetilde\beta$ modulo torsion by the integral blowup
formula. For well-definedness we use the grading of \cite[\S\S2.2--2.3 and
5.5]{Iri}
\[
 \deg Q^\beta=2c_1(M)\cdot\beta,\qquad
 \deg q=2(r-1),\qquad \deg t^a=2-\deg\phi_a,\qquad \deg z=2 .
\]
In each homogeneous entry, the powers of $Q$, of the parameters and
of $z$ determine the power of $q$.

For the second substitution, each projected degree receives only finitely
many contributions even if $i_*$ is not injective, since an ample divisor
on $M$ remains ample on $Z$.

After these substitutions, we work over $K=\C((q^{-1/s}))$, with $s$
as in \cite[(5.11)]{Iri}. By \cite[Theorem~5.18]{Iri}, there is a
parameter map
\[
 F(\widetilde t)=(\tau(\widetilde t),\varsigma_0(\widetilde t),
                    \ldots,\varsigma_{r-2}(\widetilde t))
\]
and an isomorphism $\Psi(\widetilde t)$ from the quantum connection
of $\widetilde M$ to the pullback by $F$ of the direct sum of the
quantum connection of $M$ and $r-1$ copies of that of $Z$. Both
$\Psi$ and $\Psi^{-1}$ are regular at $z=0$ since $\C[z]((q^{-1/s}))$
embeds in $K[[z]]$.

We use the superscript $\circ$ for evaluation at $Q=\widetilde t=0$,
keeping $q$ as a variable. Since the Jacobian of $F$ at this point is
invertible over $K$, $F-F^\circ$ is a formal change of coordinates
over $K[[Q]]$ \cite[Theorem~5.18(7) and \S5.8.2]{Iri}. By
\cite[Theorem~5.18(6)]{Iri},
\[
 \tau^\circ=O(q^{-1}),\qquad
 \varsigma_j^\circ=-(r-1)\lambda_j\,1_Z+h_{Z,j}
                        +O(q^{-1/(r-1)}),
\]
where $\lambda_j$ is a nonzero scalar multiple of $q^{1/(r-1)}$ and
$h_{Z,j}$ is a complex multiple of $c_1(N_{Z/M})$ \cite[(5.19)]{Iri}.

The product is invariant under translation along the unit. Translation by
$h_{Z,j}$ multiplies the term of degree $\gamma$ by $\exp(\int_\gamma
h_{Z,j})$, and the remaining shifts have positive $q^{-1/s}$-adic order.
Evaluation at $F$ is therefore well defined \cite[Remark~2.3 and discussion
after (5.36)]{Iri}.

The following uniqueness lemma reduces equivariance of the decomposition to
equivariance at the origin.

\begin{lemma}\label{lem:rotation-gauge}
Let $w$ denote formal parameters of either parity, and let $H$ be an
integral ample class on $M$. Set $\partial_H
Q^\beta=(H\cdot\beta)Q^\beta$. Consider two connections $d+z^{-1}A$
and $d+z^{-1}A'$ in the $w$ directions and along $\partial_H$, with
matrices $A,A'$ over $K[[Q,w]]$. Suppose that the $\partial_H$
matrices $N,N'$ at $Q=w=0$ are nilpotent. If an intertwiner $R$ over
$K[[Q,w]][[z]]$ satisfies $R(0,0,z)=G$ independently of $z$, then
$R=G$.
\end{lemma}
\begin{proof}
Contract $z\,dR=RA-A'R$ with $\delta=\partial_H+\sum_a w^a\partial_{w^a}$.
The weight $n=H\cdot\beta+|I|$ of a nonconstant monomial $Q^\beta w^I$ is
positive. Arguing by induction on $n$, suppose that all coefficients of
smaller positive weight in $R$ vanish. The coefficient $S$ of this monomial
then satisfies
\[
 nzS=SN-N'S+B,\qquad B\ \text{independent of }z .
\]
For $S=\sum_{k\ge0}S_kz^k$, we obtain $S_k=(S_{k+1}N-N'S_{k+1})/n$
for all $k\ge0$. The operator $B'\mapsto (B'N-N'B')/n$ is nilpotent as a
sum of commuting nilpotents. Iteration forces $S_k=0$ for all $k$.
\end{proof}

\begin{lemma}\label{lem:rotation-blowup}
Let $g_M,g_Z$ be isometries of cohomology that preserve degrees, cup
products and units and fix all divisor classes. Assume that they
intertwine $i^*,i_*$ and that $g_Z$ fixes the Chern classes of
$N_{Z/M}$. Let $g$ denote their action in the classical splitting and
$G=g_M\oplus g_Z^{\oplus(r-1)}$ their action on the external direct
sum.

If $g_M,g_Z$ preserve the genus-zero tensors, then $g$ preserves
them as well, and
\[
  F(g\widetilde t)=GF(\widetilde t),\qquad
  \Psi(g\widetilde t)g=G\Psi(\widetilde t).
\]
Conversely, if $g$ preserves the tensors and $g_Z=1$, then $g_M$
preserves them.
\end{lemma}
\begin{proof}
In classical coordinates $g$ fixes divisors and preserves integration.
Compatibility with cup products follows from the projective bundle
relation, the identities $j^*\pi^*=\rho^*i^*$, $j^*j_*a=-pa$ and the excess
formula
\[
 \pi^*i_*u=j_*\!\left(c_{r-1}(\rho^*N_{Z/M}/\mathcal O_D(-1))
                              \rho^*u\right).
\]

We first show, without assuming invariance of the tensors, that
\[
             GF^\circ=F^\circ,\qquad G\Psi^\circ=\Psi^\circ g .
\]
We follow the calculation of the initial conditions in
\cite[(5.44)--(5.46)]{Iri}. Restrict the lifts in \cite[(5.23)]{Iri} to
the old fixed component and to $Z$, setting the equivariant parameter
equal to zero only on the former. By \cite[(3.6) and the calculation
after (5.27)]{Iri}, the resulting pairs are
\[
 \pi^*x\longmapsto(x,i^*x),\qquad
 j_*(p^l\rho^*u)\longmapsto(0,(-1)^l\eta^{l+1}u),
\]
where $\eta$ is the equivariant parameter.

On the old component one adds to the first entry a sum of Gysin images
of products of the second entry with characteristic classes of $N_{Z/M}$.
On the centre the transforms use only scalar operations in $\eta$
and multiplication by characteristic classes of $N_{Z/M}$
\cite[\S4.2.3]{Iri}. Hence both commute with the prescribed actions.

For the unit, the right-hand sides of \cite[(5.44)]{Iri} are
\[
 1+O(q^{-1}),\qquad q_{Z,j}e^{h_{Z,j}/z}
                       \bigl(1+O(q^{-1/(r-1)})\bigr).
\]
Here $q_{Z,j}$ is the scalar in \cite[(5.19)]{Iri}. Divide the second
expression by $q_{Z,j}e^{h_{Z,j}/z}$ and take the $q^{-1/(r-1)}$-adic
logarithm with respect to cup product. By \cite[(5.45)]{Iri}, adding
$h_{Z,j}$ to the coefficient of $z^{-1}$ recovers
$\sigma_j^\circ=\varsigma_j^\circ+(r-1)\lambda_j1_Z$. Thus the action
fixes $\sigma_j^\circ$ and, by the same argument on the old factor,
$\tau^\circ$. This proves $GF^\circ=F^\circ$. Cancelling the exponentials
of $\tau^\circ/z$ and $\sigma_j^\circ/z$ in the two identities yields
$G\Psi^\circ=\Psi^\circ g$.

Assume now that $g_M$ and $g_Z$ preserve the tensors. In the
shifted coordinates define $h$ by $F\circ h=GF$. Then $h^\circ=0$.
The map
\[
                 R=\Psi(h(\widetilde t))^{-1}G\Psi(\widetilde t)
\]
intertwines the connection of $\widetilde M$ with its
pullback by $h$ in the parameter directions and along $\partial_H$.
Indeed, the external products are equivariant, and the additional
terms in the logarithmic direction are multiplication by the fixed
classes $H,i^*H$ on the respective factors
\cite[(5.41)--(5.43)]{Iri}.

Both logarithmic matrices at the origin are cup product with $\pi^*H$.
Indeed $\partial_Hh$ vanishes there, and the only possible contributions of
positive degree come from exceptional curves. These disappear by the
divisor equation since they pair trivially with $\pi^*H$. In particular the
two matrices are nilpotent. As $R^\circ=g$, Lemma~\ref{lem:rotation-gauge}
implies $R=g$.

Apply this identity of connections to the unit. Cancelling the fixed
divisor terms leaves $dh=g\,d\widetilde t$ in every chosen direction. Thus
$h-g\widetilde t$ is independent of the parameters and has no positive
Novikov terms by ampleness. Its initial value vanishes, so $h=g\widetilde
t$. This proves both identities. In the parameter directions we obtain
equivariance of quantum multiplication, separately in each curve class by
\eqref{eq:rotation-novikov}.

Conversely, suppose that $g$ preserves the tensors and $g_Z=1$. Then
\[
                   R=\Psi(g\widetilde t)g\Psi(\widetilde t)^{-1}
\]
intertwines the external connections pulled back by $F$ and
$F\circ g$, and $R^\circ=G$. At $Q=0$ only degree zero contributes on
the external factors. Their initial logarithmic matrices act by cup
product with $H$ and $i^*H$, respectively. Applying the lemma again,
we obtain $R=G$. The intertwining identity on the external unit
implies $d(F\circ g)=G\,dF$ and hence $F\circ g=GF$ as above.

The derivatives of $F$ form a basis, so the external products are
equivariant in the shifted coordinates. On the old factor,
translation by $\tau^\circ$ is invertible over the power series ring
in $q^{-1/s},Q$ and the parameters since $\tau^\circ=O(q^{-1})$.
Hence $g_M$ preserves all the tensors on $M$.
\end{proof}

\begin{corollary}\label{cor:rotation-T}
On every smooth projective fourfold $M$ birational to $X_0$, the
rotations of $T_\Q$ preserve the genus-zero tensors.
\end{corollary}
\begin{proof}
On $X_0$ the tensors are invariant under the full orthogonal group of
primitive fourth cohomology by deformation invariance and the monodromy
calculation for smooth cubics \cite[Theorems~3.6 and~3.7(i)]{Hu}. Indeed,
monodromy preserves the degree, which determines the curve class since
the class of a line generates $H_2(X_0,\Z)$.

Choose a smooth projective weak factorization as in
\cite[Theorem~0.1.1]{AKMW}, identifying the copies of $T$ at each step by
pullback as in Lemma~\ref{lem:atom}. First, the rotations preserve the
ordinary cohomology algebra on every model. Indeed, $H^1=H^7=0$, $H^2$ is
algebraic and $T_\Q\perp\mathcal D_M$. A nonzero triple intersection
involving $T_\Q$ must therefore be a middle pairing with a unit insertion.

If the centre is a point or a curve, then $i^*T_\Q=0$ for dimension
reasons. For a surface the same vanishing follows from
$T_\Q\perp[Z]$. Thus, by Poincar\'e duality, the rotations intertwine
both $i^*$ and $i_*$ with the identity on the centre. We may
therefore apply Lemma~\ref{lem:rotation-blowup} in either direction.
\end{proof}

\subsection{The multiplicity of the Euler eigenvalue}
With the parameter restricted to Hodge classes, quantum multiplication by
the Euler element acts on $T_\Q$ by a scalar. We use the generic
multiplicity of this eigenvalue to bound the rank in
Proposition~\ref{prop:rotation-small}.

For a smooth projective variety $M$, restrict the parameter $t$ to
the space $\Hdg(M)$ of rational even Hodge classes. Let $C_M(t)$
denote quantum multiplication on \emph{all even cohomology} by
the Euler element \cite[(2.3)]{Iri}
\[
       \mathcal E_M(t)=c_1(M)+
            \sum_a(1-\deg\phi_a/2)t^a\phi_a ,
       \qquad t=\sum_a t^a\phi_a ,
\]
where the $\phi_a$ now form a homogeneous basis of $\Hdg(M)$.

Series in these parameters and the effective Novikov monomials form a
domain. Indeed, ordering the effective classes first by ample degree and
then lexicographically defines a translation-invariant well-order, so
leading coefficients multiply.

Assume that $T_\Q$ is a nondegenerate Hodge substructure of rank $21$
in even middle cohomology, that it contains no nonzero rational Hodge
classes and that its rotations preserve the tensors. Since orthogonal
projection onto $T_\Q$ annihilates $\Hdg(M)$, the rotations fix both
$t$ and $\mathcal E_M(t)$. Their standard representation is
absolutely irreducible and occurs with multiplicity one. Hence
$C_M(t)$ acts on $T_\Q$ by a scalar $\lambda_M(t)$.

We define the \emph{generic Euler multiplicity} of this scalar by
\[
 m_M=\operatorname{ord}_{y=0}
      \det\!\bigl(y\,\mathrm{id}-(C_M(t)-\lambda_M(t)\,\mathrm{id})\bigr).
\]
This is the algebraic multiplicity over the fraction field. Since
$\lambda_M$ is the trace on $T_\Q$ divided by $21$, we can compute
the multiplicity in the series ring itself. Euler multiplication has
degree two, so the polynomial is homogeneous for $\deg y=2$.

\begin{lemma}\label{lem:rotation-multiplicity}
If the rotations of $T_\Q$ on $M$ and of $\pi^*T_\Q$ on
$\widetilde M$ preserve the respective tensors, then
$m_{\widetilde M}=m_M$. In particular, $m_M\le24$ on every smooth
projective fourfold birational to $X_0$.
\end{lemma}
\begin{proof}
To compare the two multiplicities we need the restriction of $F-F^\circ$ to
be a change of Hodge parameters (cf.\ \cite[Proposition~14]{Gue} for
$\Psi$).

Consider the Hodge circle on $H^*(M,\mathbf R)\oplus H^*(Z,\mathbf R)$,
acting by $u^{a-b}$ on type $(a,b)$ for $|u|=1$. Let $B$ be the smallest
algebraic subgroup of $\mathrm{GL}(H^*(M,\Q)\oplus H^*(Z,\Q))$ over
$\Q$ containing this circle in its real points. It preserves each
summand with its grading, cup product, unit, pairing and genus-zero
tensors. It fixes the divisor classes and the Chern classes of the
normal bundle and commutes with the restriction and Gysin maps. These
conditions are rational and hold on the circle since Tate twists have
trivial action. Under the classical splitting, the action of $B$ on
$H^*(\widetilde M,\mathbf R)$ restricts on this circle to the Hodge
action.

On each space the $B$-invariants over $\Q$ are precisely the rational Hodge
classes, since the stabilizer of a rational vector is defined over $\Q$.
Invariants commute with scalar extension to $K$, being the kernel of the
difference between the coaction and the trivial coaction. By
Lemma~\ref{lem:rotation-blowup}, $B$ fixes $F^\circ$ and acts equivariantly
on the change of parameters $F-F^\circ$ and its inverse. Restricting both
to invariants proves the assertion.

Let $\Psi_0=\Psi|_{z=0}$. Taking the coefficient of $z^{-1}$ in the
intertwining identity for the $z\partial_z$ connections
\cite[(5.41)--(5.43)]{Iri}, we obtain on even cohomology
\[
 \Psi_0 C_{\widetilde M}(\widetilde t)\Psi_0^{-1}
     =C_M(\tau)\oplus\bigoplus_{j=0}^{r-2}C_Z(\varsigma_j),
\]
with the Novikov substitutions of \eqref{eq:rotation-novikov}.

Consider the composite of $\Psi_0|_{\pi^*T_\Q}$ with projection to the old
summand followed by orthogonal projection to $T_\Q$. Its initial value is
$\mathrm{id}+O(q^{-1})$ by \cite[Theorem~5.18(4)]{Iri}, so it is
invertible. The last projection commutes with $C_M(\tau)$ by
self-adjointness and invariance of $T_\Q$. Thus the eigenvalue on
$\pi^*T_\Q$ is $\lambda_M(\tau)$ after substitution.

None of the centre factors contributes to its multiplicity. At
$Q=\widetilde t=0$ the old factor has spectrum $\{0\}$, whereas the $j$th
centre factor has spectrum $\{-(r-1)\lambda_j\}$ by
\cite[Remark~5.21]{Iri}.

It remains to check that the substitutions preserve the orders in
$y$. For $\widetilde M$ this follows from graded injectivity in
\eqref{eq:rotation-novikov}. For $M$ we translate by $\tau^\circ$ as
in Lemma~\ref{lem:rotation-blowup}, adjoin the centre coordinates and
apply the invertible change of Hodge parameters. Thus $m_{\widetilde
M}=m_M$.

We can specialize to $t=0$, $Q=1$ on a cubic fourfold, since at $t=0$ the
dimension axiom bounds the degree with respect to the line class. On a very
general cubic, Euler multiplication at this point vanishes on primitive
cohomology and has a generalized zero eigenspace of dimension $24$
\cite[Lemma~6.11 and Corollary~6.12]{KKPY}. By deformation invariance this
also holds on $X_0$. Specialization cannot decrease the order in $y$, so
$m_{X_0}\le24$. Lemma~\ref{lem:atom} and Corollary~\ref{cor:rotation-T}
allow us to apply the preceding argument at every step of a weak
factorization.
\end{proof}

\subsection{Construction of the lattice}
\begin{proof}[Proof of Proposition~\ref{prop:rotation-small}]
Let $\mathfrak g_M\subset\mathfrak{so}(E_M)$ be the common infinitesimal
stabilizer of the tensors, acting trivially on $E_M^\perp$ in total
cohomology. As an intersection of kernels of infinitesimal actions on Hodge
tensors it is a Hodge substructure of $\operatorname{End}(E_M)$. Set
$C=E_M\cap T_\Q^\perp$. By Corollary~\ref{cor:rotation-T}, $\mathfrak g_M$
contains $\mathfrak{so}(T_\Q)$. Under the adjoint action of this subalgebra
we have
\[
 \mathfrak{so}(E_M)\simeq
 \bigwedge^2T_\Q\oplus(T_\Q\otimes C)\oplus\bigwedge^2 C .
\]
The three summands are the adjoint, standard and trivial isotypic
components, respectively. The decomposition respects Hodge structures
up to the common Tate twist. By complete reducibility and absolute
irreducibility of the standard representation, the middle component
of $\mathfrak g_M$ is $T_\Q\otimes V$ for a rational subspace
$V\subset C$. Contracting with $T_\Q^\vee$, we see that $V$ is a
Hodge substructure and hence nondegenerate.

Choose $t_0\in T_\Q$ of nonzero square. The bracket of $t_0\wedge v$
and $t_0\wedge v'$ is, up to sign, $(t_0,t_0)v\wedge v'$. Thus
$\mathfrak g_M$ contains $\mathfrak{so}(W_M)$ for $W_M=T_\Q\oplus V$.
Bracketing with $T_\Q\otimes V$ shows that the component of
$\mathfrak g_M$ in $\mathfrak{so}(C)$ preserves $V$. Subtracting its
action on $V$, we obtain
\[
 \mathfrak g_M=\mathfrak{so}(W_M)\oplus\mathfrak h,
 \qquad \mathfrak h\subset\mathfrak{so}(C\cap V^\perp).
\]
Since $\mathrm{SO}(W_M)$ is connected, it preserves the tensors. To
see maximality, observe that $\mathfrak g_M T_\Q$ spans $W_M$. Any
other such space $W'$ is spanned by $\mathfrak{so}(W')T_\Q$ and is
therefore contained in $W_M$.

We bound $\dim W_M$ by working over an algebraic closure $\Omega$ of the
fraction field of the series ring in Hodge parameters and Novikov
monomials. Let $U\subset W_M\otimes\Omega$ be the orthogonal complement of
the projection of $t$ to $W_M$. If nonzero, the projection has nonzero
square by independence of the parameters and positivity on rational Hodge
classes in $W_M$. Thus $U$ is nondegenerate, has codimension at most one
and contains $T_\Q\otimes\Omega$.

We claim that $\mathrm{SO}(U)$ acts by automorphisms of the even quantum
algebra at $t$. As $U$ depends on the parameters, take a basis of
$\mathfrak{so}(U)$ over the fraction field and clear denominators. The
resulting matrices annihilate $t$. Since they infinitesimally preserve the
tensors, they also preserve infinitesimally each contraction with $t$ in
all but three slots. We can sum the identities in the series ring and then
pass to the larger field. The claim follows by connectedness.

As an $\mathrm{SO}(U)$-module the algebra decomposes as $A\oplus U$,
with $A$ the fixed subalgebra. The standard representation occurs
once, has a unique invariant bilinear form up to scale and has no
invariant trilinear form. Thus
\[
 a\star u=\chi(a)u,\qquad
 u\star v=(u,v)\xi,\qquad a\in A,\quad u,v\in U ,
\]
for a character $\chi\colon A\to\Omega$ and an element $\xi\in A$. By
the Frobenius property, $(\xi,1)=1$. By associativity,
$a\star\xi=\chi(a)\xi$ and $\chi(\xi)=0$. To see the second equality,
compare $(u\star u)\star v$ with $u\star(u\star v)$ for orthogonal
nonisotropic $u,v$.

Since $\mathcal E_M(t)\in A$ and $T_\Q\otimes\Omega\subset U$, we
have $\chi(\mathcal E_M(t))=\lambda_M$. In addition to $U$, the line
$\Omega\xi\subset\ker\chi$ and the quotient $A/\ker\chi$ each
contribute one to the algebraic multiplicity of $\lambda_M$. Thus by
Lemma~\ref{lem:rotation-multiplicity},
\[
                \dim W_M+1\le\dim U+2\le m_M\le24 .
\]
In particular, $\dim V\le2$.

If $V$ had a Hodge type other than $(2,2)$, this type and its conjugate
would exhaust $V$. Then $W_M$ would contain no nonzero rational Hodge
class, so $U=W_M\otimes\Omega$ would have dimension $23$, contrary to the
inequality above.

For the finiteness assertion we work on a smooth connected stratum of the
parameter space over which the family is smooth and projective. In the
local systems of cohomology and curve classes all genus-zero tensors are
locally constant, with value zero in noneffective degrees. Over a smooth
curve this is \cite[Theorem~4.2$'$]{LTGW}. In higher dimension local
\'etale coordinates reduce the assertion to the curve case by varying one
coordinate at a time along algebraic curve sections. If the stratum
contains one of our models, constancy of Hodge numbers implies that $H^2$
is algebraic throughout. It follows that $\mathcal D_M$, $E_M$ and
$\mathfrak g_M$ are locally constant.

The nonabelian simple ideals of $\mathfrak g_M$ commute pairwise and have
zero centre, so their sum is direct. There are only finitely many of them.
Since $W_M$ is spanned by the images of $\mathfrak{so}(W_M)$ on $E_M$, it
belongs to a finite list even when $T_\Q$ varies on special Hodge loci.

Since the cohomology local system preserves the integral lattice
and the pairing, both the absolute determinants of $L_M$ and the
denominators of the orthogonal projectors are bounded. The inclusion
of $T$ is primitive by Lemma~\ref{lem:atom}, and the signature is
$(\rk L_M-2,2)$. On a cubic the full primitive orthogonal group
preserves the tensors, which proves the last assertion.
\end{proof}

\begin{remark}\label{rem:rotation-higher}
Let $M$ have even complex dimension $N\ge4$ and a marked ample
class. In Proposition~\ref{prop:rotation-small}, replace $E_M$ by the primitive
middle cohomology with respect to this class, with pairing
$(x,y)=(-1)^{N/2}\int_M x\smile y$. Assume that this space contains
a primitive integral copy of $T$, Hodge-isometric to $T$ after the
corresponding change of weight. Assume also that the rotations of
this copy preserve the tensors and that $m_M\le24$.

The same construction yields a subspace $W_M$ of rank at most $23$.
The orthogonal complement of $T_\Q$ in $W_M$ consists of Hodge
classes. The finiteness and lattice bounds hold in bounded polarized
families. Indeed, the signed form polarizes the locally constant
primitive space. Its orthogonal group is the same as that of the
ordinary pairing used in the multiplicity estimate. After a Tate
twist to weight four, $L_M$ with the signed form is a small lattice.

For a middle summand with the stated symmetry, Lefschetz primitivity
is automatic. Indeed, cup product with the ample class maps the
standard representation equivariantly to a trivial representation.
\end{remark}

\section{Comparison of lattices over a common base}\label{sec:compare}
\subsection{Birational maps and their graphs}\label{sub:ordinary}
Let $X_0$ be as in Lemma~\ref{lem:atom}. We compare the lattices of
Proposition~\ref{prop:rotation-small} on two smooth projective models of
$X_0$. In the Sarkisov factorization of Section~\ref{sec:links}, the
diagrams of links over a point, including their graphs, form a bounded
family. Over a positive-dimensional base we have a bound only on the
geometric generic diagram. Between successive links over points we must
therefore compare fibrations over a common field without a bound on the
degree of the birational map, even on the bases.

Let $M$ be a smooth projective fourfold birational to $X_0$. By a
\emph{marking} we mean a surjective projective morphism $g\colon M\to B$
with connected fibres and rationally connected geometric general fibre,
where $B$ is smooth and projective of dimension $1$, $2$ or $3$. We call
$M$ with finitely many such markings, possibly none, an \emph{ordinary end}
if the whole diagram varies in a bounded family.

\begin{proposition}\label{prop:compare}
Let $u\colon M\dashrightarrow M'$ be a birational map between
ordinary ends. There is a controlled comparison $L_M\to L_{M'}$
inducing $[\Gamma_u]_*$ on $T$ if either of the following conditions
holds.
\begin{enumerate}
\item The diagram, including the graph of $u$, is bounded.
\item For some pair of markings $g,g'$, the map $u$ identifies
the function fields of the bases under their respective embeddings.
\end{enumerate}
In case (2) we require no bound on the induced birational map
between the bases.
\end{proposition}

\begin{proof}[Proof of Proposition~\ref{prop:compare}(1)]
In a bounded collection of diagrams, stratify the bases so that the models
form smooth projective families and the cycles are flat. Their actions on
integral cohomology then belong to a finite list up to identification along
paths. By Proposition~\ref{prop:rotation-small} we may include the $W_M$ in
this list. Projections onto nondegenerate subspaces defined by the maps
therefore have bounded denominators.

The Hodge classes may vary even when a map $A$ between small lattices
belongs to a finite list. Nevertheless, $A^\dagger A$ has only finitely
many possible characteristic polynomials. The real span of the rational
Hodge classes is invariant under $A^\dagger A$ and positive definite. On
this subspace the square of the norm of $A$ is therefore bounded by the
spectral radius of $A^\dagger A$ on the whole space.

Compose $[\Gamma_u]_*$ with orthogonal projection to $W_{M'}$. The
preceding bounds apply to this composite, and Lemma~\ref{lem:atom}
identifies its restriction to $T$.
\end{proof}

\subsection{The graph pairing}\label{sub:graph}
In case~(2) of Proposition~\ref{prop:compare} we bound the graph pairing on
classes orthogonal to certain vertical cycles. For this estimate we allow
an arbitrary marking $g\colon M\to B$ without any boundedness assumption.
Set $n=\dim B$ and use rational cohomology. A class is supported on a
closed set if its restriction to the complement vanishes. Define
$P_g\subset H^4(M)$ as
follows.
\begin{itemize}
\item For $n=1$, let $P_g$ consist of the classes supported on
finitely many fibres.
\item For $n=2,3$, let $P_g$ be the sum of
$g^*H^2(B)\cdot H^2(M)$ and the space of classes supported over
closed subsets of codimension at least two in $B$.
\end{itemize}
We claim that the intersection form on the real $(2,2)$-part of $P_g^\perp$
is positive semidefinite. Since $H^2(M)$ is algebraic, so is $H^2(B)$ by
injectivity of pullback. The Lefschetz decomposition and the Hodge--Riemann
relations show that the negative index on the full real $(2,2)$-space is
$b_2(M)-1$. It suffices to find a subspace of $P_g$ of type $(2,2)$ whose
negative index plus nullity equals this number. Indeed, after splitting off
its nondegenerate part the radical is then maximal totally isotropic.

Fix very ample classes $L$ on $M$ and $A$ on $B$. Set
\[
 D=g^*A,\qquad E=\ker\bigl(D\cdot{}\colon H^2(M)\to H^4(M)\bigr).
\]
For $n=1$, let $r=\sum_{b\in B}(\#\{\text{components of
}g^{-1}(b)\}-1)$. For $n\ge2$, let $r$ be the number of prime
divisors mapping to points. We claim that
\[
 \dim E=
 \begin{cases}
  r+1 & n=1,\\
  r+b_2(B)-1 & n=2,\\
  r & n=3.
 \end{cases}
\]
We compute the kernel by the decomposition theorem and hard Lefschetz
\cite[Theorem~3.3.1(1)--(3), (5)]{dCM}. Let $\mathcal
P^j={}^{p}\!H^j(Rg_*\Q_M[4])$. A simple summand with support of dimension
$s$ contributes in degree $4+j-s$ to the cohomology of the fibre at a
general point of this support. For proper support the fibre has dimension
at most $3-s$, whence $j\le2-s$. For full support the bound is $j\le4-n$.
Thus for $j\ge2$, apart from skyscraper sheaves in $\mathcal P^2$, the only
possibilities are
\[
 \Q_B[1]\ \text{in }\mathcal P^3\ (n=1),\qquad
 \Q_B[2]\ \text{in }\mathcal P^2\ (n=2).
\]
Both come from the top cohomology of the smooth connected general fibre.
For $n=1$ its fifth cohomology vanishes by rational connectedness and
duality \cite[Theorem~30]{AK}.

To count the skyscraper summands in $\mathcal P^2$, observe that $H^6$ of a
fibre has dimension equal to the number of its three-dimensional
components. The perverse stalk bound excludes all $j<2$ from this group.
The constant summands account for one dimension when $n=1$ and none
otherwise. The skyscraper summands therefore have total rank $r$.

Now $\mathcal P^{-j}\simeq\mathcal P^j$ for $j>0$ by relative hard
Lefschetz. The splitting over $B$ in the derived category induces an
$H^*(B)$-linear splitting on hypercohomology. On the summand $\mathbb
H^{-2-j}(B,\mathcal P^j)$ of $H^2(M)$, multiplication by $A$ is injective
for $j>-2$ by hard Lefschetz on the base. For $j=-2$ the skyscraper
summands lie in the kernel. The only other contributions are $H^2(B)$ for
$j=-3$, $n=1$, and $A^\perp\subset H^2(B)$ for $j=-2$, $n=2$. This proves
the formula for $\dim E$.

We next describe the classes in $E$ using the form $(x,y)_L=\int_M L^2xy$,
of signature $(1,b_2(M)-1)$. Suppose $n=1$. For each reducible fibre the
intersection matrix of its components has nonnegative off-diagonal entries
and kills the multiplicity vector. Multiplying each row and column by the
corresponding multiplicity produces the negative of a weighted Laplacian.
As the intersection graph is connected, omitting one component from each
such fibre leaves $r$ classes spanning a negative definite subspace.

Multiplying these $r$ classes by $L$ we obtain a negative definite subspace
of $P_g$ orthogonal to $D H^2(M)$, since $D$ restricts trivially to each
fibre. The latter space is supported on fibres and totally isotropic of
dimension $b_2(M)-1-r$. This proves the claim for $n=1$.

Suppose $n\ge2$. The divisors over points have classes in $E\subset
D^\perp$. Since $(D,D)_L>0$, this orthogonal complement is negative
definite. In particular the classes are independent. Otherwise two
effective combinations without common components would have the same class,
necessarily nonzero by ampleness of $L$. Their pairing would be
nonnegative, contradicting negativity of the square of their common class.

When $n=2$, $E$ also contains $g^*(A^\perp)$. The divisors over points are
orthogonal to $g^*H^2(B)$, on which the form is a positive multiple of the
intersection form on $B$. Comparing dimensions we obtain all of $E$ in both
cases.

The two subspaces $LE$ and $D H^2(M)$ of $P_g$ are orthogonal. The first is
negative definite of dimension $\dim E$. On the second the pairing is
induced by $\int_M D^2xy$. For $n=2$, $D^2$ is a positive multiple of the
general fibre class. For $n=3$ it is represented by a smooth connected
surface cut out by two general members of the pulled-back system, by
Bertini's theorem and connectedness of the fibres. In either case the
restriction of $L$ is ample, so the index theorem for the surface shows
that $D H^2(M)$ has positive index one. Their orthogonal sum thus has
dimension $b_2(M)$ and positive index one, proving the claim.

Suppose that $u\colon M\dashrightarrow M'$ identifies the function fields
of the bases of two markings $g$ and $g'$. Resolve the graph of the induced
map between the bases by $B^+$ and take a smooth projective
common resolution $p\colon N\to M$, $q\colon N\to
M'$ with a morphism $h\colon N\to B^+$ compatible with both markings.
The geometric general fibre of $h$ is birational to that of $g$, and
the fibres of $h$ are connected by Stein factorization. We have
\[
 p_*P_h\subset P_g,\qquad q_*P_h\subset P_{g'} .
\]
Indeed, pushforward cannot increase the dimension of a support on the
base. For the product terms, every divisor on $B^+$ is a pullback
modulo exceptional divisors over subsets of codimension at least two,
so the projection formula applies. Thus, for real $(2,2)$-classes
$x\in P_g^\perp$ and $y\in P_{g'}^\perp$, the two pullbacks lie in
$P_h^\perp$. By Cauchy--Schwarz,
\[
 \big|([\Gamma_u]_*x,y)\big|=|(p^*x,q^*y)|
 \le (x,x)^{1/2}(y,y)^{1/2}.
\]

\subsection{Vertical divisors}\label{sub:vertical}
To apply the graph estimate to a subspace containing $T_\Q$, we need
$T_\Q\subset P_g^\perp$. We first determine on which vertical divisors the
restriction of $T$ can be nonzero.

A prime divisor is \emph{vertical} if it does not dominate the base.
We call a prime divisor \emph{visible} if $T$ restricts nontrivially
to a resolution of the divisor. Visibility is independent of the
resolution by injectivity of birational pullback. We shall need the
correspondence between visible vertical primes on $M$ and $M'$.
On $N$, Lemma~\ref{lem:atom} implies
\[
                p^*t=q^*[\Gamma_u]_*t\qquad(t\in T).
\]
Suppose a visible divisor on $M$ had centre of codimension at least two on
$M'$. On resolving its strict transform and the map to the centre, the
equality above would force the restriction of $T$ to factor through $H^4$
of a smooth projective variety of dimension at most two. This is impossible
since the latter group has type $(2,2)$ and $T_\Q$ has no Tate quotient.
The centre is therefore a divisor, birational to the original one and
visible by the same equality.

Verticality amounts to nontriviality of the valuation on the base field.
Thus $u$ identifies the visible vertical primes on the two models. Neither
this argument nor the graph estimate requires the models to belong to
bounded families. We shall use both facts in
Section~\ref{sec:stablecompare}.

Every vertical prime is uniruled. To see this, consider the evaluation maps
from $\overline M_{0,1}(M,\beta)$ for nonzero effective $\beta$ with
$D\cdot\beta=0$. Their images are closed \cite[Theorem~1 and \S1.3]{FP} and
together contain a dense open subset by rational connectedness of the
general fibre. Over $\C$ one of these countably many maps must be
surjective. All components of the stable map lie in one fibre. Starting
from the marking and following the contracted components, we find a
nonconstant rational curve through the marked point. For a general point of
a vertical prime this curve stays in the prime, which is a component of the
inverse image of its image.

To locate the visible vertical primes, consider a surjective morphism
$r\colon V\to S$ of smooth projective varieties with rationally
connected geometric general fibre and $\dim S\le2$. We have
\[
           H^2(V)=r^*H^2(S)+\operatorname{NS}(V)_\Q .
\]
Indeed, on the smooth locus of $r$ over the base, the filtration by base
differentials shows that every holomorphic two-form on $V$ descends, since
the general fibre has no forms of positive degree. For $\dim S=2$ the
descended form cannot have a pole along a divisor. If the order were
$k\ge1$, differentiation of a local parameter shows that the pullback would
have a pole of order $ek-e+1$ along a component of multiplicity $e$
dominating the divisor. Thus every rational Hodge complement of the
pullback is of type $(1,1)$.

Let $U\subset B$ be the smooth locus of the morphism on the base. All
fibres over $U$ are rationally connected by deformation invariance
\cite[Theorem~31]{AK}. A vertical prime meeting $g^{-1}U$ is therefore
generically the full inverse image of a prime divisor on $U$. Resolve the
image by $S$ and the prime by $j\colon V\to M$ so that $r\colon V\to S$ is
a morphism.

By the projection formula, $j^*T$ pairs trivially with divisors on
$V$. Hence $j^*T=0$ for $n\le2$.

For $n=3$ we have $g_*T=0$ since $H^2(B)$ is algebraic. Over a dense
open of $S$, $r_*j^*$ coincides with the restriction of $g_*$ by
smooth base change for integration along the fibres. Thus $r_*j^*T$
is supported on the boundary in $S$ and consists of divisor classes
by \cite[Corollary~8.2.8]{Del3}. Since $T_\Q$ has no Tate quotient,
$r_*j^*T$ vanishes. Pairing with $r^*H^2(S)$, we obtain $j^*T=0$ also
for $n=3$.

It follows that every visible vertical prime is a component of
\[
                       Y=g^{-1}(B\setminus U).
\]
For ordinary ends these divisors form a bounded family.

\begin{proof}[Proof of Proposition~\ref{prop:compare}(2)]
Suppose first that no vertical prime is visible. We seek a nondegenerate
subspace of $P_g^\perp$ containing $T_\Q$ whose projector has bounded
denominator. Let $Z\subset W_M$ be the subspace of classes restricting
trivially to resolutions of the divisorial components of $Y$ and orthogonal
to its surface components. For $n=1$ require also vanishing on one smooth
fibre. These conditions hold on $T_\Q$ and can be imposed in bounded
diagrams after stratification, finite base change and resolution. Since
$W_M$ is polarized, the Hodge subspace $Z$ is nondegenerate. Its orthogonal
projector has bounded denominator even on $H^4(M)$.

To see that $Z\subset P_g^\perp$, consider first classes supported on $Y$.
By \cite[Proposition~8.2.7 and Corollary~8.2.8]{Del3} applied to the
disjoint union of resolutions of the components, any degree-four class
supported on a proper closed subset of a smooth projective fourfold is a
sum of Gysin images from $H^2$ of resolutions of divisorial components and
multiples of the classes of surface components. Thus $Z$ is orthogonal to
all classes supported on $Y$. If $n=1$ this suffices, since identifications
along paths in $U$ commute with restriction to smooth fibres and hence the
restriction kernels agree.

For $n\ge2$ consider a surface meeting $g^{-1}U$ whose image has
codimension at least two in $B$. Over $U$ it must be the full inverse image
of a subset of codimension two, by smoothness and geometric integrality of
the fibres. Its class therefore differs from a pullback by a class
supported on $Y$. For $n=2$ the point class on $B$ is a multiple of $A^2$,
and for $n=3$ hard Lefschetz implies $H^4(B)=A H^2(B)$. Thus both the
pullbacks and the products in the definition of $P_g$ are orthogonal to
$W_M\subset E_M$.

Define $Z'$ in the same way and consider the composite
\[
       W_M\xrightarrow{\pr_Z} Z
       \xrightarrow{[\Gamma_u]_*} H^4(M')
       \xrightarrow{\pr_{Z'}} Z'\subset W_{M'} .
\]
The two projections fix the respective copies of $T$, and the
graph acts integrally. By the estimate over $B^+$, the composite
is a contraction on the real spans of Hodge classes. This proves
(2) when no vertical prime is visible.

Suppose now that a vertical prime is visible. We replace the comparison on
fourfolds by one on the rational quotients of a corresponding pair of
primes. A resolution of either prime is a uniruled threefold carrying a
nonzero holomorphic two-form. Otherwise its fourth cohomology would have
type $(2,2)$ by hard Lefschetz, contrary to visibility. Its maximal
rationally connected quotient has dimension at most two \cite[\S1, before
Corollary~1.4]{GHS}, hence exactly two by descent of two-forms. Let $S,S'$
be smooth minimal models of the two quotients. Since $p_g>0$ they are
nonruled, so the induced birational map is an isomorphism
$S\xrightarrow{\sim}S'$ by \cite[Proposition~II.16 and
Th\'eor\`eme~V.19]{Beau}.

Choose a resolution of the first prime with maps $j\colon V\to M$ and
$r\colon V\to S$. Set
\[
            R=r_*j^*\colon H^4(M,\Z)\to H^2(S,\Z)(-1).
\]
Since $j^*T\ne0$ pairs trivially with divisors, the description of
$H^2(V)$ implies $RT\ne0$. Thus $R$ is injective on $T_\Q$. In
particular, $p_g(S)>1$ by Lemma~\ref{lem:wittvertical}. Define $R'$
similarly, and let $v$ denote pushforward by the isomorphism $S\to
S'$. Then
\[
                  vRt=R'[\Gamma_u]_*t\qquad(t\in T).
\]
Indeed, on a common resolution of the two primes, the quotient maps
agree under this isomorphism. The restrictions of the two pullbacks
of $t$ also agree. By the projection formula, further resolution does
not change $R$.

We need bounds for the two diagrams defining $R$ and $R'$ separately. In
the bounded families of resolved primes, $h^{2,0}$ is locally constant and
the uniruled locus is open. For the latter assertion take a free rational
curve $a\colon\PP^1\to V$ in a smooth uniruled fibre \cite[Proposition~10
and Corollary~11]{AK}. Since $H^1(\PP^1,a^*T_V)=0$, the relative scheme of
maps is smooth over the base at $a$. Nearby curves remain free by
semicontinuity of $h^1(\PP^1,a^*T_V(-1))$, so nearby fibres are uniruled.

On each irreducible stratum resolve the map to the minimal quotient surface
over the geometric generic point. The resolution and the morphism spread
out over a finite cover of a dense open. After shrinking, the open locus of
smooth geometrically connected fibres of genus zero meets each surface.
Since $p_g>0$ persists, the surfaces are not uniruled. A rational curve
through a very general point must therefore be contracted, so the resulting
maps are rational quotients.

Minimality also persists. At a $(-1)$-curve the relative Hilbert scheme is
smooth over the base since $H^1(\PP^1,\mathcal O(-1))=0$. Such a curve
would deform to the geometric generic fibre, contradicting minimality
\cite[Th\'eor\`eme~II.17]{Beau}. We conclude by Noetherian induction.
Starting instead with a contraction on the geometric generic fibre of a
bounded family of smooth surfaces with $p_g>0$, the same argument bounds
the diagrams of contractions to minimal models.

Equip $H^2(S)(-1)$ and $H^2(S')(-1)$ with the negative intersection
form. Since $p_g(S)>1$, the class $K_S$ is effective and numerically
nonzero. It is also nef. Indeed, a curve of negative canonical degree
would have negative self-intersection and hence would be a
$(-1)$-curve by adjunction. By the index theorem, the negative
intersection form is positive semidefinite on
$\operatorname{NS}(S)_{\mathbb R}\cap
K_S^\perp$, even when $K_S^2=0$. Set
\[
       Z=\{x\in W_M:(Rx,K_S)=0\},\qquad L=R|_Z ,
\]
and define $Z',L'$ similarly. The Hodge subspaces $Z,Z'$ contain the
marked summands, and their projectors have bounded denominators.

Take adjoints on the full $H^2(S)(-1)$ and $H^2(S')(-1)$. Since $Z\cap
T^\perp$ has type $(2,2)$, $L^\dagger L$ preserves $T_\Q$ and acts there by
a scalar $\lambda\in\Q$ by the endomorphism condition. Both $(t,\bar t)$
and $(Lt,\overline{Lt})$ are negative for $0\ne t\in T^{3,1}$, so
$\lambda>0$. The identity for $vRt$ shows that $(L')^\dagger L'$ acts on
the other marked summand by the same scalar. Only finitely many such
scalars occur by boundedness of the adjoint composites.

It follows that the map
\[
 W_M\xrightarrow{\pr_Z} Z
       \xrightarrow{\lambda^{-1}(L')^\dagger v L} Z'
       \lhook\joinrel\longrightarrow W_{M'}
\]
has bounded denominator and agrees with $[\Gamma_u]_*$ on $T$. For
the denominator bound we use only the integrality of $v$.

To bound the norm, we use the fact that $v$ preserves canonical
classes. We may therefore apply Cauchy--Schwarz to the semidefinite
form. For $x,y$ in the real spans of the Hodge classes of $Z,Z'$,
respectively, we obtain
\[
 |(vLx,L'y)|^2\le
       (L^\dagger Lx,x)\big((L')^\dagger L'y,y\big).
\]
By the eigenvalue estimate in Section~\ref{sub:ordinary}, each factor
is at most a uniform constant times the squared norm of the corresponding
vector. Since $\lambda$ belongs to a finite subset of $\Q_{>0}$, the
comparison is controlled.
\end{proof}

\section{Conic bundles and hyperbolic reduction}\label{sec:conics}

For conic bundles we shall need a comparison that depends only on bounds
for the base threefold and the ramification divisor. We recover $T_\Q$ from
the double covers of the ramification components. By adding two
hyperbolic planes to the ternary form we can then realize $T$ in a
small lattice on a bounded family of quadric bundles.

\subsection{Ramification covers}\label{sec:incidence}
Let $B$ be a smooth projective rationally connected threefold. Fix a
quaternion class $\alpha\in\operatorname{Br}(\C(B))[2]$ whose conic has
function field isomorphic to $\C(X_0)$ over $\C$. Assume that its reduced
ramification divisor $D=\bigcup_i D_i$ has simple normal crossings. On each
$D_i$ the residue defines a quadratic extension. Choose a smooth projective
model $F_i\to D_i$ on which the involution $\iota_i$ is regular, for
instance by resolving the normalization functorially
\cite[Theorem~6.1]{BMT}. For a smooth projective surface let $H^2_{\rm tr}$
denote the orthogonal complement of the divisor classes in rational second
cohomology.

On an open subset $U\subset B$ containing all codimension-one points and
avoiding the crossings of $D$, choose a plane conic bundle representing
$\alpha$, smooth off $D$ with simple degeneration along $D\cap U$. This
means that the form has corank one there and its determinant vanishes
simply. Let $f\colon M\to B$ be a smooth projective compactification over
$B$. The proof of Lemma~\ref{lem:original} below also establishes the
existence of such a presentation after a suitable choice of $U$.

Over a general point of $D_i$ the cover labels the two geometric
lines of the conic. Denote the closure of this family of lines in
$F_i\times_B M$ by $\Gamma_i$ and its action on cohomology by the
same symbol.

Let $F=\coprod_i F_i$ with involution $\iota$, and set
\[
 A_F=H^2(F,\Q)^-,\qquad (x,y)_F=-\tfrac12\int_F xy,\qquad
 \Phi=\tfrac12\sum_i\Gamma_i\colon A_F\longrightarrow H^4(M,\Q).
\]
We measure denominators in the anti-invariant integral lattice. By
the index theorem applied to an invariant ample class, the signed
form is positive definite on the real span of the rational divisor
classes in $A_F$. Throughout this section we suppress Tate twists in middle
cohomology unless otherwise indicated.

\begin{proposition}\label{prop:quad}
Assume that the pairs $(B,D)$ vary in a bounded family. Then the models
$F_i$, their involutions and their maps to $B$ can be chosen in bounded
families. The map $\Phi$ is isometric on $H^2_{\rm tr}(F)^-$, and there is
a unique subspace $T_F\subset H^2_{\rm tr}(F)^-$ mapping isomorphically
onto $T_{M,\Q}$.

We can also choose a smooth projective model $Q\to B$ of a quadric
bundle in a bounded family, with $\dim Q=2m+2$ and $m=3$. With
respect to the pairing $(-1)^{m+1}\int_Q$, there is a small lattice
\[
 L_Q\subset H^{2m+2}(Q,\Z)_{\rm free},\qquad W_Q=L_Q\otimes\Q ,
\]
containing a primitive isometric copy of $T$. There are mutually
adjoint Hodge maps $A_F\rightleftarrows W_Q$ which induce inverse
isometries between $T_F$ and the marked rational summand, compatibly
with $\Phi$. Their denominators and their operator norms on the real
spans of rational Hodge classes are uniformly bounded.
\end{proposition}

\begin{lemma}\label{lem:original}
The distinguished summand on $M$ satisfies
\[
           T_{M,\Q}\subset
            \sum_i\Gamma_i\big(H^2_{\rm tr}(F_i)^-(-1)\big).
\]
In particular, $D\ne\varnothing$.

Let $Y$ be a smooth projective variety over $\C$ with a morphism
to $B$, and let $\Gamma$ be any correspondence supported on
$F_i\times_B Y$. If $j\colon Z\to Y$ is a morphism from a smooth
projective variety whose image in $B$ does not contain $D_i$, then
\[
                     j^*\Gamma_*H^2_{\rm tr}(F_i)=0.
\]
\end{lemma}

\begin{proof}
For the vanishing, consider the transpose of $j^*\Gamma_*$ in complementary
degrees. Its image in $H^2(F_i)$ is supported over the image of $Z$ in $B$,
hence on a proper closed subset of $F_i$. It consists of divisor classes by
\cite[Corollary~8.2.8]{Del3}, and the assertion follows by duality.

We shall also use the following consequence. Two correspondences from a
smooth projective surface have the same action on $H^2_{\rm tr}$ if their
restrictions to its generic point agree in the rational Chow group. Indeed,
spread out the rational equivalence over a dense open and apply
localization \cite[Tag~02RX]{Stacks} and the same support argument.

To prove the inclusion we pass to a standard conic bundle. This may
introduce exceptional ramification divisors over $B$. We first check that
their residue covers have geometric genus zero.

Realize a ramified exceptional valuation on a smooth projective model.
Principalize the base ideal of the rational map from $B$ to this model,
starting with $D$ and keeping the successive total boundaries
\cite[Theorem~1.3 and \S5.1]{BMT}. The centres are smooth with normal
crossings with the current boundary. Ramification at each stage lies on its
strict transform and the new exceptional divisor. The chosen valuation
first appears at a blowup with centre $C$ of codimension $c=2$ or $3$.

At the generic point of $C$, choose regular parameters
$x_1,\ldots,x_c$ adapted to the boundary. In quaternion symbols we
have
\[
 \alpha=\alpha_0+\sum_j(u_j,x_j)
               +\sum_{j<k}\epsilon_{jk}(x_j,x_k),
 \qquad \epsilon_{jk}\in\{0,1\},
\]
where the $u_j$ are units and $\alpha_0$ comes from the Brauer group
of the local ring. Indeed, successive residues compose to zero in the
mod-two Gersten complex, and unramified classes in degree two
identify with Brauer two-torsion \cite[Theorem~4.2]{BO},
\cite[\S\S2.3 and~3.1]{Aue}. Both statements hold after localization.

More explicitly, the residue at $x_j=0$ has even order away from the other
parameter divisors. At $x_j=x_k=0$ the two orders agree modulo two.
Subtracting $(x_j,x_k)$ with these parities leaves residues of even order
everywhere. As the regular local ring modulo $x_j$ is factorial, each
remaining square class has a unit representative. Lift it to $u_j$ and
subtract $(u_j,x_j)$ for each $j$. The resulting class is unramified.

On the exceptional divisor $\PP^{c-1}_{\C(C)}$ use coordinates
$z_j=x_j/x_c$ for $j<c$, with $z_c=1$. The tame symbols of $(u_j,x_j)$ and
$(x_j,x_k)$ are respectively $u_j|_C$ and $-z_j/z_k$ modulo squares. Up to
a scalar and a square, the new residue is therefore a squarefree monomial.
If a variable occurs, we can solve for it after adjoining the square root,
so the new field is purely transcendental over $\C(C)$. If none occurs, it
is rational over an extension of $\C(C)$ of degree at most two. In either
case the residue surface has geometric genus zero since $\dim C\le1$.

Now take a standard conic bundle $h\colon N\to B'$ birational to a
projective model of the generic conic over a projective birational morphism
$B'\to B$. Such a model exists by \cite[Theorem~1.13]{Sar} in the form of
\cite[Definition~1, Theorem~4 and Remark~1]{Oes}, since resolution is
available in characteristic zero. Both $N$ and $B'$ are smooth and
projective, $h$ is flat and the inverse image of each prime divisor is
irreducible.

A general discriminant fibre cannot be a double line. Indeed, the
derivatives tangent to the discriminant vanish on the line since the
equations there are squares. The normal derivative is a quadratic form and
vanishes somewhere on the line, contradicting smoothness of $N$. For two
distinct lines, smoothness at their intersection forces simple vanishing of
the determinant. The lines are conjugate at the generic point of each
discriminant prime by irreducibility.

Locally we can diagonalize the form as $\langle 1,-a,-\pi b\rangle$ with
$a,b$ units and $\pi$ a uniformizer. The two lines are labelled by the
square class $\bar a$, precisely the residue of $(a,\pi b)$. At smooth
fibres all diagonal entries can be taken to be units. Thus the discriminant
coincides with the ramification locus in codimension one. On the
isomorphism locus of $B'\to B$ we obtain the required presentation after
removing a subset of codimension at least two.

Let $\Delta\subset B'$ be the discriminant and
$\xi=c_1(\omega_{N/B'}^{-1})/2$. We claim that every $t\in T_{N,\Q}$ is
supported on $h^{-1}\Delta$. Indeed $H^2(B')$ and $H^4(B')$ are algebraic
by rational connectedness and the Lefschetz theorems. Since $T_\Q$ has no
Tate quotient,
\[
                      h_*t=0,\qquad h_*(\xi t)=0.
\]
Over $B'\setminus\Delta$, the classes $1,\xi$ restrict to a basis on
each fibre. By Leray--Hirsch, $t=h^*a+\xi h^*b$ there. The two
pushforwards restrict to $b$ and $a+(h_*\xi^2)b$, respectively. Thus
$a=b=0$, so $t$ is supported on $h^{-1}\Delta$.

For each component $E$ of $\Delta$ resolve $E$ by $i_E\colon\widetilde E\to
E\subset B'$ and choose a smooth projective model $\pi_E\colon
F_E\to\widetilde E$ of the residue cover with involution $\iota_E$. A
resolution of the incidence variety of lines maps to both $N$ and $F_E$,
say by $j_E\colon V_E\to N$ and $r_E\colon V_E\to F_E$. The generic fibre
of $r_E$ is the corresponding line over $\C(F_E)$. A point of a general
singular fibre away from the node determines its line, so $j_E$ resolves
$(h^{-1}E)_{\rm red}$. By Section~\ref{sub:vertical},
\[
 H^2(V_E)=r_E^*H^2_{\rm tr}(F_E)+\operatorname{NS}(V_E)_\Q .
\]
By \cite[Corollary~8.2.8]{Del3}, the kernel of restriction to the
complement of $h^{-1}\Delta$ is the sum of the Gysin images of the
groups $H^2(V_E)$. Modulo the images of $\Gamma_E=(j_E)_*r_E^*$ on
$H^2_{\rm tr}(F_E)$, this kernel has type $(2,2)$. Thus the sum of
these images contains $T_{N,\Q}$.

To isolate the anti-invariant parts, we use the identities
\[
 \pi_E^*(\pi_E)_*=1+\iota_E^*,\qquad
 \Gamma_E\pi_E^*=h^*(i_E)_*
\]
on transcendental classes. Indeed, the support argument reduces both
identities to the generic points of the source surfaces, where they follow
from the trace identity and the equality of the sum of the two lines with
the fibre. Now $(\pi_E)_*$ preserves transcendental classes, whereas
$H^4(B')$ is algebraic. Hence $\Gamma_E$ kills the invariant transcendental
part. The calculation of the geometric genus excludes the exceptional
primes, leaving only the anti-invariant parts over the strict transforms of
the $D_i$.

To return to $M$, consider the discrete valuation ring at the generic point
of $D_i$. We show that any isomorphism of the generic conics of $N$ and $M$
is defined over this ring. Both ternary forms split as a unimodular binary
form with anisotropic reduction and a line of valuation one. The action on
the complete anticanonical series lifts to a linear map $G$ with
$q'(Gv)=c\,q(v)$. Taking valuations in the determinant identity yields
$2\nu(\det G)=3\nu(c)$, so we can rescale $G$ to make $c$ a unit.

For each of the two forms, the lattice consists precisely of the
vectors on which the form takes integral values. Indeed, by
anisotropy the valuation of a nonzero binary value is twice the
minimum valuation of the two coordinates. A nonzero value of the last
term has odd valuation, so the two terms cannot cancel. Thus $G$
identifies the lattices and hence the local conic bundles.

The local isomorphism spreads out over a neighbourhood of each
generic discriminant point. The birational identification of residue
surfaces preserves $H^2_{\rm tr}$ by the blowup formula. After
matching the labellings, the graph from $N$ to $M$ carries the
remaining incidences to the $\Gamma_i$ over the generic points and
hence on transcendental classes. Lemma~\ref{lem:atom} identifies the
marked summands. This proves the inclusion, and $T\ne0$ forces
$D\ne\varnothing$.
\end{proof}

\subsection{A bounded quadric bundle}\label{sec:quad}
We construct the rank-seven quadratic bundle underlying $Q$ in
Proposition~\ref{prop:quad} from the residues of $\alpha$. The isotropic
flags used in hyperbolic reduction need not belong to a bounded family, so
we choose the compactification before choosing a flag.

Let $K=\C(B)$, $L=\mathcal O_B(D)$, and let $\ell$ be the section
of $L$ with divisor $D$. For $\alpha=(a,b)$, set
$q_3=\langle a,b,ab\rangle$. The associated conic represents
$\alpha$ since $-1$ is a square. We call an open subset \emph{big}
if its complement has codimension at least two.

\begin{lemma}\label{lem:quad-witt}
There is a big open $U_0\subset B$ disjoint from the crossings of
$D$ and a rank-seven $L$-valued quadratic bundle on $U_0$ which is
nonsingular off $D$ and has simple corank-one degeneration along
$D\cap U_0$. After division by $\ell$, the generic form is isometric
to $q_3\perp\mathbb H^{\perp 2}$, where $\mathbb H$ is a hyperbolic
plane. Over the generic point of $D_i$, the residue cover $F_i$
labels the two families of maximal planes. We can choose both the
open subset and the quadratic bundle in bounded families.
\end{lemma}

\begin{proof}
To avoid controlling the index of a Brauer lift in families, we allow lifts
of index greater than two. We construct rank-seven forms simultaneously for
all residue data satisfying a condition at the crossings. For the residues
of our conic we also prove uniqueness of the Witt class.

\smallskip\noindent\emph{The residue complex.} We use mod-two field
cohomology and suppress twists by roots of unity. Let $I$ be the
fundamental ideal of the Witt ring. Over a field $k/\C$ of
transcendence degree $r\le3$, every anisotropic form has rank at most
$2^r$. This follows by applying Tsen's theorem
\cite[Tag~03RD]{Stacks} over the subfield generated by the
coefficients of the form. Thus $I^{r+1}(k)=0$, since it is generated
by multiples of $(r+1)$-fold Pfister forms and every isotropic
Pfister form is hyperbolic.

We need exactness in degrees zero and one of the $L$-twisted Gersten--Witt
complex in filtration degree three. Omitting the coefficient lines, this is
the complex
\[
 0\longrightarrow I^3(K)\xrightarrow{\partial_L}
 \bigoplus_{v\in B^{(1)}}I^2(\kappa(v))
 \longrightarrow \bigoplus_{z\in B^{(2)}}I(\kappa(z)).
\]
By the preceding vanishing, each term coincides with its associated
graded. The twist disappears since a change of frame acts by a
one-dimensional form, hence trivially on the graded pieces
\cite[Theorem~7.2 and Lemma~8.4]{BaWa}, \cite[Th\'eor\`eme~9.2.4,
D\'efinitions~9.2.8 and~9.2.10, Remarque~9.2.9]{Fas}.

Under the isomorphisms
\[
 I^j/I^{j+1}\simeq K_j^M/2\simeq H^j(-,\Z/2)
\]
of \cite[Theorem~4.1]{OVV} and \cite[Corollary~7.6]{Voe}, the
differentials agree with the cohomological residues even for singular
closures \cite[Th\'eor\`eme~10.2.6]{Fas}, \cite[\S2.3]{Aue}. By
\cite[Theorem~4.2]{BO}, the cohomology of this complex in degrees
$j=0,1$ is therefore $H^j_{\rm Zar}(B,\mathcal H^3)$, where $\mathcal
H^3$ is the Zariski sheaf of degree-three \'etale cohomology.

Since $B$ is a smooth projective rationally connected threefold, both
groups vanish by \cite[Proposition~6.3(ii) and Remarque~6.5]{CTV}.

\smallskip\noindent\emph{The condition at a crossing.} Let
$u_i\in\kappa(D_i)^*/\kappa(D_i)^{*2}$ be nontrivial characters occurring
as the residues of some $\beta\in\operatorname{Br}(B\setminus D)[2]$. In
degree one of the full $L$-twisted Witt complex consider the cochain
\[
                  \delta_{D_i}=\langle u_i\rangle,\qquad
                  \delta_v=0\quad(v\notin\{D_i\}).
\]
At $D_i$ we compute the second residue with respect to the
uniformizer defined by $\ell$ in a local frame. A change of frame
multiplies the uniformizer and the scalar form by the same unit, so
$\delta$ is well defined. We call the tuple \emph{admissible} if
$\delta$ is closed.

Each $u_i$ is unramified on $D_i^\circ=D_i\setminus\bigcup_{j\ne i}D_j$, so
we need only test closedness at the crossings. At the generic point of a
crossing curve choose a frame with $\ell=xy$. The orders of $u_x,u_y$ along
the curve have the same parity by the Brauer residue complex. Odd orders
impose no further condition. For even orders the two characters must
specialize to the same unit square class on the curve.

Indeed, in the parameters $x,y$ the residues are
$\langle y u_x\rangle$ and $\langle x u_y\rangle$. In the odd case,
let $u_x=yA_1$ and $u_y=xA_2$ modulo squares, with unit lifts $A_j$
in the local ring. Then $\delta$ is locally the residue of $\langle
xA_1,yA_2\rangle$. At a point on a single component we similarly use
$\langle xA_1\rangle$, where $A_1$ lifts the unit character.

In the even case, lift the unit representative of $u_x$ to $U$ and
subtract the residues of $\langle xyU\rangle$. The only remaining
term is $\langle x u_y,-xU\rangle$ at $y=0$. Up to a common line
factor, its next residue is $\langle\bar u_y,-\bar U\rangle$. Here we
use the discrete valuation on $y=0$ with parameter $x$, as in
\cite[diagram~(35) and Proposition~8.5(b)]{BaWa}. The residue
vanishes precisely when the two specializations agree.

For any odd-dimensional form $q$ of square determinant, set
$\beta(q)=e_2(q-\langle1\rangle)$, where $e_2$ denotes the degree-two
invariant of $I^2$. At a prime $v$, choose a decomposition
$q=q_0\perp\pi q_1$ with unit blocks. Then $q_1$ has even rank and
\[
       \partial_v\beta(q)=\det\bar q_1=\det\bar q_0
                  \quad\bmod\ \kappa(v)^{*2}.
\]
Here the first equality follows from compatibility with graded
residues and the second from the determinant condition. Along $D$, we
take $\pi=\ell$ in a local frame, so the twisted residue of $\ell q$
is $\bar q_0$. Off $D$ the residue is $\bar q_1$ up to a unit factor,
which does not affect the determinant of this even block.

In particular $\beta(q_3)=\alpha$, as $q_3-\langle1\rangle$ is a two-fold
Pfister class. At a ramified prime $q_1$ must have rank two, leaving $q_0$
of rank one. Elsewhere $\bar q_1$ has square determinant and rank at most
two, so its Witt class vanishes. This proves $\partial_L(\ell q_3)=\delta$
and hence admissibility for our conic.

\smallskip\noindent\emph{Existence and uniqueness.} For an admissible
tuple, choose a lift $\beta$ as above and $\varphi\in I^2(K)$ with
$e_2(\varphi)=\beta_K$. Set $q'=\langle1\rangle+\varphi$ in the Witt
ring. By the block calculation, $\delta-\partial_L(\ell q')$ has even
rank and square determinant at every prime. Hence it is a cocycle in
the complex above. By exactness, there exists $\eta\in I^3(K)$ such
that $q=q'+\eta$ satisfies
\[
           \partial_L(\ell q)=\delta,\qquad
           \det q=1\bmod K^{*2},\qquad \beta(q)=\beta_K .
\]
Here we trivialize the generic coefficient line by $\ell$. Scalars
act trivially on $I^3(K)$ since $I^4(K)=0$. The anisotropic
representative has odd rank at most seven, so we can reach rank seven
by adding hyperbolic planes.

For the residues of the original conic we claim that the Brauer lift is
unique. Indeed $\operatorname{Br}(B)[2]=0$. By properness a class on $B$
pulls back to an unramified class on the function field of the total space.
On a smooth cubic fourfold the hyperplane class generates $H^2(-,\mu_2)$ by
weak Lefschetz, so purity and the Kummer sequence imply vanishing of
unramified two-torsion. For the generic conic $C/K$, the kernel of
$\operatorname{Br}(K)\to\operatorname{Br}(K(C))$ is generated by $\alpha$
by \cite[Theorem~5.4.1 and Remark~5.4.9(1)]{GS}. As $\alpha$ ramifies by
Lemma~\ref{lem:original}, the kernel contains no nonzero unramified class.

It follows from purity and the block calculation that every
rank-seven form $q$ of square determinant with the prescribed twisted
residues satisfies $\beta(q)=\alpha$. Thus $q-q_3\in I^3(K)$ and
$\partial_L(\ell(q-q_3))=0$. By injectivity at the first term of the
complex and Witt cancellation, we obtain $q\simeq q_3\perp\mathbb
H^{\perp 2}$.

\smallskip\noindent\emph{Realization on a big open.} Fix a prime and
decompose $\ell q$ over the completed discrete valuation field as a unit
block and a uniformizer times a unit block. In the latter unit form lift
the hyperbolic planes of the reduction by Hensel's lemma. Rescaling one
vector in each hyperbolic pair absorbs the uniformizer on that plane. By
the prescribed residue the remaining uniformizer block has rank one along
$D$ and is absent elsewhere. A sufficiently close approximation of the
basis over $K$ preserves integrality and the elementary divisors, so the
required lattice exists over the original local ring.

Relative to a fixed rational frame only finitely many lattices require
modification. Intersect them with the standard lattices at all remaining
primes. The result lies between $\mathcal O_B(-G)^7$ and $\mathcal
O_B(G)^7$ for some effective $G$ and has the prescribed stalks in
codimension one by clearing denominators. It is therefore reflexive by the
height-one criterion. On the locally free locus normality ensures
regularity of the pairing. Shrinking to a big open we obtain simple
degeneration along $D$ and nonsingularity elsewhere.

At $D_i$ let $h\perp\langle\pi c\rangle$ be the lattice form in a
frame with $\pi=\ell$. Since the determinant after division by $\ell$
is square, the nonsingular quotient has determinant $\det\bar h=\bar
c=u_i$ modulo squares.

We recall why this square class distinguishes the two families of maximal
isotropic spaces. Over a splitting field the orthogonal group acts
transitively. A stabilizer has determinant one, as its diagonal blocks are
contragredient, so elements of determinant $-1$ interchange the two orbits
of the connected special orthogonal group. The character on the two
families is therefore the determinant of the descent cocycle. Since $-1$ is
a square, this is the character of the square root of the Gram determinant.

Two maximal spaces lie in the same orbit precisely when their
intersection has even codimension in either space. Indeed, the number
of pairs to be interchanged in an adapted hyperbolic basis equals
this codimension.

Conversely, for any such presentation with square determinant after
division by $\ell$, the characters determine the twisted residues. If
each character is nontrivial, the tuple is admissible since $\delta$
is a boundary and $\beta(q)$ is a Brauer lift by purity off $D$.

\smallskip\noindent\emph{Uniformity.} Stratify the base so that each
stratum is smooth and connected, the threefolds form a smooth
projective family and the divisors have relative simple normal
crossings. After a finite base change, label the components and the
crossing curves. By \cite[Theorem~31]{AK}, we may restrict to strata
of rationally connected threefolds.

The number $N$ of admissible tuples is constant on each stratum. If
we allow trivial coordinates and omit the crossing conditions, then
by Kummer theory the tuples admitting a Brauer lift form the image of
\[
 H^2(B\setminus D,\mu_2)\longrightarrow
                  \bigoplus_i H^1(D_i^\circ,\Z/2).
\]
For a crossing curve with even orders, each of the two characters has
a unique extension across the curve away from the other components.
We must compare their restrictions there.

The cohomology groups here are finite local systems, with residue and
restriction maps between them. Indeed, by comparison it suffices to
trivialize the proper pair with its labelled strata locally in the
differentiable category. In normal crossings coordinates we can lift vector
fields from the base to fields tangent to all divisors. A partition of
unity patches the local lifts. Their flows preserve both the strata and the
normal circle bundles up to isotopy, hence commute with residues. Monodromy
thus preserves the number of admissible tuples, even if it permutes them.

We can therefore spread out $N$ presentations simultaneously. Descend an
irreducible stratum and its family to a countable algebraically closed
subfield of $\C$. Embed the function field of this model of the stratum
into $\C$ over the subfield. On the resulting complex fibre choose one
presentation for each admissible tuple on a common big open. The
presentations, rational frames and square roots of the determinants are
defined over a finitely generated extension of the function field. Choose
an integral model of this extension dominating the stratum over the
countable field, then base change to $\C$. Integrality persists since the
field of definition is algebraically closed.

We can check the required properties on the geometric generic fibre
using the chosen embedding into $\C$. After shrinking the model, the
open subset is big on every fibre, the quadratic bundles have the
prescribed degenerations and the frames and square roots are defined
at the generic point of each fibre.

To keep all $N$ tuples distinct, choose for each pair a coordinate where
they differ. Require geometric integrality of the double cover defined by
the sum of the two characters in this coordinate, as well as of each
discriminant double cover over the open part of $D_i$. These finitely many
conditions hold on the geometric generic fibre. By \cite[Tags 0559 and
0578]{Stacks} they persist on a dense open. We now have $N$ distinct
admissible tuples on every fibre, which exhaust the possibilities.

The image contains a dense open of the stratum by Chevalley's
theorem. Noetherian induction on its complement proves boundedness.
For the original conic, the required isometry follows from
uniqueness. We need no bound on its matrix. By compactifying the
double covers over $B$ and resolving equivariantly in families, we
also obtain bounded models $F_i$ with their involutions.
\end{proof}

\subsection{Hyperbolic reduction}\label{sub:hyperbolic}
Projection from an isotropic section will relate two quadric bundles by a
common blowup. We need to follow $T$ both when it comes from the ambient
variety and when it comes from the centre.

For a smooth projective compactification $Y$ of $Y^o$ of even
dimension $n\ge4$, we use the middle pairing $(-1)^{n/2}\int_Y$. A
marked copy of $T$ in $Y$ \emph{vanishes on the boundary} if it
restricts to zero over $\Q$ on a resolution of each boundary
component.

By \cite[Proposition~8.2.7]{Del3}, this is equivalent to vanishing on
the boundary itself. In particular, the summand vanishes under any
pullback that factors through the boundary. Dually, the marked
summand is orthogonal to every middle class supported on the boundary
\cite[Corollary~8.2.8]{Del3}.

\begin{lemma}\label{lem:quad-boundary}
Suppose $Y$ is rationally connected and carries a primitive integral
copy of $T$ which vanishes on the boundary and whose rotations
preserve the genus-zero tensors. On any other smooth projective
compactification of $Y^o$ the graph correspondence induces a
primitive isometric copy of $T$ with the same properties and the same
generic Euler multiplicity. The two pullbacks agree on every smooth
resolution of the graph.
\end{lemma}
\begin{proof}
Choose a projective weak factorization away from $Y^o$
\cite[Theorem~0.1.1]{AKMW}. Pullback under a blowup preserves boundary
vanishing and primitivity. In the opposite direction vanishing on the
exceptional divisor implies orthogonality to every exceptional term by the
projection formula. The integral blowup decomposition modulo torsion
therefore identifies the marked lattice with a primitive summand
downstairs. It vanishes on the boundary by \cite[Proposition~8.2.7]{Del3}
applied to the resolved inverse image of the boundary. Pulling back to a
resolution dominating the factorization and using injectivity of birational
pullback proves the assertion about the graph.

All intermediate varieties are rationally connected and have
algebraic $H^2$. Since the summand downstairs vanishes on the centre,
the restriction and Gysin maps are equivariant for the trivial action
on the centre. In the blowdown direction, the rotations preserve
ordinary products by injectivity of pullback. We can therefore apply
Lemma~\ref{lem:rotation-blowup} in either direction and
Lemma~\ref{lem:rotation-multiplicity} to the old factor.
\end{proof}

\begin{lemma}\label{lem:quad-centre}
Let $i\colon X\hookrightarrow P$ be a codimension-two embedding of
smooth projective varieties with $\dim X$ even and at least four.
Suppose that $H^2(P,\Q)$ and $H^2(X,\Q)$ are algebraic and that $i^*$
is surjective in degree two. Let $R=\operatorname{Bl}_X P$, with
exceptional inclusion $j\colon E\hookrightarrow R$ and projection
$p\colon E\to X$. Assume that $X$ carries a primitive integral copy
$T_X$ of $T$ such that $i_*T_X=0$ rationally and the rotations of
$T_X$ preserve the genus-zero tensors. Then $T_R=j_*p^*T_X$ is a
primitive isometric copy of $T$ for the signed forms. Its rotations
preserve the genus-zero tensors, and $m_R=m_X$.
\end{lemma}
\begin{proof}
The integral blowup decomposition proves primitivity, and the identity
$p_*j^*j_*p^*=-1$ accounts for the sign. The rotations on $X$ fix the image
of $i^*$ since $i_*T_X=0$. They fix the Chern classes of the normal bundle
as these are Hodge classes, and preserve the ordinary product by the
degree-zero tensors. Apply Lemma~\ref{lem:rotation-blowup} with the
identity on $P$. The induced action on the unique exceptional summand is
precisely the rotation action on $T_R$.

For the equality of multiplicities, consider the conjugacy of Euler
multiplication at $z=0$ on Hodge parameters as in
Lemma~\ref{lem:rotation-multiplicity}. Denote the old Novikov variables by
$Q_P$, the exceptional variable by $q$ and the input on $R$ by $\widetilde
t$. Set $\rho=c_1(N_{X/P})$.

Restrict the conjugating map to $T_R$ and project orthogonally to $T_X$.
With the identification above the initial matrix is
$\sqrt{-1}\,(\mathrm{id}+O(q^{-1}))$ by \cite[(5.19) and
Theorem~5.18(4)]{Iri} for $r=2$, $j=l=0$. Thus the projected map is
invertible over the Laurent extension. Self-adjointness implies that Euler
multiplication on the centre commutes with projection onto $T_X$. The
scalar on $T_R$ is consequently the pullback of the one on $T_X$.

At $Q_P=\widetilde t=0$ the eigenvalues on the old factor are zero, whereas
the eigenvalue on the centre is $-q$ \cite[Remark~5.21]{Iri}. Hence the
characteristic polynomial of the old factor does not vanish at the scalar
on $T_R$.

We must still show that the substitutions preserve the order of vanishing
on the centre. For the blowup series we have injectivity as in
Section~\ref{sec:rotation}. On $X$ the unit and divisor equations imply
that each coefficient in $y$ of
\[
 \det\big(y\,\mathrm{id}-(C_X(t)-\lambda_X(t)\,\mathrm{id})\big)
\]
has the form
\[
       \sum_d Q_X^d\exp\!\left(\int_d t_2\right) f_d(t_{\ge4}),
\]
where subscripts indicate cohomological degree. The unit shifts
cancel and the divisor coordinates have weight zero in the Euler
field. By \cite[(5.40)]{Iri}, the substitution on degrees is
$Q_X^d\mapsto Q_P^{i_*d}q^{-\rho\cdot d}$. Since $i^*$ is surjective
in degree two, $i_*$ is injective on curve degrees modulo torsion.

We make this substitution and set $t=\varsigma_0^\circ+s$, where $s$
is independent. Distinct degrees still correspond to distinct
$Q_P$-monomials. The large unit shift cancels, the divisor shift
$\pi\sqrt{-1}\rho$ contributes the sign $(-1)^{\rho\cdot d}$, and the
remaining constant has positive $q^{-1}$-adic order by \cite[(5.19)
and Theorem~5.18(6)]{Iri}. Translation by this constant is invertible
in the power series ring in $q^{-1}$ and the higher coordinates, so
no nonzero coefficient vanishes.

Adjoining the independent old Hodge parameters, we may now apply the
invertible change of parameters of
Lemma~\ref{lem:rotation-multiplicity} sending $s$ to
$\varsigma_0(\widetilde t)-\varsigma_0^\circ$. This proves $m_R=m_X$.
\end{proof}

We apply these two lemmas to the quadratic bundle of
Lemma~\ref{lem:quad-witt}. First fix a smooth projective compactification
$Q\to B$ in a bounded family by resolving a projective closure away from
the bundle over $U_0$. By properness the entire inverse image of $U_0$
remains unchanged.

Choose a rational isotropic flag splitting off the two hyperbolic planes.
We need both successive sections to pass through smooth points of the
fibres in codimension one. By properness the first isotropic line has a
limit at every codimension-one point. At a simple degeneration a primitive
vector reducing to the radical would have value of valuation one,
contradicting isotropy. We can therefore pair the vector with a dual vector
and split off a hyperbolic plane locally. The remaining form still has
simple degeneration, so we can repeat the argument for the second line.

Both sections are thus defined through smooth points on a common big open
$U\subset U_0$. We need no bound on its complement. For $i=3,5,7$ denote by
$Q_i$ the bundle of isotropic lines in the resulting rank-$i$ form over
$U$.

On a smooth projective compactification of $Q_3$ over $B$, the
distinguished summand vanishes over $B\setminus U$ by
Lemma~\ref{lem:original}. Its rotations preserve the tensors by
Corollary~\ref{cor:rotation-T}, and its Euler multiplicity is at most $24$
by Lemma~\ref{lem:rotation-multiplicity}. We may use any such
compactification by Lemma~\ref{lem:atom}, since the local calculation
of Lemma~\ref{lem:original} identifies the line incidences on
transcendental classes up to labelling on each cover.

We describe the passage from $X^o=Q_i$ to $Q_{i+2}$. Let $A\subset V$
be the chosen isotropic line in the rank-$(i+2)$ bundle on $U$.
Taking projectivizations of lines, set $P^o=\PP(V/A)$ and
$H^o=\PP(A^\perp/A)$. The graph of projection from the section
identifies the two blowups
\[
 \operatorname{Bl}_{\PP(A)}Q_{i+2}
     \simeq \operatorname{Bl}_{X^o}P^o,\qquad
              X^o\subset H^o\subset P^o .
\]
Indeed, in the local equation $xy+q_i(z)=0$, the inverse projection
is $[y:z]\mapsto[-q_i(z):y^2:yz]$ with base ideal $(y,q_i(z))$. The
exceptional divisor over the section corresponds to the strict
transform of $H^o$, which is unchanged by blowing up its Cartier
divisor $X^o$.

We need compactifications $X\subset H\subset P$ over $B$ to which
Lemma~\ref{lem:quad-centre} applies. First compactify the projective bundle
together with its hyperplane. Twist a coherent extension of $V/A$ by a
sufficiently ample line bundle so that it is globally generated. Over $U$
the generators and the quotient by $A^\perp/A$ define a map to a flag
variety of quotients. Resolve its graph away from $U$ and pull back the
universal bundles to the resulting modification of $B$.

In this hyperplane resolve the closure of $X^o$, then principalize the
boundary ideal on its smooth strict transform \cite[Theorems~1.3 and~6.1
with its addendum]{BMT}. The boundary now has simple normal crossings. We
perform the same blowups in the ambient variety, using the same smooth
centres outside $P^o$. The hyperplane undergoes the corresponding blowups
and stays smooth. Blowing up the ambient variety successively along the
boundary components of $X$ makes each of them the restriction of an ambient
divisor. These last blowups leave $X$ unchanged since their centres are
Cartier on $X$.

We check surjectivity of $H^2(P,\Q)\to H^2(X,\Q)$. Both varieties are
rationally connected by \cite[Corollary~1.3]{GHS}, so it suffices to check
this on divisors. Over the algebraic closure the hyperplane class generates
the rational Picard group of the smooth generic quadric, also for a conic.
Thus modulo this class every divisor on $X^o$ is rationally equivalent over
$\Q$ to a vertical divisor.

By flatness, every vertical prime dominates a divisor on the base.
The fibre over its generic point is integral over the residue field.
For a singular conic this follows from the nontriviality of the
character, and for quadrics of higher rank it follows from the rank
bound. Thus every vertical prime is a pullback. These pullbacks, the
hyperplane class and the boundary divisors all come from $P$, proving
surjectivity.

Next set $n=\dim X=i+1$. On the initial projective bundles the even
cohomology is algebraic by rational connectedness and hard Lefschetz on the
modified threefold base. Its restriction to $X$ is orthogonal to $T_X$.
Classes from the subsequent blowups restrict to classes supported on
$X\setminus X^o$, so the same holds by boundary vanishing. Thus $T_X$ pairs
trivially with the restrictions of $H^n(P)$ and $H^n(H)$. Equivalently, its
Gysin images in $P$ and $H$ vanish.

By Lemma~\ref{lem:quad-centre}, the marked summand $j_*p^*T_X$ on
$R=\operatorname{Bl}_X P$ has the same symmetry and multiplicity. To
check vanishing on the boundary of $R$, we take
$Q_{i+2}\setminus\PP(A)$ as the common open subset. Let
$a\colon Z\to R$ be a morphism from a smooth projective variety with
image over $B\setminus U$, and let $v$ be a class of complementary
degree on $Z$. Then
\[
       \int_Z a^*j_*p^*t\cdot v
          =\int_X t\cdot p_*j^*a_*v=0\qquad(t\in T_X),
\]
since the second factor on $X$ is supported on $X\setminus X^o$.

The remaining boundary is the strict transform $H'$ of $H$. It is
isomorphic to $H$ and meets the exceptional divisor transversely in a
section over $X$. Thus the restriction of $j_*p^*t$ to $H'$ is the
Gysin image of $t$ in $H$, which vanishes. By
Lemma~\ref{lem:quad-boundary}, the graph identifies the marked
summand with one on a smooth projective compactification of $Q_{i+2}$
over $B$. The latter summand still vanishes over $B\setminus U$.

Apply this construction twice, using our fixed $Q$ at the second
application. We obtain a primitive integral copy of $T$ for the signed
pairing, with rotation symmetry and $m_Q\le24$. Choose a relative
polarization on each family. The marked summand is Lefschetz primitive by
Remark~\ref{rem:rotation-higher}. The same remark supplies the small
lattice $L_Q$ and a finite list of spaces $W_Q$ in the cohomology local
system.

\subsection{Incidence with maximal planes}
To bound the comparison independently of the flag, consider a simple
degeneration in rank $2m+1$. The geometric singular fibre is a cone over a
smooth quadric of dimension $2m-2$. Its maximal $m$-planes form two
families. On a dense open of each $F_i$ cut the corresponding family by
general Pl\"ucker hyperplanes to obtain a generically finite, possibly
reducible multisection. Divide its incidence cycle by the total generic
degree and take the closure in $F_i\times_B Q$. This defines
\[
             J\colon H^2(F,\Q)\longrightarrow H^{2m+2}(Q,\Q).
\]
For our choice of $Q$, the cycles and their denominators are bounded.
Indeed, over a dense open we can trivialize the vector bundle and
make the cuts in the relative Grassmannian. After stratification, the
two families, the choices of cuts, their degrees and the closures
spread out. For $m=1$ on the original model $M$, the same
construction yields $J=\sum_i\Gamma_i$ without any boundedness
assumption.

\begin{lemma}\label{lem:quad-pairing}
On $H^2_{\rm tr}(F)$ the map $J$ is independent of the multisections.
For the ordinary transpose,
\[
 {}^tJ J=(-1)^m(1-\iota^*)
\]
on the orthogonal complement in $H^2(F,\Q)$ of the classes of all
curves contracted by $F\to B$, in particular on $H^2_{\rm tr}(F)$.
Both assertions hold for the original conic model with $m=1$.
\end{lemma}
\begin{proof}
Over an algebraic closure of the function field of a cover, planes in
the same family are rationally equivalent. Indeed, in an adapted
basis of the nonsingular quotient, it suffices to interchange
hyperbolic pairs two at a time. For two such pairs, the spaces
spanned by
\[
                s e_1+t f_2,\quad s e_2-t f_1
                         \qquad([s:t]\in\PP^1)
\]
join the two choices, with all other generators and the radical
fixed. By transfer from a finite extension, the averaged cycles agree
over the function field with rational coefficients. Localization as
in Lemma~\ref{lem:original} proves independence on the transcendental
part.

The refined composition is represented by a two-cycle on $F\times_B F$ by
\cite[Tags 0FEZ and 0FC0]{Stacks}. Each $F_i\to D_i$ is finite outside
finitely many points and distinct $D_i$ meet in dimension at most one.
Apart from diagonals and graphs of the involutions the only surface
components are therefore products of curves over the same point. These act
through pairing with a contracted curve.

To compute the coefficients of the diagonal and the graph of the
involution, we separate the sheets and split the multisections
\'etale locally at a general discriminant point. In coordinates
$(s_1,s_2,t)$ with $t$ transverse to the discriminant, the local
equation is
\[
                       \sum_{j=1}^m x_jy_j+t z^2=0.
\]
The projection to $(s_1,s_2)$ is smooth even at the vertex. We can
therefore compute the intersection in two stages, factoring the diagonal of
the total space through the product over these coordinates. First equate
$(s_1,s_2)$ on the two families of planes. This intersection is regular of
codimension two since both families are smooth over the local discriminant.
The relative diagonal now computes both coefficients on the smooth
transverse slice, by compatibility of refined pullback with composition and
proper pushforward \cite[Tags 0FEZ, 0FF0 and 0B76]{Stacks}.

On this $2m$-dimensional slice the normal bundle of a maximal plane
fits into the exact sequence
\[
 0\longrightarrow N\longrightarrow
 \mathcal O(1)^{\oplus m}\oplus\mathcal O
 \longrightarrow\mathcal O(2)\longrightarrow0 .
\]
At the vertex, surjectivity follows from the derivative in the base
direction. The self-intersection degree is therefore
\[
       [h^m]\frac{(1+h)^m}{1+2h}
             =\sum_{k=0}^m\binom{m}{k}(-2)^{m-k}=(-1)^m .
\]
To compute the intersection degree for opposite families, choose a
linear section of codimension $m-1$ through the vertex on which the
restricted form has rank two. The section consists of two planes
meeting in codimension one in each, so they belong to opposite
families. Their sum has class $h^{m-1}$ times the fibre divisor and
hence pairs trivially with either plane. The intersection degree for
opposite families is thus $-(-1)^m$.

We may compute on a smooth projective completion unchanged near the
proper special fibre. Rational equivalence in that fibre makes the
degrees independent of the representatives, so averaging leaves them
unchanged.
\end{proof}

\begin{proof}[Completion of the proof of Proposition~\ref{prop:quad}]
For $m=1$, Lemma~\ref{lem:quad-pairing} shows that $\Phi$ is an
isometry on the transcendental anti-invariants. Existence and
uniqueness of $T_F$ follow from Lemma~\ref{lem:original}. For $m=3$,
set $P_F=J/2$ on $A_F$. Its adjoint for the signed pairings satisfies
\[
 P_F^\dagger=(-1)^m\pr_-{}^tJ,\qquad
 \pr_-=(1-\iota^*)/2,\qquad
 P_F^\dagger P_F|_{H^2_{\rm tr}(F)^-}=1 .
\]

It remains to identify $P_F(T_F)$ with the marked summand on $Q$. Consider
a single hyperbolic reduction over the generic point of a component cover.
On a maximal plane of the lower quadric, $j_*p^*$ produces the exceptional
$\PP^1$-bundle over the plane. The blowdown maps it birationally onto the
cone joining the plane to the chosen section. Indeed, over $[0:z]$ the
ratio $[a:b]=[y:q_i(z)]$ in the inverse projection parametrizes
$[-b:0:az]$, tracing the joining line once.

This cone is a maximal plane of the upper quadric. On the nonsingular
quotients, coning adds the same isotropic line to the two spaces and to
their intersection. The codimension of the intersection thus has the same
parity as before. We obtain a Galois-equivariant identification of the two
sets of components.

By Lemma~\ref{lem:quad-boundary}, the graph identifies the marked
summands on the two compactifications. Over $U$ it is the graph of
the blowdown $\operatorname{Bl}_{\PP(A)}Q_{i+2}\to Q_{i+2}$. Thus the
calculation applies to the entire incidence cycle over the generic
point of each cover, including its intersection with the exceptional
divisor above the section. By localization and independence of the
multisection, compatible labellings identify $P_F(T_F)$ with the marked
summand. The normalization $1/2$ is unchanged, and only two labellings
on each component enter the bounds.

We take $\pr_{W_Q}P_F$ and $P_F^\dagger|_{W_Q}$ as the two maps. Their
denominators are bounded by the incidence denominators, the factor of two
in $\pr_-$ and the bounds on $\lvert\det L_Q\rvert$. To bound their norms
we parametrize the quadric, covers, incidence cycles and marked morphisms
over the same stratified base. Since $W_Q$ belongs to a finite list, the
matrices on the cohomology local systems do as well. This remains true for
any prescribed bounded smooth models of the covers. Indeed, the graphs
identifying the models occur among the components of their fibre products
over $D_i$ dominating $D_i$, so the joint diagrams are still bounded.

On the real span of rational Hodge classes, the composite of either
map with its adjoint is positive semidefinite. Its eigenvalues there
are roots of one of finitely many characteristic polynomials on the
full spaces. This bounds both operator norms.
\end{proof}

\subsection{Comparison for conic bundles}\label{sec:stablecompare}
For a conic bundle $M\to B$ as in Section~\ref{sec:incidence}, we can use
$L_Q$ from Proposition~\ref{prop:quad} in place of $L_M$ in
Proposition~\ref{prop:compare}(2). This requires a bound on the pairs
$(B,D)$ but none on the compactifications $M$. We call an end with this
choice of lattice a \emph{stabilized end}.

On the original fourfold $M$ the incidence of lines recovers each component
of a class in $T_F$.
Indeed, by Lemma~\ref{lem:quad-pairing} and the definition of $\Phi$,
\begin{equation}\label{eq:lineinverse}
              \Gamma_i^t\Phi x
                 =-\tfrac12(1-\iota_i^*)x_i=-x_i
                              \qquad (x\in T_F).
\end{equation}
Here $\Gamma_i^t$ denotes the ordinary transpose.

\begin{proposition}\label{prop:stablecompare}
In case~(2) of Proposition~\ref{prop:compare}, allow either or both
models to be smooth compactifications $M$ as in
Section~\ref{sec:incidence}, with marking
\[
               g=b\circ f\colon M\xrightarrow{f}B
                    \xrightarrow{b}S,\qquad 1\le\dim S\le3.
\]
Suppose $S$ is smooth and projective and $g$ is surjective with
connected fibres and rationally connected geometric general fibre. We
require boundedness of the diagrams consisting of $B$, the
ramification support, the resolved residue covers and $b$, allowing
two markings at a vertex. Neither the ternary presentation nor its
compactification need be bounded.

Taking $L_Q$ at each conic end, we obtain a controlled comparison
between the two small lattices inducing the graph identification on
$T$. If no vertical prime is visible, each conic end admits a Hodge
map from the small space to $P_g^\perp$ inducing the prescribed
isometry on $T$. Its denominator is bounded, as is its norm on the
real span of rational Hodge classes for the semidefinite pairing.
\end{proposition}

\begin{proof}
We may assume that $M$ is a conic end. For each such end use the same
stabilization and labelling for both markings. Set $W=W_Q$ and
$C=P_F^\dagger|_W\colon W\to A_F$. In the cohomology local systems only
finitely many $C$ occur. The composite $\Phi C$ identifies the marking on
$W$ with $T_{M,\Q}$.

The two lines over the generic point of $D_i$ are conjugate, so
exactly one prime of $M$ dominates $D_i$. Since each point away from
the node lies on a unique line, a resolution of the incidence variety
resolves this prime. Denote the resulting maps by
$j_i\colon E_i\to M$ and $r_i\colon E_i\to F_i$. For
$b_i\colon F_i\to B\to S$ we have
\[
             (r_i)_*j_i^*=\Gamma_i^t,\qquad gj_i=b_i r_i .
\]
By Section~\ref{sub:vertical}, visible vertical primes on the two
sides correspond even without a boundedness assumption on the
fourfolds.

Assume first that no vertical prime is visible. To construct the map to
$P_g^\perp$, discard the summands of $A_F$ for which $b_i$ is not dominant
and impose orthogonality to every curve contracted by $b_i$ on the
remaining summands. Denote the resulting space by $Z_F$. It contains $T_F$.
Indeed, for a discarded summand the prime is vertical, so $j_i^*T_M=0$ and
the corresponding component of $T_F$ vanishes by \eqref{eq:lineinverse}.
Transcendental classes pair trivially with contracted curves. In particular
$\dim S\le2$, as otherwise $Z_F=0$.

For a dominant morphism between surfaces there are only finitely many
contracted curves. For a map to a curve, pass to the Stein factorization.
The classes of the contracted curves are spanned by one smooth fibre and
the components of all singular or multiple fibres, of which there are only
finitely many. We may include the Stein factors and these components in our
bounded diagrams. Indeed, on each stratum we spread out the finite map of
smooth curves together with the fibration with geometrically connected
general fibre. After shrinking, the resulting factorization is the Stein
factorization.

By the index theorem, the anti-invariant projections of these curve
classes span a positive definite space for the signed form. Thus the
projectors onto $Z_F$ belong to a finite list in the local systems.
They have bounded denominators and are contractions on the real spans
of Hodge classes.

We claim that
\begin{equation}\label{eq:originalconiccompare}
                \Phi(Z_F)\subset P_g^\perp,\qquad
                \Phi|_{Z_F}\ \text{is isometric}.
\end{equation}
Since $\dim S\le2$, each support term in $P_g$ lies over finitely
many points of $S$. Restricting to their complement shows that its
image under $\Gamma_i^t$ is supported over the same points. In each
retained summand this support is proper. Hence the class is a linear
combination of classes of contracted curves by
\cite[Corollary~8.2.8]{Del3}. For the divisor products we have
\[
 \Gamma_i^t(g^*a\cdot H)
       =b_i^*a\cdot(r_i)_*j_i^*H=(\deg_{\rm line}H)\,b_i^*a ,
\]
which is invariant under $\iota_i$. This proves the inclusion.

Every curve contracted by $F_i\to B$ is also contracted by $b_i$.
Applying Lemma~\ref{lem:quad-pairing} to $x,y\in Z_F$, including
divisor classes, we obtain
\[
        \int_M\Phi x\,\Phi y
          =-\tfrac14\int_F x(1-\iota^*)y
          =-\tfrac12\int_F xy=(x,y)_F .
\]

Set
\[
               L=\Phi\pr_{Z_F} C\colon W\longrightarrow P_g^\perp.
\]
By \eqref{eq:originalconiccompare} and the contractivity of $\pr_{Z_F}$,
the norm of $L$ on Hodge classes is at most that of $C$. Its denominator
is bounded as well, since the line cycles are integral and hence so is
$2\Phi$, regardless of the size of its entries. Define
$L'$ similarly for a second conic end. At an ordinary end take the
projection to $Z'$ followed by inclusion in middle cohomology as in
Section~\ref{sub:vertical}.

For the birational map $u$, consider the comparison
\[
                        (L')^\dagger[\Gamma_u]_* L .
\]
Since $P_g^\perp$ may be degenerate, we take adjoints in the full
middle cohomology. By the estimate on a common resolution in
Section~\ref{sub:graph}, we have
\[
       |([\Gamma_u]_*Lx,L'y)|\le\|Lx\|\,\|L'y\|
\]
on the real spans of rational Hodge classes. Integrality of the graph
and the determinant bound for the target small lattice control the
denominator. Since $L'$ maps the orthogonal complement of the marked
summand in the target small space to Hodge classes, its adjoint
induces the inverse isometry on $T$.

Now let a vertical prime on $M$ be visible. Its image in $B$ is proper, so
it is some $D_i$ by Lemma~\ref{lem:original}. Since $E_i$ is birational
over $F_i$ to a projective line bundle, divisors and pullbacks from $F_i$
span $H^2(E_i)$. The nonzero restriction $j_i^*T_M$ pairs trivially with
divisors, hence $(r_i)_*j_i^*T_M\ne0$.

By \eqref{eq:lineinverse} the projection of $T_F$ to $F_i$ is nonzero. Thus
$p_g(F_i)>1$ by Lemma~\ref{lem:wittvertical}. In particular $F_i$ is not
uniruled and the ruling is the maximal rationally connected quotient.

Let $\mu_i\colon F_i\to F_i^{\rm min}$ be the contraction to the
smooth minimal surface. Consider the Hodge map
\[
           R=-(\mu_i)_*\pr_i C\colon
                  W\longrightarrow H^2(F_i^{\rm min},\Q)(-1).
\]
By \eqref{eq:lineinverse}, its restriction to the marked summand
coincides with $(\mu_i r_i)_*j_i^*$ under the identification with
$T_M$. The bounds for $C$ and for surface contractions in
Section~\ref{sub:vertical} yield a finite list of maps on $W$ in the
local systems, independently of the resolution $E_i$.

Let $R'$ be the map associated with the corresponding prime on the
other side, using the construction for ordinary ends if necessary. On
the marked summands, both maps agree with the intrinsic pushforwards
from the resolved primes. The isomorphism of minimal quotients
therefore intertwines the two maps under the graph identification.

We can now finish as in the proof of Proposition~\ref{prop:compare}(2) in
Section~\ref{sub:vertical}. That argument uses only the finite lists for
$R,R'$, compatibility on $T$ and the integral Hodge isometry on second
cohomology induced by the isomorphism of minimal surfaces. This isometry
preserves the canonical classes. The estimate on their orthogonal
complements also applies when the canonical classes have square zero.
\end{proof}

\section{Birational models over a surface field}\label{sec:generic}

Let $K=\C(B)$ be the function field of a smooth projective rational
surface. Throughout the discussion of surfaces, the total field is the
function field of a cubic fourfold as in Section~\ref{sec:arith} or of one
with the same integral transcendental Hodge lattice $T$.

Suppose the total field has two birational presentations over $K$, each as
the function field of a smooth del Pezzo surface of Picard rank one over
$K$ or of a conic over $K(C)$, where $C/K$ is a smooth proper curve of
genus zero. What does one presentation determine about the other?

By Lemma~\ref{lem:atom} the pullbacks of $T$ coincide on a resolution of
any birational graph. The Hodge structure $V=T_\Q(1)$ is simple, and by
Lemma~\ref{lem:wittvertical} we have
\[
 p_g(S)\leq1\quad\Longrightarrow\quad
 \operatorname{Hom}_{\Hdg}(V,H^2(S,\Q))=0
\]
for every smooth projective surface $S$. Let $H^2_{\rm tr}(S)=T_{S,\Q}$.

Changing the birational map over $K$ preserves every pencil in $K$. By
Lemma~\ref{lem:atom} and the equality $\operatorname{End}_{\Hdg}(T_\Q)=\Q$,
it changes the induced isometry on $T$ at most by a sign. We take
Picard ranks over $K$. By restriction and corestriction the rational Picard
group is the invariant part of the geometric Picard group with rational
coefficients.

\subsection{Del Pezzo surfaces of degrees six and
eight}\label{sec:sextic}\label{subsec:labels}
In degree six a bound on the Galois action on the lines need not bound a
presentation of the Brauer classes. We shall use the covers of $B$
parametrizing configurations of lines. In degree eight the analogous cover
parametrizes the rulings.

Over $\overline K$ the six lines on a sextic del Pezzo surface $P$ form a
hexagon. There are two triples of pairwise disjoint lines and three pairs
of opposite lines. We call the triples and pairs the \emph{labels} of $P$.
For a form of $\PP^1\times\PP^1$ the labels are the two rulings. If the
Galois action on a set of $a$ labels is transitive, we call the fixed field
of a stabilizer the \emph{label field}. Let $b_a\colon S_a\to B$ be a
smooth projective model of this field over $B$.

To each label we associate a divisor class. For the sextic, choose a
presentation as a blowup of the plane, with line class $H$ and exceptional
classes $E_j$. Set
\[
 H_1=H,\qquad H_2=2H-\sum_j E_j,\qquad F_j=H-E_j .
\]
The $H_i$ correspond to the disjoint triples and the $F_j$ to the
opposite pairs. Indeed,
\[
 3H_i=-K_P+\sum_{\ell\ {\rm in\ triple}\ i}\ell,\qquad
 2F_j=-K_P-\sum_{\ell\ {\rm in\ pair}\ j}\ell .
\]
The right-hand sides descend to the respective label fields. For the
product, twice each ruling class $D_i$ descends to the ruling field
as the pullback of the anticanonical class of the corresponding
conic.

We first bound the multiplicity of $V$ on a model of the total field. For
polarizable rational Hodge structures we denote multiplicities by brackets.

\begin{lemma}\label{lem:sxfinite}
Let $P$ be a form of $\PP^2$ or $\PP^1\times\PP^1$, or a sextic del
Pezzo surface. There exist a smooth projective model $M\to B$ with
generic fibre $P$ and a generically Galois map $Y\to B$ of smooth
projective surfaces with group $G$ such that $P$ is a twist of the
split surface $P_0$ by this cover and
\begin{equation}\label{eq:twist}
 [H^4(M,\Q)(1):V]\ \leq\
 \big[(H^2(Y,\Q)\otimes\operatorname{Pic}(P_0)_{\Q})^G:V\big].
\end{equation}
Here the Picard representation has type $(0,0)$. There are only finitely
many possibilities for the action of $G$ on $P_0$.
\end{lemma}

\begin{proof}
We shall realize the class of $P$ by a cocycle with values in a finite
constant subgroup of $\operatorname{Aut}(P_0)$.

A form of the plane corresponds to a central simple algebra of degree
three. It is cyclic by Wedderburn's theorem \cite[Remark~7.4.14 and Ch.~7,
Exercise~9]{GS}, hence a symbol algebra as $\mu_3\subset K$. Adjoin the two
cube roots in the symbol presentation. The generators can then be
represented by $\operatorname{diag}(1,\zeta_3,\zeta_3^2)$ and a cyclic
permutation matrix, each multiplied by the corresponding cube root.
Choosing the cyclic order according to the symbol relation, conjugation
realizes the two scalings by cube roots of unity. The projective classes of
the matrices generate $(\Z/3)^2$.

By descending the projections of $\PP^1\times\PP^1$, we obtain either
a product of conics or the Weil restriction of a conic from the
quadratic ruling field. A diagonal conic splits after adjoining
square roots of its coefficients, with descent by projective sign
changes in $V_4=(\Z/2)^2$. Choosing conjugate presentations for
conjugate factors, we obtain a subgroup of $(V_4\times
V_4)\rtimes\mathfrak S_2$ in either case.

For the sextic, let $(t_\sigma,h_\sigma)$ be the cocycle in
\[
 \operatorname{Aut}(P_0)=\mathbb G_m^2\rtimes
       (\mathfrak S_2\times\mathfrak S_3)
\]
using the splitting of \cite[\S2]{Blu}. Then $h$ is a homomorphism, while
$t$ is a cocycle for the torus $\mathcal T$ with action $x\mapsto
h_\sigma(\sigma x)$. The field cut out by $h$ splits $\mathcal T$ and has
degree dividing $12$. Restriction and corestriction together with Hilbert
90 imply $12H^1(K,\mathcal T)=0$. By the Kummer sequence, a change by a
coboundary makes $t$ take values in $\mathcal T[12]$. The pair thus takes
values in the constant group $(\mu_{12})^2\rtimes(\mathfrak
S_2\times\mathfrak S_3)$.

Let $G$ be the image of the resulting homomorphism. Normalize $B$ in the
extension cut out by its kernel and resolve the normalization equivariantly
to obtain $Y$. We take for $M$ a resolution of $Z_0=(Y\times P_0)/G$. For
both resolutions we fix a strong resolution algorithm functorial for smooth
morphisms \cite[Theorems~1.1 and~6.1]{BMT}. In particular, the first
resolution is equivariant. Both actions are faithful and by descent the
generic fibre of $M\to B$ is $P$.

Over the quotient $M^\circ$ of the free locus, pullback by the graph of
$Y\times P_0\dashrightarrow M$ is injective by finite \'etale trace. Hence
the kernel of the pullback from $H^4(M,\Q)$ to $H^4(Y\times P_0,\Q)^G$ is
supported on $D=M\setminus M^\circ$. Its classes are sums of pushforwards
from resolutions of the components of $D$ by \cite[Proposition~8.2.7 and
Corollary~8.2.8]{Del3}. In codimension at least two these classes are
algebraic. For a divisorial component we must exclude $V$ from the second
cohomology of its resolution.

Consider an irreducible component $A$ of the stratum in $Y\times P_0$ with
stabilizer exactly $H\ne1$. It is open in a component of $Y^H\times P_0^H$.
Let $s=\dim A$. In an $H$-stable affine neighbourhood $U$ of a point
of $A$, average a linear section of the map from the maximal ideal to
the cotangent space. The resulting equivariant \'etale chart has target the
tangent representation $\mathbb A^s\oplus L$ with $L^H=0$. The maps
from $U/H$ to $Z_0$ and to $\mathbb A^s\times(L/H)$ are \'etale at
the image of our point, as one sees by taking $H$-invariants on
completed local rings.

On the open subset of $U/H$ where both maps are \'etale, the pullbacks
of the two resolutions are isomorphic by functoriality. The inverse
image of this open set in $U$ meets $A$ in a nonempty Zariski open
subset $A^0$. The map from $A^0$ to the linear quotient factors through
$\mathbb A^s\times\{0\}$. Pulling back the isomorphism to $A^0$ and
using functoriality for the smooth projection to $L/H$, we obtain
\[
       M\times_{Z_0} A^0\simeq A^0\times
       \big(\widetilde{L/H}\times_{L/H}\{0\}\big).
\]
Here $\widetilde{L/H}$ is the chosen resolution. In particular, the
decomposition holds over $\C(A)$.

For $s>0$ the group $H$ fixes a curve pointwise on one factor. Linearizing
at a point of this curve, we see that the action on the normal line is
faithful, so $H$ is cyclic. On $P_0$ all fixed curves are rational. This
follows from linearity on the plane, and on the product the curves are
rulings or graphs of isomorphisms. On the sextic the boundary components
are rational, while on its torus a translated monomial automorphism has
fixed locus either empty or a coset of the kernel of a torus homomorphism.

The quotient $L/H$ is toric. Functoriality for the torus action and
projection makes its resolution toric as well. Each component above $0$ is
an orbit closure and hence rational. The fibre is a proper closed subset of
a variety of dimension $4-s$, so its dimension is at most $3-s$. This bound
holds throughout the stratum. Consequently a boundary divisor whose general
point lies above the image of $A$ dominates that image. The product
description over $\C(A)$ now yields a dominant rational map to the divisor
from a model of $A$ times a rational variety. As $A$ is birational to a
curve or to a product of a curve with a rational curve, a resolution of the
divisor has no holomorphic two-forms.

If $s=0$, the fibre is the fibre over the origin in a resolution of a
four-dimensional linear quotient. Only finitely many representations occur,
since the groups belong to a fixed finite list. Fix resolutions of the
components of all these fibres. Their second cohomology groups contain at
most countably many isomorphism classes of rational Hodge substructures.

For each such $V$ there are only countably many rational embeddings of
$V(-1)$ into the rational primitive fourth cohomology of a fixed
reference cubic. For an embedding induced by a marking, the period
line is the image of $V(-1)^{3,1}$. By the Torelli theorem
\cite{Voi}, \cite[Th\'eor\`eme~1]{VoiErr},
these periods account for at most countably many points of $\mathcal C_d$.
We may therefore exclude them independently of the presentation and
simultaneously for all cubics with the same $T$. Now \eqref{eq:twist}
follows from the K\"unneth formula and the rationality of $P_0$.
\end{proof}

\begin{corollary}\label{cor:sxlabels}
Neither a plane form nor a product with invariant rulings can have
the function field of the cubic as its total field. For a del Pezzo
surface of arithmetic Picard rank one and degree six or eight, the
label sets above are transitive, and the model of
Lemma~\ref{lem:sxfinite} satisfies
\begin{equation}\label{eq:labels}
 [H^4(M,\Q)(1):V]\leq\sum_a [H^2(S_a,\Q):V].
\end{equation}
Here $a=2,3$ in degree six and $a=2$ in degree eight.
\end{corollary}

\begin{proof}
For any subgroup $H\subset G$ the transcendental second cohomology of a
smooth model of $Y/H$ pulls back isomorphically onto $H^2_{\rm tr}(Y)^H$.
Indeed, on the \'etale locus the quotient graph composed with its transpose
in the two orders acts by the group sum and by multiplication by the
degree. By localization and adjunction the terms supported on one side over
curves or points act trivially on transcendental classes. In particular,
rationality of $B$ implies that $H^2(Y,\Q)^G$ is algebraic. If the Picard
action were trivial, the right-hand side of \eqref{eq:twist} would vanish,
whereas the left-hand side is positive by Lemma~\ref{lem:atom}.

On a form of the blowup of the plane at one point the negative section is
invariant, so the rank is at least two. On the product the rulings form a
permutation basis. On the sextic the classes $H_i,F_j$ identify the
rational Picard module with
$\Q\oplus\operatorname{Aug}(2)\oplus\operatorname{Aug}(3)$, where
$\operatorname{Aug}(a)$ is the sum-zero subspace of the permutation module
on $a$ labels. By taking norms of divisors we see that the arithmetic rank
is the dimension of the invariant subspace. Rank one therefore forces
transitivity.

By Frobenius reciprocity the invariants of $H^2(Y,\Q)$ tensored with a
permutation module are the invariants of $H^2(Y,\Q)$ under a label
stabilizer. The trivial constituents contribute no copy of $V$. This proves
\eqref{eq:labels}.
\end{proof}

\subsection{Conic bundles over a curve}\label{sub:conicpair}
Let $\alpha\in\operatorname{Br}(K(C))[2]$ be the class of the conic over
$K(C)$. We refer to $(C,\alpha)$ as the \emph{conic pair}. We mark the
ramification points of $\alpha$ on $C$ and denote by $n$ the number of
geometric marks. The quadratic extensions of the residue fields determined
by the nonzero residues define a double cover of the marks. We call its
geometric points the \emph{signed labels} and denote their splitting field
by $Y/K$.

There is a smooth projective Mori conic bundle $P\to C$ whose singular
fibres have these signed labels as components. Indeed, over each completed
local field, diagonalization and rescaling of the ternary form lead to a
unimodular form or to
\[
                       \langle a,b,\pi u\rangle
\]
with $a,b,u$ units and $\pi$ a uniformizer. If the residual binary
form splits, it lifts to a hyperbolic plane and we obtain a
unimodular presentation by scaling. Otherwise the residue is $[-ab]$
and the special fibre is a nonsplit pair of lines with regular total
space.

To pass to $C$, start with a rational equation, unimodular away from
finitely many points. At each of these points approximate the local basis
matrix and scalar by rational ones sufficiently closely to preserve the
lattices in the vector space and in the value line. Modify the two bundles
at these points. Regularity of the resulting form and smoothness of the
surface can be checked after completion.

Over $\overline K$, contracting one component $E_i$ of each singular
fibre produces a ruled surface. Let $F$ be the fibre class and set
$H=-K_P$. Then
\[
 H^2=8-n,\qquad HF=2,\qquad
 \operatorname{Pic}(P_{\overline K})_\Q
   =\langle H,F\rangle\ \perp\
        \bigoplus_{i=1}^n\Q(2E_i-F).
\]
The differences $2E_i-F$ have square $-4$ and span the signed
permutation representation. Since the stabilizer of each singular
fibre interchanges its components, this representation has no
invariants. Hence $\rho(P)=2$. As $H$ is relatively ample, $P\to C$
is a Mori conic bundle. The signed permutation action is faithful on
the labels. It follows that $Y$ is the minimal splitting field of the
geometric Picard group.

Conversely, we can recover the marks and their characters from the generic
class of any smooth geometrically rational Mori conic bundle in our
comparison. Indeed, a geometric fibre has arithmetic genus zero and
anticanonical degree two. Relative ampleness and adjunction leave only a
smooth conic or two smooth rational curves meeting transversely in one
point. A doubled component would have square zero and anticanonical degree
one, in contradiction with adjunction. Cohomology and base change now show
that the relative anticanonical system embeds the fibres as plane conics.
Smoothness of the surface implies simple degeneration. No singular fibre is
split over its closed point, since this would increase the invariant rank.
The local calculation above therefore applies.

\subsection{Birational links}\label{sub:surflinks}
By Section~\ref{sub:atom} the cubic is not birational to a product of a
threefold with $\PP^1$. This excludes split conics and also $K$-rational
surfaces, since $K$ is rational over $\C$.

In particular a rank-one del Pezzo surface cannot have degree five by the
Enriques--Manin--Swinnerton-Dyer theorem \cite[Theorem~1.1]{FR}. In degree
seven the middle curve in the chain of three exceptional curves is
invariant, as is the negative section on $\mathbb F_1$ in degree eight.
Neither surface has rank one. Corollary~\ref{cor:sxlabels} excludes degree
nine, leaving only degrees six and eight above degree four.

If $n=0$ the geometric bundle is a Hirzebruch surface $\mathbb F_e$. For
$e>0$ the negative section descends, splitting the generic conic. For $e=0$
both rulings are invariant, contradicting Corollary~\ref{cor:sxlabels}.

For $1\le n\le3$ we have $H^2=8-n$. By \cite[Proposition~4.32]{BFSZ}, $n=1$
is impossible and $n=3$ would force a contraction to $\PP^2_K$, also
impossible. When $n=2$ we can contract to a del Pezzo surface $Q$ of degree
eight and Picard rank one. Its two geometric rulings are therefore
conjugate. By the equivariant injection
$\operatorname{Pic}(Q_{\overline K})\hookrightarrow
  \operatorname{Pic}(P_{\overline K})$, their quadratic field lies in
$Y$. We shall use this inclusion to bound the genera of the ruling covers
in Section~\ref{sec:two}.

Now suppose one presentation is a rank-one del Pezzo surface of degree at
most four. Any birational rank-one del Pezzo surface is isomorphic to it
over $K$ by \cite[Theorems~1.1, 1.2 and~1.8]{ST}. In degrees at most three
there is no birational Mori conic bundle. In degree four any such bundle is
a smooth cubic surface ruled in conics over $\PP^1_K$, with $n=5$.

To compare two conic bundles, factor the map over $K$ by
\cite[Theorem~A]{BFSZ}. Isomorphisms of fibrations and links of type~II
over a curve preserve the conic pair since birational smooth proper curves
are isomorphic. To leave a conic bundle by a link of type~III one must
reverse a link of type~I. The latter blows up a point of degree $1$ or $4$
in degree nine, of degree $2$ in degree eight, or of degree $1$ in degree
four \cite[Proposition~5.1]{BFSZ}. In particular, a link of type~III
requires $H^2\in\{3,5,6,8\}$.

A link of type~IV preserves the surface and changes its ruling. In
particular it preserves $n=8-H^2$, and $H$ is ample since both extremal
rays are $K_P$-negative. We conclude that for $n=4$ or $n\ge6$ the path
consists entirely of conic bundles with the same $n$. In the latter range
changes of ruling can occur only in degrees one and two, where they are
induced by the Bertini and Geiser involutions, respectively
\cite[Proposition~5.9]{BFSZ}. Thus for $n\ge6$ the conic pair is determined
up to $K$-isomorphism by the birational class.

\subsection{Conic bundles with four or five singular fibres}\label{sub:rulings}
Suppose first that $n=5$. The cubic surface $P$ is the blowup of a rank-one
del Pezzo surface $S$ of degree four at a $K$-point $p$
\cite[Proposition~4.32(3)]{BFSZ}. The planes through the exceptional line
$E$ cut out a pencil of residual conics. This is the other extremal
contraction of $P$, hence the original ruling. The birational class
determines $S$ up to isomorphism by \cite[Theorem~1.2]{ST}. We need to see
that the conic pair is independent of $p$.

In the anticanonical embedding we have $S=Q_0\cap Q_1\subset\PP^4_K$.
Let $\Lambda$ denote the pencil of quadrics. Its singular members
have rank four and form a smooth subscheme of length five
\cite[Theorem~4.1]{ST}. Over $K(\Lambda)$ the point $p$ splits a
hyperbolic plane off the generic form $q_t$. The remaining ternary
form defines the conic of lines through $p$ on $Q_t$.

For a general point $x\in S$, the line $px$ lies on a unique $Q_t$,
determined by the polar equation $B_{q_t}(p,x)=0$. Conversely, a
general such line meets $S$ at $p$ and one further point.

The polar sections vanish to order at least two at $p$ and are
independent by smoothness at $p$ and nondegeneracy of the embedding.
Since the hyperplane sections of the cubic containing $E$ form a
pencil, the two sections span
\[
        \big|\sigma^*(-K_S)-2E\big|=\big|-K_P-E\big|,
                   \qquad \sigma\colon P\to S,
\]
so the generic conic of the ruling identifies with the conic defined
by the reduced form over the parameter line $\Lambda$. As $p$ is
smooth on every member, the reduction preserves all five rank drops
locally. These account for the five marks.

By Witt cancellation the similarity class of the residual ternary form is
independent of $p$. The pencil of quadrics through the anticanonical image
is intrinsic to $S$. Hence $S$ determines the conic pair up to
$K$-isomorphism, including the ramification of its Brauer class over
divisorial places of $K$.

When $n=4$, the conic pair can depend on the ruling. We compare
$(C_1,\alpha_1)$ and $(C_2,\alpha_2)$ by means of three invariants. The
splitting field $Y$ is common to both rulings since it splits the geometric
Picard group minimally. The signed Galois sets need not agree.

The double cover of the geometric base branched at the four marks also has
the same $j$-invariant for both presentations. It suffices to consider a
single change of ruling. In the invariant plane the other fibre class $F'$
satisfies $(F')^2=0$ and $HF'=2$, whence $F'=H-F$ and $FF'=2$. As $H$ is
ample, the map to $C_1\times C_2$ is finite of degree two and flat by
smoothness. Its branch curve is smooth, of geometric bidegree $(2,2)$ by
the double cover formula and $H=F+F'$. It is geometrically connected by
ampleness. Each projection restricts to a double cover of the corresponding
base branched at the four marks. Indeed, a conic fibre is singular
precisely when the branch divisor on the other factor has a double point.
The common $j\in K$ is thus the $j$-invariant of the branch curve.

The third invariant is a residue of the quaternion class. Fix a divisorial
valuation $v$ of $K$ unramified in $Y$ at which $j$ is regular. Let $R$ be
its completed valuation ring, $\pi$ a uniformizer and $\kappa$ the residue
field.

Each marked curve has a smooth proper model over $R$ with finite \'etale
marking. Indeed, after unramified splitting, send three of the marks to
$0,1,\infty$. The remaining coordinate $\lambda$ and $1-\lambda$ are units
by the formula
\[
             j=256\,\frac{(1-\lambda+\lambda^2)^3}
                               {\lambda^2(1-\lambda)^2}.
\]
Over the unramified splitting ring a change of frame carrying one ordered
triple of disjoint sections to another exists and is unique. This proves
descent and uniqueness of the model with its generic identification. For
any $n\ge3$ the same proof works provided the remaining framed coordinates
have distinct reductions away from $0,1,\infty$. Over the complex curve
field $\kappa$ the special conic has a point by Tsen's theorem
\cite[Tag~03RD]{Stacks}. Lifting it to a section, we obtain a line bundle
of degree one identifying the model with $\PP^1_R$.

Let $w_i(v)$ be the valuation at the generic point of the special
fibre of the $i$th model. We compute the residues after completion.
Whenever the smooth marked model exists over the original valuation
ring, completion preserves both the uniformizer and the residue field
at this generic point. We claim that the residues are constant and
that
\begin{equation}\label{eq:surfacevertical}
          \partial_{w_1(v)}\alpha_1=\partial_{w_2(v)}\alpha_2
                 \quad\text{in }\kappa^\times/\kappa^{\times2}.
\end{equation}

We use the second residue rule on an excellent regular surface. At a closed
point the orders of the tame residues of a quaternion on the normalized
prime curves through the point, weighted by residue degrees, have even sum.
This follows from the tame symbol identity \cite[Tag~0EAX]{Stacks} modulo
two. Indeed, the cokernel of the inclusion of a local curve ring in its
normalization has finite length. Multiplication by a nonzero element on
this cokernel has kernel and cokernel of equal length, so the weighted
order is unchanged by normalization.

The only horizontal ramification occurs at the marks. Their characters are
unramified by our assumption on $Y$. Hence the vertical residue is
unramified at every point of $\PP^1_\kappa$. Half its divisor is principal,
so the residue is constant.

To compare the two residues, it suffices to consider a single change
of ruling. Choose coordinates $x,y$ on the two smooth models over
$R$. Since the anti-invariant line bundle on the generic product is
$\mathcal O(-1,-1)$, the double cover has equation
\[
               z^2=c f(x,y),\qquad c=\pi^m u,\quad u\in R^\times,
\]
where $f$ is a primitive integral form of bidegree $(2,2)$. Let
$\delta_x$ be the binary quartic discriminant of $f$ in $y$ and set
$\delta_x=\pi^{n_x}d_x$ with $d_x$ primitive. Define $\delta_y$,
$n_y$ and $d_y$ similarly. By good reduction of the marks, both
$\bar d_x$ and $\bar d_y$ have four simple roots.

We have $n_x=n_y$. To see this, consider $\operatorname{disc}(\delta_x)$
and $\operatorname{disc}(\delta_y)$ as polynomials in the nine coefficients
of a $(2,2)$-form over $\C$. Both are nonzero and homogeneous of degree
twelve. Each vanishes precisely on the locus of singular divisors. If a
divisor contains a fibre, the fibre meets the residual divisor and the
discriminant has a repeated root. Otherwise the projection is finite flat
of degree two and the criterion follows by completing the square.

The forms singular at a specified point form a projective bundle as the
point varies, since the linear system separates first jets. Its image, the
locus of singular divisors, is therefore irreducible. Thus the two
polynomials are proportional. At $f$ their valuations are $6n_x$ and $6n_y$
since the primitive quartics have separable reduction. This proves the
equality.

Choose affine charts in which the leading coefficients in $x$ and $y$
remain nonzero on reduction. For $f=A(x)y^2+B(x)y+C(x)$, completing
the square identifies the class over the $x$-line with
$(cA,\delta_x)$. Its residue is
\[
     \big[(-1)^{mn_x}(\bar u\,\bar A)^{n_x}\bar d_x^{-m}\big]
           \quad\text{in }\kappa(x)^\times/\kappa(x)^{\times2}.
\]
If $n_x=n_y=0$, the residue is constant and the roots are simple, so
$m$ is even and both residues vanish.

Finally, suppose both discriminants vanish on reduction. For either
variable the discriminant condition and Gauss's lemma imply that every
irreducible factor involving that variable occurs with even multiplicity.
Thus $\bar f=a g^2$ for $a\in\kappa^\times$ and $g$ bilinear. Both leading
coefficients are $a$ times squares. Again constancy forces $m$ to be even,
and both residues are $[(\bar u a)^{n_x}]$. This proves
\eqref{eq:surfacevertical} at each change of ruling, hence along the path.

The unit factor can contribute a nontrivial residue. For instance,
over $K=\C(s,t)$ at $t=0$ take
\[
                c=s,\qquad f=(x-y)^2+t(x^2y^2-1).
\]
Both discriminants are $4t(1-X^4+tX^2)$ in the corresponding
coordinate $X$. The primitive reductions are separable. Since
$1+tX^2=X^4$ at each mark, adjoining $\sqrt s$ defines the component
extension. Both residues equal $[s]\ne1$.

\section{Two pencils on a rational surface}\label{sec:two}

Let $K=\C(B)$ be as in Section~\ref{sec:generic}. We consider two
birational presentations over $K$, each with a rational pencil field
$k_i\simeq\C(t_i)\subset K$. We assume that $k_i$ is relatively
algebraically closed in $K$ and that the smooth proper curve $B_i/k_i$ with
function field $K$ has genus zero.

The first assumption can always be arranged by replacing $k_i$ by its
relative algebraic closure in $K$. Indeed, the surface over $K$ in either
presentation is geometrically integral. Hence this closure is also the
relative algebraic closure of $k_i$ in the total field, so the comparisons
respect the replacement. The new base curve is rational since $B$ dominates
it. The new geometric generic fibres are components of the old ones, and
the spaces of classes supported on finitely many fibres do not change.

A \emph{junction} consists of a birational map over $K$ between two
rank-one del Pezzo surfaces of degree six or eight as in
Corollary~\ref{cor:sxlabels}, together with a pencil field as above at each
end.

If $k_1=k_2$, we can compare the presentations over the common pencil
field. In the rest of this section we assume that $k_1\ne k_2$.

We impose the following bounds on the diagrams over $B_i$ after base change
to $\overline{k_i}$.
\begin{enumerate}
\item At a del Pezzo end, the surface fibration over $B_i$ belongs
to a bounded family of diagrams. Its total space may be singular.
\item At a conic end, the model of the threefold field $K(C)$ over
$B_i$, with generic fibre $C/K$, belongs to a bounded family of
diagrams marked by the full divisorial ramification locus of
$\alpha$. We mark this locus \emph{before} changing the pencil
constants and retain even those divisors whose characters split. The
number $n$ of geometric marks on $C$ is bounded.
\end{enumerate}
The latter bound on diagrams concerns only the base of the conic
fibration.

\begin{proposition}\label{prop:pencils}
At least one of the following holds.
\begin{enumerate}
\item Two bounded ends, ordinary or stabilized, realize the
respective total fields over $K$. Each end is marked by a model of
$K$ and by its own pencil. The two ends admit a controlled
comparison over $K$.
\item After replacement over $K$, the comparison is a junction. At each end
the sum of the genera of the geometric generic pencil curves on the label
surfaces is uniformly bounded, counting all components.
\end{enumerate}
\end{proposition}

\subsection{Models of the base}
We construct a model of $K$ for each pencil separately. To bound the model
for the first pencil, we use the second pencil to control the divisors
vertical for the first. We need no bound on the degree of the birational
map between the two models.

\begin{lemma}\label{lem:surflog}
Let $\mathcal B$ be a set of divisorial valuations of $K$. For each
$i$, suppose that the valuations in $\mathcal B$ trivial on $k_i$
have total degree at most $b$ on $B_i$. Then each pencil is a
morphism on some smooth projective model of $K$ with a reduced simple
normal crossings divisor containing every prime on that model with
valuation in $\mathcal B$. The resulting diagrams are bounded in
terms of $b$.
\end{lemma}

\begin{proof}
Resolve both pencils on a smooth projective surface $S$, with general
fibres $F_i$. For $k_i=\C(t_i)$, algebraic dependence of $t_1,t_2$ would
imply $k_1=k_2$ by relative algebraic closedness. Thus
$S\to\PP^1\times\PP^1$ is generically finite and $F_1F_2>0$. Only finitely
many curves are vertical for both pencils. Every other prime with valuation
in $\mathcal B$ contributes to at least one of the degree sums. We may
therefore resolve the union of the primes on $S$ with valuation in
$\mathcal B$. Denote the reduced total transform by $D$ and keep the
notation $S,F_i$. The exceptional curves are vertical for both pencils, so
$DF_i\le b$.

Choose a rational number $0<c<\min\{1/4,1/(b+1)\}$. We have
$LF_i=-2+cDF_i<0$ for $L=K_S+cD$. We shall contract curves in the fibres of
the first pencil until the negative of the pushforward of $L$ is ample.

Let $V\subset F_1^\perp\subset N^1(S)_{\mathbb R}$ be the cone
generated by $F_1$ and the components of the reducible fibres of the
first pencil. This cone spans $F_1^\perp$. Indeed, every integral
divisor of degree zero on the generic curve is principal there and
hence linearly equivalent on $S$ to a vertical divisor.

The decompositions of the reducible fibres place $F_1$ in the
relative interior of $V$. Thus a boundary class is represented by an
effective combination omitting $F_1$ and at least one component of
each reducible fibre. Its support is negative definite by the
intersection matrix of a fibre.

Fix an ample integral divisor $H$ and set, for $s\ge0$,
\[
 A_s=H+mF_1+sF_2,\qquad r_s=\frac{-LF_1}{A_sF_1},
              \qquad Z_s=L+r_sA_s\in F_1^\perp .
\]
Since $r_0$ is independent of $m$, we may choose $m\gg0$ integral
with $Z_0$ in the relative interior of $V$. On the other hand,
$Z_sF_2\to LF_2<0$ as $s\to\infty$. Since $F_2$ is nef, $Z_s$ must
leave $V$. The first value $s_*$ at which it meets the boundary is
rational, since $(A_sF_1)Z_s$ is affine-linear over $\Q$ and $V$ is
rational polyhedral. For $A=A_{s_*}$ and $r=r_{s_*}$ we obtain
\[
                  L+rA\equiv E
\]
with $A$ ample and $E$ an effective rational vertical divisor with
negative definite support, possibly zero.

If $E\ne0$, some component $C$ satisfies $EC<0$ and hence $LC<0$. Since
$C^2<0$ and the other generators of $V$ meet $C$ nonnegatively, its class
spans a relative extremal ray. By \cite[Theorems~3.2 and~3.3]{Fuj} the
contraction over the pencil contracts $C$ alone and has $\Q$-factorial
target.

The numerical equality descends by the projection formula. The new
intersection matrix is the Schur complement and remains negative definite.
The pushforward of $A$ is ample by Nakai--Moishezon, since its pullback
$A-(AC/C^2)C$ has positive square and meets every other curve positively.
The general fibre and the images of the remaining fibre components
still generate the relative cone of curves, as every vertical curve
on the target has a vertical strict transform. A component of negative
square meets all the other generators nonnegatively and hence still
spans an extremal ray. We can therefore repeat the contraction until
the support of $E$ is exhausted.

On the resulting projective surface $X$ with transformed boundary
$D_X$ we have
\[
               P=-(K_X+cD_X)\equiv rA_X\quad\text{ample}.
\]
The pair $(X,cD_X)$ is $(1-c)$-lc. Indeed, the initial pair has this
property by simple normal crossings, and the log discrepancies can
only increase since at each contraction $f$ we have $L=f^*f_*L+aC$
with $a=LC/C^2>0$. The pencil remains a morphism and $D_X$ contains
every prime on $X$ with valuation in $\mathcal B$.

By \cite[Theorem~1.1]{Bir} the surfaces $X$ form a bounded family. Choose a
bounded very ample polarization $J$. Adjunction on a general hyperplane
section bounds $-JK_X$, and $JD_X\le -JK_X/c$, so the pairs are bounded as
well. In particular $P^2$ takes only finitely many values. Indeed, after
resolving the pairs over strata, the intersection matrices of the
exceptional curves, the canonical class and the strict transform of the
boundary range over finite sets. Orthogonality to the exceptional curves
determines their coefficients in the numerical pullback of $P$.

A general pencil fibre $F$ on $X$ satisfies $F^2=0$ and $0<PF\le2$.
Projecting $J,F$ onto $P^\perp$ and applying Cauchy--Schwarz there,
we obtain
\[
                      JF\le \frac{2(JP)(FP)}{P^2}.
\]
As $JP\le -JK_X$, this bounds the graph degree $J^2+2JF$. Resolve
these bounded diagrams with their boundaries, marking all exceptional
curves. Interchanging the pencils produces the second model.
\end{proof}

\subsection{Finite covers and cross-ratios}
Let $U$ be the complement of the marked divisor on either model of
Lemma~\ref{lem:surflog}. A finite normalization unramified at every prime
of $U$ is \'etale over $U$ by purity \cite[Exp.~X, Th\'eor\`eme~3.1]{SGA1}.
We need boundedness of these covers with their deck actions for bounded
degrees.

After stratification and base changes of finite type, take smooth proper
compactifications with relative simple normal crossings boundary over a
smooth connected stratum $R$. As in Section~\ref{sec:quad}, their
complements are topologically locally trivial over $R$. The fundamental
group of each complement is finitely generated by semialgebraic
triangulation. By the Riemann existence theorem \cite[Exp.~XII,
Th\'eor\`eme~5.1]{SGA1} the number of isomorphism classes of finite \'etale
covers of a fixed degree is finite and locally constant. This remains true
for covers equipped with an action of a fixed finite group over the base.

We need representatives of all these classes in a single family. Choose a
countable algebraically closed field $F\subset\C$ over which the stratum
and diagram are defined, and a complex point of $R$ generic over $F$. The
covers on this fibre and their actions descend by finite presentation to a
finitely generated extension of $F(R)$ in $\C$. Spread out a full set of
representatives over a smooth irreducible $F$-variety dominating $R$. After
shrinking, the covers are finite \'etale and the actions satisfy the group
laws. The chosen field embedding lifts the original complex point to this
parameter variety.

The parameter variety remains connected over $\C$. Over a small
contractible ball every topological cover with its group action is pulled
back from a fibre. Hence the list is complete without repetitions
throughout the parameter variety. Its image contains a dense open of $R$,
so boundedness follows by Noetherian induction. We normalize the projective
bases in the covers and resolve equivariantly on strata, preserving the
covers over $U$ and marking the full inverse image of the boundary.

Let $f$ be a nonconstant rational function on such a smooth covering
surface, with the divisors over $0,1,\infty$ supported on the marked
boundary. A general smooth curve $A$ in a bounded very ample system
avoids the indeterminacy locus and meets a general level divisor.
Thus $f|_A$ is nonconstant and Riemann--Hurwitz yields
\begin{equation}\label{eq:threevalues}
      \deg(f|_A)\le 2g(A)-2+
              \#(f|_A)^{-1}\{0,1,\infty\}.
\end{equation}
The reduced boundary meets $A$ in a bounded number of points. This
bounds the degree $A^2+2\deg(f|_A)$ of the graph in the product
polarization, also for constant functions. For a bounded number of
such functions, the joint graph is the component dominating the
surface in the intersection of the pullbacks of the individual
graphs. Hence it too is bounded.

\subsection{Comparison over the surface field}
\begin{proof}[Proof of Proposition~\ref{prop:pencils}]
\emph{Conic bundles with at least four singular fibres.}
Suppose one presentation is a conic bundle with $n\ge4$. For $n\ge5$ we
have a common pair $(C,\alpha)$ by Sections~\ref{sub:surflinks}
and~\ref{sub:rulings}, even if the
other presentation is a del Pezzo surface of degree four. For $n=4$ the two
pairs have the same $Y$ and $j$ by Section~\ref{sub:rulings}. In both cases
$[Y:K]\le 2^n n!$. We use $(C,\alpha)$ for the pair on either side.

Let $\mathcal B$ consist of the following divisorial places of $K$.
\begin{enumerate}
\item All places ramified in $Y$.
\item For $n=4$, the poles of $j$. For $n\ge5$, all places below
a place of $Y$ where a cross-ratio of four distinct marks specializes
to $0,1$ or $\infty$.
\item Among the remaining places, those where the quaternion has
nonzero residue along the special fibre of the smooth marked model of
the base conic. This model exists by the frame construction of
Section~\ref{sub:rulings}. The condition is independent of the end by
\eqref{eq:surfacevertical} for $n=4$ and by uniqueness of the model
for $n\ge5$.
\end{enumerate}

We check the degree hypothesis of Lemma~\ref{lem:surflog}. At a conic end,
consider the original diagram over $B_i$ before changing constants. Omit
the points where the family of genus-zero curves is not smooth or the
horizontal marking is not finite \'etale with disjoint geometric sections.
Omit also the images of all vertical ramification divisors. Each closed
point splits into as many geometric points as its degree, so boundedness of
the geometric diagram bounds the total degree of the omitted points.

At every remaining point the second residue rule on the smooth surface over
$k_i$ implies that the horizontal characters are unramified. Indeed,
through each point of the marking there passes just one mark and no
ramified vertical curve. Thus inertia fixes the signed labels. Disjointness
of the marks implies that the cross-ratios avoid $0,1,\infty$ and, for
$n=4$, that $j$ is regular. By uniqueness of the smooth marked model the
last condition on $\mathcal B$ adds no further points. This bounds the
total degree on $B_i$.

At a del Pezzo end of degree four paired with a conic bundle, restrict to
the smooth del Pezzo locus over $B_i$. Its complement has bounded degree.
The fibres are complete intersections, so the relative anticanonical
embedding and the rank-two bundle of quadrics through the image commute
with base change. By \cite[Theorem~4.1]{ST} the five discriminant points
form a finite \'etale marking. Again the cross-ratios avoid $0,1,\infty$.

Over each local ring of this open the point $p$ of
Section~\ref{sub:rulings} defines a section by properness. Its reduction
cannot be a vertex of any quadric of the pencil, since the two gradients on
the special intersection are independent. Thus locally on the parameter
line a primitive vector representing $p$ pairs to a unit with a second
vector. We can make the latter isotropic and split off a hyperbolic plane.

The remaining ternary form is unimodular at the generic point of the
vertical fibre. After unramified base change it has rank two along the five
sections, with nonsingular binary quotient of unit determinant. Hence the
vertical residue vanishes and the signed labels are unramified. This also
applies when $p$ specializes to a point on a line.

We can now apply Lemma~\ref{lem:surflog} and construct the cover with field
$Y$ over each of the two models. For every cross-ratio the divisors over
$0,1,\infty$ lie in the marked boundary of the cover. In the case $n=4$
this follows from the inclusion of the poles of $j$. Thus
\eqref{eq:threevalues} bounds the graphs of the coordinates in any frame.
By normality each of the remaining coordinates and its difference from one
are units on the open cover. Varying the frame we see that the sections are
disjoint.

A deck transformation permutes the marks. The images of the three frame
sections determine a regular change of coordinates on the open cover with
bounded graph. The cocycle identities hold there since they hold
generically. Descending the bundle of relative anticanonical sections, the
conic equation and the marking along the finite \'etale torsor, we recover
the prescribed marked conic in a bounded family.

Since the smooth family has one-dimensional fibres, every vertical prime
lies over a prime of the base. The third condition on $\mathcal B$
therefore excludes ramification on this open away from the horizontal
marks. In bounded families we compactify and resolve the threefolds and
their morphisms, taking a log resolution of the boundary together with the
closures of the marks. Among all resulting components, including the
exceptional divisors, we retain those where $\alpha$ ramifies. We have
boundedly many choices without having to bound an equation for $\alpha$.
The threefolds are rationally connected as they are dominated by the cubic.
Applying Proposition~\ref{prop:quad} to bound the resolved residue covers,
we obtain stabilized ends as in Proposition~\ref{prop:stablecompare}.

\smallskip\noindent\emph{Degrees six and eight.}
Consider now a conic bundle with $n=2$. The argument over $B_i$ above still
bounds the degree of the branch locus of $Y$. After extension of constants
to $\overline{k_i}$, Riemann--Hurwitz bounds the sum of the genera of the
components of the normalization of $B_i$ in $Y$. Replace the conic bundle
by the degree-eight surface of Section~\ref{sub:surflinks}. Its ruling field
lies in $Y$, so Riemann--Hurwitz on each component also bounds the pencil
genera of the ruling field. The same argument applies to a ruling field
contained in any extension of bounded degree with bounded pencil genera.

Suppose the original presentation is a del Pezzo fibration of degree six or
eight. Over an open subset of the smooth del Pezzo locus a geometric
generic splitting spreads out over a finite \'etale cover. The
configurations of lines in degree six
and the components of the scheme of rulings in degree eight descend to
finite \'etale schemes on this open. Spreading out from the generic points
of the parameter spaces and using Noetherian induction, we obtain finitely
many strata and a uniform bound on the number of omitted points of the base
curves. Since the geometric diagrams and the degrees of the covers are
bounded, Riemann--Hurwitz bounds the genera of the normalized
compactifications.

If either surface now has degree six or eight, so does the other by
Section~\ref{sub:surflinks}. This is the junction of alternative~(2).

\smallskip\noindent\emph{Degrees one to four.}
It remains to consider two isomorphic del Pezzo surfaces over $K$. Denote
the common surface by $P$, its degree by $e$ and the splitting field of its
exceptional curves by $L$. Over $\overline K$ we may contract
$9-e$ disjoint exceptional curves to the plane \cite[Theorem~2.2(iv)]{ST}. In the
blowup basis the Picard lattice with anticanonical vector $h$ depends
only on $e$. For any exceptional class $E$, the vector $E-h/e$ has
fixed square in the negative definite lattice
$\frac1e\operatorname{Pic}(P_{\overline K})\cap h^\perp$. Conversely,
each class with $hE=1$ and $E^2=-1$ contains a unique exceptional
curve by Riemann--Roch, ampleness and negativity. The permutation
action on the exceptional curves therefore bounds $[L:K]$.

The plane form splits over $L$ since the contracted curves map to rational
points there. For each ordering of $9-e$ disjoint exceptional curves,
choose the frame taking the first four images to the coordinate points and
$(1:1:1)$. No three images are collinear, so the others have coordinates
$(1:x_j:y_j)$ with $x_j,y_j$ avoiding $0,1,\infty$. We mark every place
ramified in $L$ and every place below a place of $L$ where one of these
framed coordinates specializes to $0,1$ or $\infty$.

The relative scheme of exceptional curves is finite \'etale over the smooth
del Pezzo locus of $B_i$. The normal bundle $\mathcal O_{\PP^1}(-1)$ has no
sections and no first cohomology, so the tangent and obstruction spaces
vanish. For properness, take the closure of an exceptional curve over a
discrete valuation ring. This flat Cartier divisor on the smooth family has
special fibre without embedded points. Ampleness and anticanonical degree
one imply geometric integrality. Its square is still $-1$, so adjunction
shows that it is a smooth rational curve. On the ordering cover
disjointness is open and closed by constancy of intersection numbers.

We check that none of the special values occurs on this locus. Work over a
discrete valuation ring on the cover ordering all exceptional curves, whose
generic components have field $L$. The closure of the pullback of a line on
the generic plane is Cartier since the total space is regular. Denote its
class on the geometric special fibre by $\ell$. Then $3\ell$ is the sum of
$h$ and the classes of the corresponding disjoint curves. Since the Picard
group is torsion free, $\ell$ is the pullback of a line under the
contraction of these curves.

On both fibres the three sections generate the line bundle and its higher
cohomology vanishes. Base change now yields a relative contraction to the
plane. All the points, including the four defining the frame, remain in
general position. Only the complement of the smooth del Pezzo locus
can therefore contribute to the degree sums. Its degree is bounded
by our hypothesis on the geometric diagrams, which include the
fibration over $B_i$.

Apply Lemma~\ref{lem:surflog} and the finite-cover construction to $L$. On
each model the graphs of the framed coordinates are bounded by
\eqref{eq:threevalues}. After removing a bounded locus if necessary to
preserve general position, blow up the framed points on the open cover.
Label the exceptional curves by their classes in the blowup basis. An
isomorphism inducing a prescribed permutation of the labels is unique if it
exists, since an automorphism fixing all labels descends to a plane
automorphism fixing the four frame points.

Using a common very ample multiple of the anticanonical class, we
parametrize the projective linear isomorphisms respecting the labelled
incidences by a scheme of finite type. By constructibility and
characteristic zero, on the locus where a solution exists it varies
algebraically on strata by uniqueness. Restrict the coordinate graphs to
these strata and remove all deck translates of the excluded loci. On the
resulting dense open with bounded complement, the deck permutations
determine bounded descent maps. The cocycle identities follow from their
validity at the generic point. Descending the equivariant anticanonical
multiple and its bundle of sections, then compactifying and resolving
together with the morphisms, we obtain ordinary ends.

For both constructions in alternative~(1) the geometric general fibres over
the surface are rational. By \cite[Corollary~1.3]{GHS} applied over a
rational curve the geometric general fibres over each pencil are rationally
connected. The markings have connected fibres by geometric integrality of
the generic fibres and Stein factorization. The controlled comparison over
$K$ follows from Proposition~\ref{prop:compare}
or~\ref{prop:stablecompare}.
\end{proof}

\section{Successive changes of pencil}\label{sec:junctions}

The second alternative of Proposition~\ref{prop:pencils} leads us to
consider a sequence of junctions in the sense of Section~\ref{sec:two}. We
allow the two pencil fields at a junction to coincide. The surface field
may change from one junction to the next. Between consecutive junctions
we allow an arbitrary birational map of the total fields over their
common pencil field.

\begin{proposition}\label{prop:sxstring}
Suppose that at each end of every junction the sum of the genera of
the geometric generic pencil curves on the label surfaces is
uniformly bounded, counting all components. Assume also that the two
outside comparisons are over the respective pencil fields and have
ordinary or stabilized ends marked as in
Proposition~\ref{prop:compare} or~\ref{prop:stablecompare}. Then the
sequence induces a controlled comparison of the two outside small
lattices with the prescribed action on $T$. The bounds are
independent of the number of junctions.
\end{proposition}

We compare integral lattices on the label surfaces so that only the maps at
the two ends of the sequence contribute denominators.

If the two pencils at a junction have the same field, compose the three
maps over this field and omit the junction. If none remain,
Proposition~\ref{prop:compare} or~\ref{prop:stablecompare} applies over the
common pencil. At each remaining junction the pencil fields are
algebraically independent by relative algebraic closedness.

\subsection{Incidence correspondences}
Over a surface field we can compare the label surfaces themselves. Over a
pencil field we can initially compare only the Jacobians of their generic
fibres. To relate these comparisons to $T$, we work modulo classes
supported on finitely many fibres.

Let $f\colon N\to C$ be a surjective morphism from a smooth
projective surface or fourfold to a smooth projective curve. Denote
by $W_f$ the space of rational middle cohomology classes supported on
finitely many fibres. Set $H_N=H^{\dim N}(N,\Z)_{\rm free}$ and
\begin{equation}\label{eq:reduction}
 Q_{N,f}=\frac{H_N\cap W_f^\perp}
                  {H_N\cap W_f^\perp\cap W_f}.
\end{equation}
The denominator is the saturated radical of the numerator. Thus the
quotient is a nondegenerate Hodge lattice by localization. To compare
surfaces with fourfolds, we reverse the sign of the intersection form
on surfaces and apply the twist $(-1)$.

On a surface $W_f$ is spanned by the fibre components. By passing to the
Stein curve we see that its radical is the fibre line. The index theorem
implies that the signed form is positive on real $(1,1)$-classes before
twisting. The rational transcendental part is unchanged. A blowup at a
point adds a vertical orthogonal generator of square $-1$ for the ordinary
intersection form. Thus a birational map over the curve identifies the
reductions integrally.

For each fourfold the general pencil fibre is rationally connected by
\cite[Corollary~1.3]{GHS}, since it fibres in geometrically rational
surfaces over a rational curve. The fourfold is birational to the cubic, so
the semidefiniteness argument of Section~\ref{sub:graph} applies, also on
smooth resolutions of graphs over the curve. In fact the real $(2,2)$-part
of \eqref{eq:reduction} is positive definite. A null vector of type $(2,2)$
in $W_f^\perp$ is orthogonal to all real classes of this type in
$W_f^\perp$ by semidefiniteness and to the remaining types by bidegree. It
therefore lies in $W_f$.

By localization, a correspondence over the curve and its transpose preserve
vertical classes, hence also their orthogonal complements and radicals by
adjunction. On a smooth resolution of a birational graph over the curve the
two pullbacks induce integral isometric embeddings on \eqref{eq:reduction}.
The graph acts by one pullback followed by the adjoint of the other. In
particular its action is integral and contractive on real Hodge classes.

Resolve both pencils at a junction on the same surface $B$ and choose the
models in \eqref{eq:labels} over $B$. Recall the divisor classes attached
to the labels in Section~\ref{subsec:labels}. Take the closure in
$S_a\times_B M$ of a representative of $3H_i$, $2F_j$ or $2D_i$ over the
label field and divide the cycle by $3$, $2$ or $2$, respectively. Denote
the resulting correspondence by $\Gamma_a$. For the induced map $\Gamma$
from the direct sum, the adjoint with respect to the signed pairing is
$\Gamma^\dagger=-\Gamma^t$.

We shall compose these correspondences over a smooth surface or curve $R$.
For projective $X,Y,Z$ with $Y$ smooth, apply $\Delta_Y^!$ to the exterior
product of the cycles on $X\times_R Y$ and $Y\times_R Z$, and push forward
to $X\times_R Z$. Compatibility with proper pushforward identifies the
image on $X\times Z$ with ordinary composition.

Over an open on which the morphisms are smooth and the cycles flat, factor
the diagonal through $Y\times_R Y$. Pullback along the diagonal of the base
produces the relative product. The subsequent pullback along the relative
diagonal computes intersection on the generic fibre and, by commutativity
of refined pullbacks, on a general closed fibre \cite[Tags 0FF0, 0FF6 and
0FC0]{Stacks}.

\begin{lemma}\label{lem:sxinc}
For the signed pairing, $\Gamma$ induces an isometric embedding of
$\bigoplus_a H^2_{\rm tr}(S_a)(-1)$ into $H^4(M,\Q)$. Its image
contains $T_{\Q}$, which is orthogonal to vertical cohomology for
both pencils. Fix either pencil and denote all the induced morphisms
by $f$. Then
\[
 \Gamma\colon\bigoplus_a Q_{S_a,f}\otimes\Q
                  \longrightarrow Q_{M,f}\otimes\Q
\]
is an isometric embedding. Multiplication by six clears the
denominators of both this map and its adjoint.
\end{lemma}

\begin{proof}
Let $J_{ab}$ denote the $a\times b$ matrix of ones. On the geometric
generic fibre the intersection matrices are
\[
 \begin{array}{ll}
 (H_i H_j)=2J_{22}-I_2, & (F_i F_j)=J_{33}-I_3,\\
 (H_i F_j)=J_{23}, & (D_i D_j)=J_{22}-I_2 .
 \end{array}
\]
The entries of these matrices are the generic coefficients of
$\Gamma_b^t\Gamma_a$ on $S_a\times_B S_b$. Since each $b_a$ is finite
away from finitely many points of $B$, any surface component that
does not dominate $B$ is a product of two curves contracted to the
same point. It acts trivially on transcendental classes and on both
reductions since the curves are vertical for both pencils.

Modulo products of contracted curves a matrix of ones acts by
$b_b^*b_{a*}$. This action vanishes on transcendental cohomology since $B$
is rational, and on the reductions since $Q_{B,f}=0$. Indeed, any divisor
of degree zero on the generic genus-zero curve is principal there. Thus
$\Gamma^t\Gamma=-I$ on both spaces. Since the classes in
\eqref{eq:reduction} have integral representatives, it suffices to clear
the denominators of the cycles.

The divisor classes contain no copy of $V$. The embedding on transcendental
cohomology therefore proves the reverse inequality in \eqref{eq:labels}. By
semisimplicity the image after twisting by $(1)$ contains the whole
$V$-isotypic part. In particular $\Gamma\Gamma^\dagger$ is the identity on
$T_\Q$. The transpose takes vertical classes on $M$ to vertical divisor
classes on the $S_a$. Hence $T_\Q$ is orthogonal to $W_f$ for either pencil
and, by nondegeneracy, injects into the reduction.
\end{proof}

For a comparison with graph action $U\colon H^4(M,\Q)\to H^4(M',\Q)$,
set
\begin{equation}\label{eq:transfer}
                A=(\Gamma')^\dagger U\Gamma .
\end{equation}
We call a map a \emph{partial matching} if each source and each
target summand occurs in at most one nonzero block.

\begin{lemma}\label{lem:sxsurface}
For a birational map over $K$, the action of \eqref{eq:transfer} on
transcendental second cohomology is a partial matching of label
surfaces. For each matched pair the label fields are isomorphic
over $K$, and the corresponding block acts by the induced birational
identification up to sign.
\end{lemma}

\begin{proof}
On the geometric generic surfaces consider the integral orthogonal
complements of the canonical classes. The graph takes the first complement
into the second. Indeed, the reverse transform of the target canonical
class is Galois invariant and hence rationally proportional to the source
canonical class by the rank-one hypothesis. For the negative intersection
form this map is contractive, since projection from a common resolution
removes a negative definite exceptional part.

For the sextic, the orthogonal complement with the signed form is
$A_1\perp A_2$, generated by $H_1-H_2$ and the differences $F_i-F_j$.
Indeed, these roots span a lattice of determinant six and $K_P$ is
primitive of square six in the unimodular blowup lattice. For the
product, the orthogonal complement is $A_1$, generated by $D_1-D_2$.

Each summand $A_1$ or $A_2$ is the augmentation lattice of its label
set. The Galois action on each set is transitive, since otherwise the
augmentation lattice would contain a nonzero invariant, contrary to the
rank-one hypothesis. Each summand is therefore irreducible over $\Q$.
Indeed, on three labels the group contains a three-cycle, whose minimal
polynomial on the augmentation space is $x^2+x+1$. A nonzero equivariant
map between two summands is thus an isomorphism over $\Q$.

An injective integral contraction takes roots to roots, since the minimum
square is two. In $A_2$ the sum of the simple roots is a root, so their
pairing is preserved as well. Equality of determinants now implies that the
map is an isomorphism. Each isometry is a permutation up to a common sign.
Indeed, in rank two there are six choices for one simple root and two for
its neighbour, all realized in this way. Removing the common sign we obtain
a Galois-equivariant bijection of label sets, since the permutation action
on the augmentation space is faithful.

Under the incidences the sum-zero coordinate lattices map isometrically to
these root blocks, with inverse the signed transpose. Constant vectors map
to the canonical line, and equivariance excludes maps between constant and
augmentation subspaces. On subtracting the signed permutation graphs from
\eqref{eq:transfer}, we are thus left with generic matrices constant on
each block. Their actions factor through $B$ up to products of contracted
curves, as in Lemma~\ref{lem:sxinc}. Both terms vanish on transcendental
second cohomology.
\end{proof}

\subsection{Jacobians of the generic fibres}
Between consecutive junctions the graph is defined over the common pencil
curve. Choose a smooth resolution $p\colon Z\to M$, $q\colon Z\to M'$ of
this graph and take $U=q_*p^*$ in \eqref{eq:transfer}. We compose the
correspondences over the pencil curve. For a general closed point $t$
of this curve set $N=M_t$ and $C_a=(S_a)_t$.

\begin{lemma}\label{lem:sxppav}
On the geometric generic label curves, \eqref{eq:transfer} induces a
Galois-equivariant partial matching of positive-genus components by
isomorphisms of principally polarized Jacobians. Each match
identifies the corresponding Stein fields over the pencil. In genus
at least two, it also identifies the label surface fields over the
pencil and induces the specified action on Jacobians up to sign.
\end{lemma}

\begin{proof}
We first prove that on the complex fibre over $t$ the incidence
correspondence induces an integral isometric embedding
\begin{equation}\label{eq:jacobian}
       \bigoplus_a H^1(C_a,\Z)(-1)\longrightarrow
                        H^3(N,\Z)_{\rm free}.
\end{equation}
We use cup product on curves and its negative on threefolds. Over
$\Q$ this follows from the intersection matrices in
Lemma~\ref{lem:sxinc} since $C_a\to B_t$ is finite and $H^1(B_t)=0$.

To check integrality despite the factors $1/2$ and $1/3$, spread out
the split presentation and the divisor identities over a finite
\'etale cover of a dense open subset of $B$. Let $C$ be a connected
component of $C_a$. At its generic point the incidence represents a
Galois-invariant integral class in the geometric Picard group. Since
$C$ is a complex curve, the obstruction group $\operatorname{Br}(\C(C))$
vanishes by Tsen's theorem \cite[Tag~03RF]{Stacks}. By Hilbert 90 the
map to the geometric Picard group is injective, so the descended
divisor and the incidence agree over $\C(C)$ with rational coefficients.
Modulo rational equivalence their closures differ by cycles over
finitely many points of $C$. These act trivially on $H^1(C)$, proving
\eqref{eq:jacobian}.

After shrinking the base we may assume that $Z_t$ is smooth and birational
to both threefold fibres. As $Z_t$ is rationally connected,
$H^1(Z_t)=H^{3,0}(Z_t)=0$. Thus $H^3(Z_t,\Z)_{\rm free}(1)$ is a polarized
lattice of weight one by primitivity, unimodular by Poincar\'e duality. It
defines a principally polarized abelian variety. By the projection formula,
pullbacks along $p_t$ and $q_t$ embed the two curve lattices integrally and
isometrically into this lattice. Relative composition identifies the action
of \eqref{eq:transfer} on $H^1$ with the first embedding followed by the
adjoint of the second.

A unimodular polarized sublattice splits off orthogonally over $\Z$
and thus determines a principally polarized factor. The Jacobian of a
connected curve of positive genus is indecomposable, and the
decomposition into indecomposable principally polarized factors is
unique as a decomposition by subvarieties \cite[\S2.1]{BW}. Thus each
block vanishes unless the two factors coincide, in which case it is
their polarized identification.

To pass to the geometric generic fibre, separate its components over a
finite Galois extension of the pencil field. The divisor correspondences on
products of curves induced by \eqref{eq:transfer} define rational
homomorphisms of Jacobians. Spread these out over a connected smooth open
of the covering curve. After clearing denominators the maps of integral
local systems are the fibrewise correspondence maps. Thus the set of
vanishing blocks is locally constant.

On a matched block the map is $u/m$ for a homomorphism $u$ of abelian
schemes. Integrality on general complex fibres implies that $u$ kills the
finite \'etale $m$-torsion generically. Hence it factors through
multiplication by $m$. The same applies to the polarized adjoint, and the
inverse identities hold generically since they hold on a dense set of
fibres.

The matching and the maps are equivariant since the original cycle is
defined over the pencil field. For each label surface the geometric
generic components form one orbit indexed by the embeddings of its
Stein field. Each match identifies entire orbits and descends to a
polarized isomorphism over the identified Stein fields.

In genus at least two, the Torelli theorem \cite[Theorem~12.1]{MilJ}
determines both the sign and the curve isomorphism uniquely in the
nonhyperelliptic case. In the hyperelliptic case we may choose the
positive sign, which again determines the isomorphism uniquely. The
isomorphisms therefore descend, with constant sign on each orbit.
Passing to function fields, we obtain the asserted birational maps of
surfaces.
\end{proof}

\subsection{The integral lattice of a pencil}
In genus one the curves in a matched pair may be distinct torsors under
isomorphic Jacobians. We recover the lattice \eqref{eq:reduction} from the
polarized integral local system of the Jacobian.

\begin{lemma}\label{lem:sxparabolic}
Let $f\colon S\to C$ be a surjective morphism with connected fibres
from a smooth projective surface to a smooth projective curve.
Let $j\colon U\hookrightarrow C$ be a nonempty open over which
$f$ is smooth and set $\mathbb L=(R^1f_*\Z)|_U$. There is a natural
integral isometry
\begin{equation}\label{eq:parabolic}
           Q_{S,f}\simeq H^1(C,j_*\mathbb L)_{\rm free}
\end{equation}
for the negative intersection form on the left and the cup product
with fibrewise alternating trace on the right. On the Stein curves
this isometry identifies the rational action of \eqref{eq:transfer}
on the reductions with the partial matching by integral Hodge
isometries induced by Lemma~\ref{lem:sxppav}. In genus at least
two these isometries are the signed birational actions.
\end{lemma}

\begin{proof}
We keep torsion in the Leray spectral sequence. Integration identifies
$H^2$ of a proper curve with the free group on its irreducible components.
By proper base change the first step $F^1H^2(S,\Z)$ of the Leray filtration
is the orthogonal complement of the fibre components, since it is the
kernel of restriction to $H^0(C,R^2f_*\Z)$. The second step is the image of
$H^2(C,\Z)$. Its generator, the fibre class, may be divisible, but its
rational span is the radical of the vertical space. No differential meets
bidegree $(1,1)$ since the base has cohomological dimension two. Hence
\[
 F^1H^2(S,\Z)/F^2H^2(S,\Z)=H^1(C,R^1f_*\Z).
\]
Passing to the free quotient removes torsion in $H^2(S,\Z)$ and
saturates the fibre line, yielding \eqref{eq:reduction} even for
multiple fibres.

The kernel and cokernel of $R^1f_*\Z\to j_*\mathbb L$ are supported
at finitely many points, and the cokernel is finite by rational local
invariant cycles \cite[end of \S2.5]{dCMH}. Factoring through the
image sheaf, we obtain a surjection on $H^1$ with finite kernel and
hence an isomorphism on the free quotients.

The sign in the pairing comes from the Leray product. In bidegree $(1,1)$
the cup product on the base combined with fibrewise cup product acquires
the sign $(-1)^{1\cdot1}=-1$. The trace $R^2f_*\Z\to j_*\Z=\Z$ is defined
by restriction and integration on the smooth locus. Hence the traced
pairing factors through $j_*\mathbb L$. In total degree four only bidegree
$(2,2)$ occurs and no differential meets it. The trace on $H^2(C,-)$ agrees
with integration on $S$, as can be checked on the compactly supported top
class of a smooth disc times a fibre generator. This proves
\eqref{eq:parabolic}.

It remains to compare the actions. Take a noncompact smooth open $U_0$ of
the common pencil curve over which all families are smooth and the Stein
covers are \'etale. For the map to $U_0$ the kernel of restriction in
degree two to the fibres is $H^1(U_0,R^1 f_*\Q)$, since $U_0$ has
cohomological dimension one for local systems. A relative divisor
correspondence acts here by its map on $R^1$. Indeed, pullback, cup product
with the divisor and integration along the projection preserve the base
filtration. A term of positive base index in the divisor would contribute
in filtration at least two, which vanishes.

On each Stein curve the Leray spectral sequence for the open immersion
embeds the rationalization of the right-hand side of \eqref{eq:parabolic}
into $H^1$ of the corresponding open. We may remove further smooth fibres
without changing $j_*\mathbb L$. For disconnected fibres the local system
on $U_0$ is the finite \'etale pushforward from the Stein cover and has the
same $H^1$. By naturality of the Leray filtration the injection just
described is restriction on the reduction. The fibrewise action therefore
determines the rational action on the reductions.

By Abel--Jacobi the curves and their Jacobians have canonically isomorphic
integral $H^1$ local systems. Indeed, translations act trivially, so the
identification is independent of local sections even for genus-one torsors.
The identified Stein fields have isomorphic smooth projective models.
Applying $j_*$ to the matched polarized systems on these curves we obtain
integral isometries by \eqref{eq:parabolic}. The genus-zero systems vanish.
The calculation over the open curve identifies the rational actions with
those of \eqref{eq:transfer}, so these are Hodge isometries. In genus at
least two the same calculation applied to the signed graphs proves the last
assertion.
\end{proof}

At a junction we have two reductions on each matched label surface. To
compose the comparisons we need a lattice intrinsic to the surface. We may
omit the surfaces with $p_g\le1$ since the distinguished summand projects
to zero on them by Lemma~\ref{lem:wittvertical}. Let $S$ be the minimal
model of one of the remaining surfaces. As in Section~\ref{sub:vertical},
$K_S$ is nef and numerically nonzero.

Suppose $K_S^2=0$ and let $|K_S|=Z+|M|$ with $Z$ fixed. Nefness
implies $K_SM=0$. By the index theorem, $M^2\leq0$, with equality
only if $M$ is numerically proportional to $K_S$. Since two general
members of $|M|$ have no common component, $M^2=0$ and the system is
base point free. Its image is a curve. A general fibre of the Stein
factorization $f_K$ is numerically proportional to $K_S$ and has
genus one by adjunction.

With the sign and twist of \eqref{eq:reduction}, define
\begin{equation}\label{eq:surface-lattice}
 \mathcal L(S)=
 \begin{cases}
 K_S^\perp\subset H^2(S,\Z)_{\rm free}, & K_S^2>0,\\
 Q_{S,f_K}, & K_S^2=0 .
 \end{cases}
\end{equation}
These lattices are positive on real Hodge classes. Birational
identifications preserve them, since a birational map of nonruled
minimal surfaces is an isomorphism \cite[Th\'eor\`eme~V.19]{Beau}.

Consider a pencil with connected general fibre of genus one. Let $A$ be its
moving class on $S$ and $m_j$ the successive base multiplicities.
Adjunction on a resolution yields $K_S A+\sum_jm_j=0$. Thus the pencil is
base point free and $A^2=K_S A=0$. By the index theorem $K_S^2=0$ and $A$
is numerically proportional to $K_S$. The pencil and $f_K$ each contract a
general fibre of the other. Their Stein fields coincide, so the two
fibrations agree up to an isomorphism of bases. The same adjunction
calculation rules out pencils of genus zero.

The genus-one isometries of Lemma~\ref{lem:sxparabolic} thus act on
\eqref{eq:surface-lattice}. They preserve $p_g$ because the reduction
removes only algebraic classes. Hence omitting the surfaces with $p_g\le1$
is compatible with the matching.

At each end, set $i=\Gamma^\dagger|_{T_{\Q}}$. This map takes values
in the direct sum of the transcendental parts of
\eqref{eq:surface-lattice} with the indicated twist and is an
isometry by Lemma~\ref{lem:sxinc}. For either comparison,
Lemma~\ref{lem:atom} and $\Gamma\Gamma^\dagger|_{T_{\Q}}=1$ imply
\[
             A i=i' U|_{T_{\Q}},\qquad
             A^\dagger i'=i U^t|_{T'_{\Q}} .
\]
The reverse graph acts by the inverse on the distinguished summand.

For each comparison we now have a map $J$ between the full direct sums of
\eqref{eq:surface-lattice}. On a matched summand take the signed birational
isometry or, in genus one over a pencil, the isometry of
Lemma~\ref{lem:sxparabolic}. Take zero on the other summands. By
Lemmas~\ref{lem:sxsurface}, \ref{lem:sxppav} and~\ref{lem:sxparabolic}, $J$
agrees with $A$ on transcendental cohomology. Its adjoint acts by the
inverse matching and agrees there with $A^\dagger$.

Thus $J^\dagger J i=i$ and $JJ^\dagger i'=i'$. The two projectors retain
precisely the matched summands, so the distinguished copy projects to zero
on every unmatched summand. Any composite of the $J$'s is integral and
contractive on real Hodge classes.

\subsection{Comparison along a sequence of pencils}
At either end we keep only the label surfaces matched across the adjacent
junction. We have just seen that this preserves the distinguished copy. By
Lemma~\ref{lem:sxsurface} each retained surface inherits both independent
pencils with their genus bounds. We use the second pencil to bound the
denominators in passing from the reduction for the first pencil to
$\mathcal L(S)$.

\begin{lemma}\label{lem:sxpencil}
For either pencil on a retained outside surface, there is a rational
Hodge map from the pencil reduction to $\mathcal L(S)$ which is
contractive on real Hodge classes and induces the natural
identification on rational transcendental cohomology. Both the map
and its adjoint have uniformly bounded denominators.
\end{lemma}

\begin{proof}
Choose an integer $b\ge2$ bounding the sum of $2g-2$ over the
components of either geometric general fibre. Each component has
genus at least one. Resolve the pencils on the smooth minimal model
$S$ by successive blowups $\pi\colon\widetilde S\to S$ at points that
are base points of at least one pencil. Let $E_j$ be the total
exceptional transforms and $D_i=\pi^*A_i-\sum_jm_{ij}E_j$ the full
fibre classes for $i=1,2$. Set $G=\pi^*K_S$ and $n_i=GD_i$. Since the
$E_j$ are orthogonal of square $-1$, we have
\[
     n_i+\sum_jm_{ij}=K_{\widetilde S}D_i
            =\sum_{F\subset D_i}(2g(F)-2)\leq b ,
\]
where $F$ runs over the connected components of a general fibre.
Thus $0\leq n_i\leq b$ and at most $2b$ blowups occur.

Since $D_i^2=0$ and $D_1D_2>0$ by independence, $D_1+D_2$ has
positive square. For the nonzero nef class $G$ we therefore have
$n_i>0$ for some $i$. For this $i$ and the other index $j$,
\[
       \big(G-(b+1)D_i\big)D_j\leq b-(b+1)<0 .
\]
Thus, by nefness of $D_j$, restriction to $b+1$ disjoint general
fibres of pencil $i$ is injective on sections of $\mathcal O(G)$.
Each component $F$ satisfies $GF\geq1$, since the components are
fibres of the same Stein fibration. Hence $h^0(F,\mathcal O_F(G))\leq
GF+1\leq2GF$. We obtain $p_g(S)\leq2b(b+1)$. Since $K_{\widetilde S}^2\ge
K_S^2-2b$, Noether's formula implies
\[
 b_2(\widetilde S)\leq 10+12p_g(S)-8q(S)-K_S^2+2b
                 \leq 10+24b(b+1)+2b=:N .
\]

We first map each reduction to $G^\perp/\operatorname{rad}(G^\perp)$
on $\widetilde S$ using integral representatives and the signed
pairing. Let $(\ ,\ )$ denote ordinary intersection. For $n_i>0$ we
use
\begin{equation}\label{eq:pencil-map}
             x\longmapsto x-\frac{(x,G)}{n_i}D_i .
\end{equation}
Since $(x,D_i)=D_i^2=0$, the map \eqref{eq:pencil-map} is isometric.
It is independent of the representative modulo the fibre line. For
$n_i=0$, we have $G^2=0$ and $\Q D_i=\Q G$ by the index theorem, and
we use the natural inclusion.

To compute the adjoint on $y\perp G$, first subtract $(y,D_i)G/n_i$
when $n_i>0$ so that the result lies in $D_i^\perp$. Then project
away the vertical curves modulo $D_i$. These formulas respect the
radical even when $G^2=0$.

It remains to bound the denominators of the projection away from the
vertical curves. Contract the vertical $(-1)$-curves over the Stein curve.
On the relatively minimal surface every fibre component has nonnegative
canonical degree. For a component of negative square this follows from
adjunction and relative minimality. A component of square zero is
proportional to the fibre, of genus at least one. Thus the canonical degree
of each component is at most that of a connected fibre, hence at most $b$.
By adjunction its square is at least $-b-2$.

Modulo the fibre the vertical space is spanned by the pullbacks of these
components and the total exceptional transforms of the contractions. Choose
a rational basis among these integral generators. By Hadamard's inequality
the absolute Gram determinant is at most $(b+2)^N$. It clears the
denominators of the inverse Gram matrix and therefore those of the
projection.

If $K_S^2>0$, we only have to project away from the total exceptional
classes of $\pi$, an integral operation. If $K_S^2=0$ we work modulo $G$
and project away from these classes and the pullbacks of the $f_K$-vertical
components on $S$. Each such component has canonical degree zero and hence
square at least $-2$ by adjunction. The same determinant estimate now
bounds the absolute Gram determinant by $2^N$. In both cases the adjoint is
the inclusion defined by integral representatives and is therefore
integral.

By the index theorem, the intermediate signed form is positive on
real Hodge classes. Hence all the projections are contractive on
these classes. All the maps act identically on the transcendental
part. With
$\Lambda(t)=\operatorname{lcm}\{1,\ldots,\lfloor t\rfloor\}$, a
common denominator in both directions is
\[
            \Lambda(b)\,\Lambda((b+2)^N)\,\Lambda(2^N).
\]
Birational invariance of \eqref{eq:reduction} over the pencil allows
us to use any resolution.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:sxstring}]
For a fourfold marked over a curve, $P_f$ of Section~\ref{sub:graph} is
precisely $W_f$ in \eqref{eq:reduction}. For either outside comparison,
Lemma~\ref{lem:sxinc} implies that on the del Pezzo side $T$ is
orthogonal to the Gysin images from resolutions of vertical divisors.
By duality, $T$ restricts to zero on each of these resolutions. Thus no
vertical prime is visible. The same holds on the outside model by
Section~\ref{sub:vertical}.

Let $L$ be the small lattice of the outside model. The construction in the
proof of Proposition~\ref{prop:compare}(2) or
Proposition~\ref{prop:stablecompare} supplies a map from $L_\Q$ to
$W_f^\perp$ on the corresponding fourfold identifying the marked copies of
$T$. Its denominator and Hodge norm for the
semidefinite form are bounded. Pass to \eqref{eq:reduction}, apply the
integral graph map towards the del Pezzo side and then apply
$\Gamma^\dagger$. On the retained summands compose with the map of
Lemma~\ref{lem:sxpencil} and on the others take zero. The resulting map $R$
from $L_\Q$ to the sum of \eqref{eq:surface-lattice} takes $T_\Q$
isometrically onto its marked image.

The adjoint of the isometric embedding of Lemma~\ref{lem:sxinc} is
contractive on the positive real Hodge spaces. Thus $R$ has bounded
Hodge norm and denominator. If $d_0R$ is integral, pairing with
integral classes shows that $d_0R^\dagger$ takes values in $L^\vee$.
Multiplication by $|\det L|$ clears this last denominator.

Orient both maps $R_1,R_2$ towards the sequence. The required comparison is
\[
                  R_2^\dagger J_m\cdots J_1 R_1 ,
\]
where the $J_i$ correspond to the junctions and the intervening maps over
pencils. Since $R_2$ takes the orthogonal complement of $T$ in the small
lattice to Hodge classes, $R_2^\dagger$ acts on the distinguished copy by
the inverse isometry. The identities for $J_i$ on this copy show that the
composite acts on $T$ by the prescribed graph correspondence. Only $R_1$
and $R_2^\dagger$ contribute to the bounds, independently of $m$.
\end{proof}

\section{Proof of Proposition~\ref*{prop:path}}\label{sec:path}
\subsection{The birational factorization}\label{sec:links}
Let $Y,Y'$ be as in Proposition~\ref{prop:path} and fix a birational map
$Y\dashrightarrow Y'$. The obstruction of Lemma~\ref{lem:wittvertical}, the
endomorphism condition and the exclusions in Section~\ref{sec:sextic}
depend only on $T_X$. Thus the same very general choice works for all the
partners.

Since $Y$ and $Y'$ are terminal Mori fibre spaces over a point, we may
choose a Sarkisov factorization as in \cite[Theorem~4.9(i)]{OAI}.
At each vertex $V\to B$ we have a subfield
$\C(B)\subset\C(V)$, and each link over $Q$ identifies the two copies
of $\C(Q)$. We use these embeddings to compare the base fields. By
Lemma~\ref{lem:atom} we may change a birational map over a fixed field
and adjust the subsequent identifications accordingly.

Over the geometric generic point of $Q$, the graph of the link, the
towers $V\to B\to Q$ on both sides and the bad loci of the fibrations
are bounded \cite[\S4.3 and Remark~4.8]{OAI}. When $Q$ is a point,
the entire diagram is therefore bounded over $\C$.
The geometric generic fibre of $B\to Q$ is integral and has a rationally
connected smooth proper model. In particular,
$B\to Q$ is birational in relative dimension zero and its generic fibre has
genus zero in relative dimension one.

Every base is rationally dominated by $Y$, so its smooth projective
models are rationally connected. In dimensions one and two these models
are rational, by the vanishing of covariant tensors \cite[Theorem~30]{AK}
and, for surfaces, Castelnuovo's criterion $q=P_2=0$
\cite[Th\'eor\`eme~V.1]{Beau}.

If $\dim B=2$, the generic fibre of $V\to B$ is a del Pezzo surface of
Picard rank one over $\C(B)$. Indeed, the anticanonical class restricts to
an ample class. Restricting a log resolution shows that the geometric
generic fibre is terminal, hence smooth in dimension two. To compute the
Picard rank, take closures of divisors on the generic fibre. These are
$\Q$-Cartier on $V$, and by spreading out curves any relative numerical
relation restricts to a numerical relation on the generic fibre. Now use
$\rho(V/B)=1$.

For $\dim B=3$ the generic fibre is a smooth conic over $L=\C(B)$. It is
nonsplit by the product argument in Section~\ref{sub:atom}. Denote its
quaternion class by $\alpha$.

\subsection{Links over threefolds}\label{sub:loglinks}
Along a sequence of conic fibrations joined by links over threefolds the
pair $(L,\alpha)$ is fixed. Indeed the links identify the threefold fields,
and birational smooth proper curves are isomorphic. We replace each maximal
such sequence by links between models of $L$ marked by the ramification of
$\alpha$.

Allow the sequence to consist of a single vertex. Since the original path
starts and ends over points, the adjacent links have bases $Q_1,Q_2$ of
dimension at most two. Denote the base contractions on the conic sides by
$B_i\to Q_i$.

Suppose $\dim Q_i=2$. A ramification point of $\alpha$ on the proper
generic curve of $B_i\to Q_i$ must be a bad value of the conic fibration. A
smooth conic over its valuation ring would have unramified class. Moreover,
smoothness descends under extension of constants, even when the residue
splits. Thus the ordinary diagrams bound the number of geometric points
above the ramification locus, say by $N_0$. We can choose the rational
coefficient $0<c<1/4$ of \cite[Corollary~4.13 and its proof]{OAI} small
enough that $cN_0<2$.

Take a common smooth projective model $W$ of $L$ mapping to both $B_i$. Let
$D_W$ be the reduced sum of primes at which $\alpha$ has nonzero residue.
We can assume that $D_W$ has simple normal crossings by taking a log
resolution and including the ramified exceptional primes. On any subsequent
model obtained without extracting divisors, the transform still marks
exactly the ramified primes, since the residue depends only on the
valuation. On a geometric generic fibre we keep the full restriction of the
marking, including components where the residue splits.

For each $i$ we construct a negative $(K_W+cD_W)$-program ending in a log
Mori fibre space $Z_i\to S_i$ over $Q_i$. Suppress the index $i$.

\begin{enumerate}
\item Suppose $\dim Q=2$. We run the program over $Q$. The resolution
leaves the generic curve unchanged, and the log canonical divisor has
degree $-2+cn<0$ on this curve since $n\le N_0$. Thus
\cite[Corollary~1.3.2]{BCHM} applies to the $\Q$-factorial klt pair.
The surface $S$ dominates $Q$ and $\C(Q)$ is algebraically closed in
$L$ by geometric integrality. Hence $\C(S)=\C(Q)$ inside $L$.

\item Suppose $\dim Q\le1$. To bound the marked diagram $Z\to S\to Q$
over the geometric generic point of $Q$, we follow the construction
in \cite[proof of Proposition~6.4, pp.~52--53]{OAI}. Choose a very ample
divisor $H$ on $W$ and a rational number $a>0$ such that $K_W+cD_W+aH$ is
ample over $B$. For an integer $m>a$ and a general $H_m\in |mH|$, the
pair $(W,cD_W+(a/m)H_m)$ is klt by Bertini, and its log canonical
divisor is nef over $B$. Since $W\to B$ is birational, $cD_W$ is big
over $B$. We may therefore run the $(K_W+cD_W)$-minimal model program
over $B$ with scaling of $(a/m)H_m$ \cite[Corollary~1.4.2]{BCHM}.
Every model is birational to $B$, so
a contraction of fibre type over $B$ is impossible. We obtain a relative
minimal model $b\colon W^*\to B$ with boundary $cD_*$.

Over the geometric generic point of $Q$, the pair $(B,cb_*D_*)$ is bounded
and klt log Fano by \cite[Corollary~4.13]{OAI}. By relative nefness
and the negativity lemma, every valuation extracted by $b$ has log
discrepancy at most one for this pair \cite[(6.7)--(6.8)]{OAI}.
Applying \cite[Theorem~4.11]{OAI} on this fibre, we obtain bounds for
$W^*$ and for the subsequent diagrams without extractions. Each marked
prime is either the strict transform of a marked prime on $B$ or one
of the bounded exceptional primes, so the marking is bounded as well.

On the same fibre of $B$, a general complete intersection curve misses the
exceptional centres. The strict transforms of these curves cover $W^*$ on
this fibre and have negative log canonical degree. Hence $K_{W^*}+cD_*$ is
not pseudo-effective over $Q$. By \cite[Corollary~1.3.2]{BCHM} we obtain
$Z\to S$ over $Q$ without further extractions. When $Q$ is a curve and $S$
a surface, the integral rationally connected geometric generic fibre of
$B\to Q$ rationally dominates that of $S\to Q$. The latter is thus an
integral rational curve.
\end{enumerate}

Both programs are negative also in the absolute category \cite[\S4.2,
before Lemma~4.4]{OAI}. As they start from the same marked pair,
\cite[Theorem~4.9(ii)]{OAI} supplies log links between their outputs
inducing the prescribed identifications of $L$. The geometric generic
diagrams, with their transformed markings, are bounded. Their base
contractions have the same properties as those of ordinary links. On
passing to a higher common model we again mark all ramified exceptional
primes \cite[Lemma~4.5]{OAI}.

At a log vertex $Z\to S$ we retain the function field of the original
conic over $L$ and take $\C(S)\subset L$ as base field. If $S$ is a
surface with field $K$, the proper generic curve $C$ of $Z\to S$ is
smooth and geometrically integral. Relative log Fano ampleness
implies
\[
             2g(C)-2+c n<0 ,
\]
where $n$ is the number of geometric points over all ramification
points of $\alpha$ on $C$. Indeed, these ramification points
correspond precisely to the marked primes dominating $S$. Thus
$g(C)=0$ and $n<2/c$. Over $K$ we obtain the Mori conic bundle of
Section~\ref{sub:conicpair}.

Since $\C(Q_i)\subset\C(S_i)$ inside $L$, the two outside identifications
over $\C(Q_i)$ survive the replacement, even if a link separates two
sequences to be replaced. Thus we need no fourfold model over the new
threefold. The remaining links lie over points, curves or surfaces.

\subsection{Comparisons along the factorization}
\begin{proof}[Proof of Proposition~\ref{prop:path}]
After the replacements of Section~\ref{sub:loglinks}, cut the path at each
link over a point. We choose bounded ends at these links and compare them
along the intervening intervals.

\smallskip\noindent\emph{Links over a point.}
At each such link we choose bounded ends with the markings of
Propositions~\ref{prop:compare} and~\ref{prop:stablecompare}. In an
ordinary diagram we resolve the bases, the fourfolds and their morphisms in
bounded families, preserving the smooth generic del Pezzo fibres.

For a log diagram $Z\to S$ we resolve the morphism and the pair so that the
transformed marking and all exceptional divisors have simple normal
crossings. Among these components we retain precisely those where the
quaternion ramifies. By Proposition~\ref{prop:quad} we can choose bounded
resolved residue covers and a small lattice. We obtain a stabilized end
over $L$ and, if $\dim S>0$, over $\C(S)$. As in
Section~\ref{sec:stablecompare}, we need no degree bound for the
compactification of the original conic.

The morphisms to smooth bases have connected fibres by relative
algebraic closedness and Stein factorization. The general fibre of
each Mori contraction is klt log Fano and hence admits a rationally
connected smooth model by \cite[Corollary~1.13]{HMRC}. For a
stabilized end over a smaller base, we also apply
\cite[Corollary~1.3]{GHS} to the conic over this fibre. At each
bounded end we fix one lattice and identification of $T$ for all
markings.

At an ordinary link we retain both ordinary ends, including the conic sides
of the sequences replaced in Section~\ref{sub:loglinks}. The lifted graph is
bounded since it is the component of the inverse image dominating the
original graph. Hence the bounded-graph case of
Proposition~\ref{prop:compare} applies. On each conic side we also have the
stabilized end of the log program over the point.
Proposition~\ref{prop:stablecompare} compares this end with the ordinary
one over $L$. At a log link it compares the two stabilized ends over $L$.

Two adjacent diagrams may present the same vertex twice. At an ordinary
vertex with positive-dimensional base we compare the two presentations over
the full base field, and at a log vertex over $L$. At an ordinary vertex
over a point we must bound the graph of the intervening isomorphism. The
very ample polarizations on the terminal Fano fourfold are numerically
proportional since its Picard rank is one. If their degrees are $a,a'$, the
graph has degree $(a^{1/4}+(a')^{1/4})^4$ in the product polarization. Its
lift is bounded as before. This also treats isomorphisms of Mori fibre
spaces, including a path consisting of a single isomorphism. At the two
ends we keep $Y$ and $Y'$ themselves.

\smallskip\noindent\emph{Intervals over curves and surfaces.}
Each remaining interval has bounded ends. The bases of its vertices have
dimension one or two. At a curve vertex both adjacent edges identify the
full curve field. At a surface vertex with field $K$, each adjacent edge
either identifies $K$ or specifies a rational pencil field $k\subset K$
with geometrically integral rational generic curve. This follows from the
properties of the base contractions, including $S_i\to Q_i$ in
Section~\ref{sub:loglinks}.

At a surface vertex incident to an edge over a curve, the bounds of
Section~\ref{sec:two} hold for the pencil defined by that edge. Indeed,
over the geometric generic point of the curve, an ordinary link bounds
the del Pezzo fibration. At a log vertex the log link or the output
over the outside curve bounds the threefold ruling together with the
full restriction of the ramification divisor, and $n<2/c$. These bounds
apply only to the diagram of the edge in question. In particular, they
need not bound the pencil on the surface model chosen at a link over a
point.

We arrange that each interval begins and ends with an edge over a curve
and that the corresponding markings at its two ends are bounded. Only
ends over a surface require a construction. On each such surface we
choose an auxiliary pencil $k_0\subset K$ of bounded degree.

Indeed, the rational locus in a bounded family of smooth projective
surfaces is constructible by Castelnuovo's criterion and semicontinuity.
For each degree bound, the equations for mutually inverse rational maps to
and from $\PP^2$ define another constructible locus. These loci exhaust the
rational locus. Since $\C$ is uncountable, on each irreducible stratum one
of them contains a dense open. Noetherian induction yields a uniform degree
bound.

The first coordinate of such a parametrization defines a pencil with
$K=k_0(t)$. Resolve the pencil in a bounded family of smooth surfaces
$S'\to\PP^1$. At an ordinary end we resolve the induced map to $S'$
in bounded families, leaving the generic del Pezzo surface unchanged.

At a stabilized end we resolve the map from the marked threefold to
$S'$ as in the construction at a link over a point. On the resulting
threefold $B'$ we arrange that the strict transform of the ramification
divisor together with all exceptional divisors has simple normal
crossings. Every ramified prime on $B'$ is one of these components,
since the residue at a strict transform depends only on the valuation.
After stratification and a finite base change labelling the components,
their subcollections form a finite list. Thus the pairs consisting of
$B'$ and its reduced ramification divisor are bounded, together with
the maps $B'\to S'\to\PP^1$. By Proposition~\ref{prop:quad} we can
choose bounded resolved residue covers and a new stabilization.

In both cases we retain the markings over $S'$ and over $\PP^1$.
The fibres are connected by relative algebraic closedness and Stein
factorization. The general fibre over $S'$ is birational to the
original general fibre, and the general fibre of $S'\to\PP^1$ is
rational. Hence the general fibre over $\PP^1$ is rationally connected
by \cite[Corollary~1.3]{GHS}. We compare the old and new ends over
their common surface field $K$ by Proposition~\ref{prop:compare}(2)
in the ordinary case and Proposition~\ref{prop:stablecompare} in the
stabilized case. The latter comparison requires no bound on the
compactification of the conic.

At a left end we insert the identity maps
\[
      A \ \xleftrightarrow{\ k_0\ }\ A_0\
        \xleftrightarrow{\ K\ }\ V .
\]
At a right end we reverse the order. Here $A$ and $A_0$ denote the
same bounded end with its markings over $k_0$ and $K$, respectively,
and $V$ is the original surface vertex. The bounds of
Section~\ref{sec:two} hold for $A_0$ at $k_0$ by construction and
for $V$ at its outgoing edge if that edge lies over a curve. Over $K$
we need no bound on the change of pencil.

\smallskip\noindent\emph{Changes of pencil.}
Consider a maximal sequence of surface vertices joined by edges over
surfaces. Composing along the sequence, we obtain a birational map
between the two outer generic surfaces over the common field $K$.
We have the required bounds for the two outside pencils and need
none for the intermediate vertices. For a single surface vertex
between edges over curves we use the identity map.

If the pencil fields agree, the composite is defined over their common
field. Otherwise Proposition~\ref{prop:pencils} allows us to replace this
part of the path by two bounded ends with a controlled comparison over $K$
in case~(1), or by a junction of degree six or eight with the required
genus bounds in case~(2). Both replacements preserve the identifications
over the two outside curve fields.

We now cut the path at the controlled comparisons just constructed and
compose consecutive identifications over the same curve field in each
remaining interval. An interval without junctions reduces to a single
comparison over a curve between bounded marked ends, to which
Proposition~\ref{prop:compare} or~\ref{prop:stablecompare} applies. If
there are junctions, Proposition~\ref{prop:sxstring} applies to the entire
interval, including both outside identifications. Its bound is independent
of the number of changes of pencil.

The bounds on the ordinary diagrams determine $c$ and hence the bounds
on the log diagrams. Together with the degree bound for the auxiliary
pencils, these determine all the constants in Section~\ref{sec:two},
including the coefficient in Lemma~\ref{lem:surflog}. Thus the bounds
for each comparison are independent of $d$, the birational map and
the length of the chain. By Proposition~\ref{prop:rotation-small} the
lattices at the two ends are the primitive fourth cohomology lattices
of $Y$ and $Y'$.
\end{proof}

\medskip\noindent\textit{Use of generative AI.}
OpenAI's Codex was used to help organize and revise the manuscript
and to check the arguments and references.

\bibliographystyle{amsplain}
\begingroup
\interlinepenalty=10000
\lefthyphenmin=2
\righthyphenmin=3
\spaceskip=3pt plus 2.25pt minus 1.1pt\relax
\renewcommand{\MR}[1]{\unskip\space
  \mbox{\href{https://mathscinet.ams.org/mathscinet-getitem?mr=#1}{MR~#1}}}
\bibliography{CubicPartners}
\endgroup
\end{document}